\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother
\newcommand{\papercontents}{{\setcounter{tocdepth}{2}\hypersetup{linkcolor=black}\tableofcontents}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\DeclareMathOperator{\Bun}{Bun}
\DeclareMathOperator{\Loc}{Loc}
\DeclareMathOperator{\Shv}{Shv}
\DeclareMathOperator{\IndCoh}{IndCoh}

\DeclareMathOperator{\tr}{tr}
\newcommand{\Vaut}{V^{\mathrm{aut}}_\varphi}
\newcommand{\Vspec}{V^{\mathrm{spec}}_\varphi}

\newcommand{\cE}{\mathcal{E}}
\renewcommand{\Vaut}{V^{\mathrm{aut}}}
\renewcommand{\Vspec}{V^{\mathrm{spec}}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\bS}{\mathbf{S}}
\newcommand{\RP}{\mathbb{R}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Fl}{Fl}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\QCoh}{QCoh}
\DeclareMathOperator{\Frac}{Frac}

\DeclareMathOperator{\ori}{or}
\DeclareMathOperator{\coev}{coev}
\DeclareMathOperator{\ev}{ev}
\newcommand{\St}{\mathrm{St}}
\newcommand{\cB}{\mathcal{B}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\gl}{\mathfrak{gl}}
\newcommand{\PN}{\mathsf{P}_{\cN}}
\newcommand{\Hk}{\mathsf{H}}
\newcommand{\sfA}{\mathsf{A}}
\newcommand{\sfB}{\mathsf{B}}
\newcommand{\sfM}{\mathsf{M}}
\newcommand{\sfQ}{\mathsf{Q}}
\newcommand{\sfW}{\mathsf{W}}
\newcommand{\flmap}{\mathfrak{p}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\usepackage{tikz}
\renewcommand{\papercontents}{{\setcounter{tocdepth}{1}\hypersetup{linkcolor=black}\tableofcontents}}
\theoremstyle{plain}
\sharedtheorem{conjecture}{Conjecture}
\crefname{conjecture}{Conjecture}{Conjectures}
\title[Lens spaces and prism manifolds]{Classical 3d Langlands duality for lens spaces and prism manifolds}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{January 4, 2027}
\begin{document}
\begin{abstract}
The classical 3d Langlands conjecture is an analogue for 3-manifolds of Langlands reciprocity over number fields.
For a closed 3-manifold $M$, it relates automorphic forms on $M$ to local systems on $M$, and it matches Hecke operators along knots with traces of holonomy.
In this paper, we prove a version of the conjecture for $\mathrm{GL}_n$ and two families of 3-manifolds with finite fundamental group, lens spaces and prism manifolds.
We cut $M$ along a torus and define the automorphic forms by gluing sheaves on a moduli stack of vector bundles.
Even when $\pi_1(M)$ is not abelian, all its representations appear in this way from the torus.
If we consider all $n$ together and require compatibility with parabolic induction and with a Hecke operator at a point with a Chern class inserted, then the correspondence is unique up to one scalar for each irreducible local system.
\end{abstract}
\maketitle
\papercontents
\section{Introduction}\label{sec:introduction}

Langlands reciprocity for $\GL_n$ over a number field relates automorphic representations to $n$-dimensional Galois representations, and it expresses the Hecke eigenvalues at a prime through the Frobenius at this prime.
In the analogy between primes and knots \cite{Mor24}, this suggests a statement for a closed 3-manifold $M$ that compares two sides.
On the \emph{automorphic side}, there should be a space of automorphic forms on $M$ with a Hecke operator for every knot in $M$ \cite[Remark~1.3.1]{BZSV24}.
On the \emph{spectral side}, there are the local systems on $M$ with their holonomy along every knot.

The \emph{classical 3d Langlands conjecture} predicts an isomorphism between the space of automorphic forms and a derived version of the functions on the local systems, under which the Hecke operators along knots correspond to the traces of holonomy (\cref{conj:classical}).
The proof of the geometric Langlands conjecture for surfaces \cite{GR24,GLC5} gives such spaces of automorphic forms, but in the words of Ben-Zvi \cite[Section~6.2]{BZ26}, ``we know very little about these spaces directly''.

In \cite{Ada27}, we proved a version of this conjecture for $\GL_n$ and orientable torus bundles over the circle.
In this paper, we prove a version for $\GL_n$ and two families of 3-manifolds with finite fundamental group, lens spaces and prism manifolds.
The fundamental group of a prism manifold can be nonabelian, as for the quotient $S^3/Q_8$ of the 3-sphere by the quaternion group.
All representations of $\pi_1(M)$ appear on the automorphic side, although we only use vector bundles on a torus.
If we consider all $n$ together, then both sides are graded algebras.
We also insert Chern classes into the Hecke operators.
An isomorphism of graded algebras that preserves $n$ and matches these operators is unique up to one scalar for each irreducible local system.

\subsection{The conjecture}\label{subsec:conjecture}

Let $\cA_n(M)$ be the space of automorphic forms on $M$.
Let $\omega$ be the dualizing complex of the derived stack $\Loc_n(M)$ of local systems of rank $n$, and let $R\Gamma_{\cN}(\Loc_n(M),\omega)$ be its sections with nilpotent support.

\begin{conjecture}[Classical 3d Langlands conjecture for $\GL_n$ \cite{Ada27}]\label{conj:classical}
There is an isomorphism
\[
\cA_n(M)\simeq R\Gamma_{\cN}\bigl(\Loc_n(M),\omega\bigr)
\]
that carries, for every knot $\kappa$ in $M$ and every representation $V$ of $\GL_n$, the Hecke operator of $V$ along $\kappa$ to the multiplication by the function $\rho\mapsto\tr_V\rho(\kappa)$.
\end{conjecture}

We know of no direct construction of $\cA_n(M)$ with its Hecke operators for general $M$.
For a closed oriented surface $C$ with a complex structure, however, there is the category $\Shv_{\cN}(\Bun_n(C))$ of sheaves with nilpotent singular support on the stack of vector bundles of rank $n$ on $C$.
Ben-Zvi \cite[Section~6.2]{BZ26} explains that $\cA_n(M)$ can be calculated from such categories by cutting $M$ along surfaces.
If a surface cuts $M$ into two pieces, then $\cA_n(M)$ should be a pairing of two objects.

\begin{conjecture}[The case of two pieces]\label{conj:pieces}
For every compact oriented 3-manifold $X$ whose oriented boundary is $C$, there is an object $\bS_X$ of $\Shv_{\cN}(\Bun_n(C))$, on which the knots in $X$ act by Hecke operators, such that \cref{conj:classical} holds for every closed oriented 3-manifold $M=X\cup_CY$ with
\[
\cA_n(M)=R\Gamma_c\bigl(\Bun_n(C),\bS_X\otimes\bS_Y\bigr)
\]
and for the knots in $X$ and in $Y$.
\end{conjecture}

Here, the boundary of $Y$ is $C$ with the opposite orientation, and we use $\cE\mapsto\overline{\cE}^\vee$ to regard $\bS_Y$ as a sheaf on $\Bun_n(C)$.
This exchanges the standard representation of $\GL_n$ with its dual, which motivates that a knot in $Y$ acts in the opposite direction (\cref{def:second-piece,lem:second-piece}).

The main problem is to describe the objects $\bS_X$ by vector bundles.
We do this for two kinds of pieces whose boundary is a torus, and we verify the conjecture on the level of cohomology if the other piece is a solid torus and $\pi_1(M)$ is finite.

\subsection{Results}\label{subsec:results}

Let $E$ be an elliptic curve, which we also regard as a real torus.
Let $Z$ be a solid torus with boundary $E$, or let $Z=N$ be the orientable twisted interval bundle over the Klein bottle, whose boundary is also a torus.
We define the object $\bS_Z$ as the projection to $\Shv_{\cN}(\Bun_n(E))$ of the sheaf $k_{Z!}\C$, for the following map $k_Z\colon\cB_n(Z)\to\Bun_n(E)$.
\begin{enumerate}
\item\label{it:solid} If $Z$ is a solid torus, then $\cB_n(Z)$ is the stack of flat unitary bundles of rank $n$ on $Z$, and $k_Z$ is the restriction to $E$.
\item\label{it:twisted} If $Z=N$, then $\cB_n(N)$ is the stack of vector bundles $\cE$ of rank $n$ on $E$ with a hermitian isomorphism $\cE\simeq\tau^*\overline{\cE}^{\vee}$, and $k_N$ forgets this isomorphism. Here, $\tau$ is the deck transformation of $E$ over the Klein bottle, and we choose $E$ such that $\tau$ is antiholomorphic.
\end{enumerate}

We glue a solid torus $H$ to a piece $X$ of one of these two kinds, and we put $M=X\cup_EH$.

If $X$ is a solid torus, then $M$ is a \emph{lens space} $L(p,q)$.
We assume that $p\ge1$, so that $\pi_1(M)$ is a cyclic group of order $p$.
It is generated by the core $\lambda$ of $X$.
For $p=1$, the manifold is the 3-sphere.

If $X=N$, then $M$ is given by the meridian of $H$.
The group $\pi_1(N)$ has two generators $a,b$ with the relation $aba^{-1}=b^{-1}$, and the meridian is $a^{2r}b^s$ for coprime integers $r$ and $s$.
We assume that $rs\ne0$, and we call $M=M_{r,s}$ a \emph{prism manifold}.
Its fundamental group has the order $4\lvert rs\rvert$, and it is not abelian if $\lvert s\rvert\ge2$.
For example, $M_{1,2}$ is the quotient $S^3/Q_8$.

For these manifolds, we define the automorphic side by
\[
\Vaut_n(M)=H^\bullet_c\bigl(\Bun_n(E),\bS_X\otimes\bS_H\bigr).
\]
A knot in $X$ acts on this space by modifications of bundles at a point that moves along the knot.
We can also insert the $k$-th power of the first Chern class of the tautological line bundle on the stack of modifications.
This gives an operator $D_{\gamma,k}$ of degree $2k$ for every $\gamma\in\pi_1(X)$ and $k\ge0$.
If $X$ is a solid torus, then we move the point along a loop in $E$ with the image $\gamma$, and the operator does not depend on the choice of this loop.
For $k=0$, it is the Hecke operator of the standard representation of $\GL_n$.

Let $\Vspec_n(M)$ be the cohomology of $R\Gamma_{\cN}(\Loc_n(M),\omega)$, where we define the nilpotent condition by a ball that is removed from $M$ (\cref{def:vspec}).
Since $\pi_1(M)$ is finite, this is the graded dual of a ring of invariant functions of pairs $(\rho,\xi)$ (\cref{prop:spectral}).
Here, $\rho\colon\pi_1(M)\to\GL_n(\C)$ is a representation, and $\xi\in\mathfrak{gl}_n(\C)$ is a matrix of degree $2$ that commutes with $\rho$.

We consider all $n$ together, and we put $\Vaut_\bullet(M)=\bigoplus_{n\ge0}\Vaut_n(M)$ and $\Vspec_\bullet(M)=\bigoplus_{n\ge0}\Vspec_n(M)$ with $\Vaut_0(M)=\Vspec_0(M)=\C$.
Both are algebras, and their elements have a rank $n$ and a cohomological degree.
An isomorphism of graded algebras preserves both.
On the automorphic side, parabolic induction by extensions of bundles gives a product
\[
\Vaut_{n_1}(M)\otimes\Vaut_{n_2}(M)\to\Vaut_{n_1+n_2}(M)
\]
(\cref{def:product,prop:parabolic}).
On the spectral side, the product is given by direct sums of pairs $(\rho,\xi)$.
Both products are commutative.

\begin{theorem}[Comparison]\label{thm:comparison}
Let $M$ be a lens space or a prism manifold.
There is an isomorphism of graded algebras
\[
\Theta\colon\Vaut_\bullet(M)\longrightarrow\Vspec_\bullet(M)
\]
that carries $D_{\gamma,k}$ to the action of $\tr(\rho(\gamma)\xi^k)$ for all $\gamma\in\pi_1(X)$ and $k\ge0$.
It is unique up to one nonzero scalar $c_U$ for every irreducible representation $U$ of $\pi_1(M)$: every other isomorphism is $\Theta$ multiplied by $\prod_Uc_U^{m_U}$ on the joint eigenspace of the operators $D_{\gamma,0}$ for the eigenvalues $\tr\rho(\gamma)$, for every $\rho=\bigoplus_UU^{m_U}$.
For the uniqueness, it is sufficient to require the compatibility with the operators $D_{\gamma,0}$ and with $D_{1,1}$.
\end{theorem}

So $D_{\gamma,k}$ depends only on the conjugacy class of $\gamma$ in $\pi_1(M)$.
For $k=0$ and a fixed $n$, the theorem is the statement of \cref{conj:pieces} for the pieces $X$ and $H$, on the level of cohomology.
It also holds for the Hecke operators of all finite-dimensional representations of $\GL_n$ (\cref{subsec:representation-operators}).
The knots in $H$ act on $\bS_H$ and give the same operators on $\Vaut_n(M)$, if we reverse the direction of loops in $E$ (\cref{lem:second-piece}).

Both algebras are symmetric algebras.
Every $U$ contributes one generator of rank $\dim U$ in each of the degrees $0,-2,-4,\dots$ (\cref{thm:structure}).
For $S^3/Q_8$, there are four characters and one irreducible representation $U$ of dimension two, so that the space for $n=2$ has the dimension $10+1$ in degree zero.
The products of two elements for $n=1$ span the 10 dimensions, which belong to the sums of two characters.
On the remaining one, $D_{\gamma,0}$ is the number $\tr_U(\gamma)$, which is $2$ for $\gamma=1$, $-2$ for the other central element, and $0$ for the other six elements of $Q_8$.
We compute this example in \cref{ex:quaternion-strata,ex:quaternion-product,ex:quaternion-operators}.
For $L(p,q)$, the algebras with their operators depend only on $p$ up to isomorphism, and not on $q$.

One can fix the scalars $c_U$ by two classes of degree zero, one for $n=1$ and one for $n=2$ (\cref{cor:normalized}).
For torus bundles, no scalars remain in \cite{Ada27}, because the isomorphism there has to match the classes of the Whittaker sheaves with those of the structure sheaves for all $n$.
We do not have such classes here (\cref{q:scalars}).
A family of line bundles gives an operator of degree $-2$, and together with the product, it generates the whole algebra from degree zero (\cref{cor:degree-zero-generation}).

The uniqueness in \cref{thm:comparison} uses the product, which relates different $n$.
If we fix $n$ and only have the operators, then all $D_{\gamma,k}$ together still determine $\Theta$ up to an invertible function of $\rho$ (\cref{cor:fixed-rank}).
However, for $n\ge2$ and $\pi_1(M)\ne1$, the operators $D_{\gamma,0}$ and $D_{1,k}$ are no longer sufficient, and we ask along which other knots a Chern class has to be inserted.
We say that a subset $\Gamma\subset\pi_1(M)$ \emph{determines} $\Theta$ if every isomorphism of graded vector spaces $\Vaut_n(M)\to\Vspec_n(M)$ that is compatible with all $D_{\gamma,0}$, all $D_{1,k}$ and the operators $D_{\gamma,1}$ for $\gamma\in\Gamma$ agrees with $\Theta$ up to an invertible function of $\rho$.

\begin{theorem}[Knots that determine the isomorphism]\label{thm:knots}
Let $M$ be a lens space or a prism manifold, and let $n\ge1$.
A subset $\Gamma\subset\pi_1(M)$ determines $\Theta$ if and only if, for every $d\ge1$ with $2d\le n$, the characters of any two different irreducible representations of $\pi_1(M)$ of dimension $d$ take different values at some element of $\Gamma$.
\Cref{tab:knots} gives the smallest number of elements of a set $\Gamma$ that determines $\Theta$.
\end{theorem}

\begin{table}[tb]
\centering
\caption{The smallest number of knots with a Chern class that determine $\Theta$, in addition to all $D_{\gamma,0}$ and $D_{1,k}$, and a smallest set for $n\ge4$. For $n=1$ and for $M=S^3$, no such knot is needed. For $\lvert s\rvert=1$, the manifold $M_{r,s}$ is a lens space.}
\label{tab:knots}
\small
\begin{tabular}{@{}lccl@{}}
\toprule
$M$ & $n=2,3$ & $n\ge4$ & Knots for $n\ge4$\\
\midrule
$L(p,q)$, $p\ge2$ & $1$ & $1$ & $\lambda$\\
$M_{r,s}$, $s$ odd, $\lvert s\rvert\ge3$ & $1$ & $2$ & $a$, $a^2b^2$\\
$M_{r,s}$, $s$ even, $\lvert r\rvert=1$ & $2$ & $2$ & $a$, $b$\\
$M_{r,s}$, $s$ even, $\lvert r\rvert\ge3$ & $2$ & $3$ & $a$, $b$, $a^2$\\
\bottomrule
\end{tabular}
\end{table}

For $n=2,3$, the condition says that $\Gamma$ generates $H_1(M;\Z)$.
For $n\ge4$, homology is not enough: the group $H_1(M_{3,2};\Z)$ is generated by two elements, but three knots are needed.

So far, we have computed $\Vaut_n(M)$ from one decomposition of $M$.
By \cref{conj:pieces}, this space should not depend on the way in which $M$ is cut, but we do not know this in general.
The manifolds $M_{r,s}$ with $\lvert s\rvert=1$ provide a test case: they are also lens spaces, so they can be cut either into two solid tori or into $N$ and a solid torus.

\begin{theorem}[Two cuts]\label{thm:cuts}
Let $\lvert s\rvert=1$, and let $M_{r,s}=H'\cup H''$ be a decomposition into solid tori.
Let $\Vaut_\bullet(H'\cup H'')$ and $\Vaut_\bullet(N\cup H)$ be the algebras for the two cuts.
There are isomorphisms of graded algebras
\[
\Vaut_\bullet(H'\cup H'')\simeq\Sym\bigl(H_\bullet(\Map(M_{r,s},BU(1));\C)\bigr)\simeq\Vaut_\bullet(N\cup H)
\]
that are defined on the automorphic side, and their composite respects the operators $D_{\gamma,k}$ for all $\gamma$ and $k$.
\end{theorem}

Here, $\Map$ is the space of continuous maps.
An isomorphism that respects the operators already exists by \cref{thm:comparison}, through the spectral side.
The point of \cref{thm:cuts} is that line bundles on $M_{r,s}$ define one.
For general $M$, we do not show that the product and the classes that fix the scalars $c_U$ are independent of the cut.
We also do not compare $\bS_N$ with the corresponding object on the spectral side, which is defined by the local systems on $N$.

\emph{What is new.}
To our knowledge, the following results are new: the computation of the automorphic forms for these manifolds and $n\ge2$, the product on them, the operators along closed knots in this setting, and \cref{thm:comparison,thm:knots,thm:cuts}.
Bundles with a real structure for a twisted interval bundle and the insertion of Chern classes into Hecke correspondences occur in earlier work (\cref{subsec:earlier}).
The same holds for products given by parabolic induction, their compatibility with Hecke operators at a point, and the relation between Chern classes and families of line bundles.

\subsection{Method of proof}\label{subsec:method}

Since $\pi_1(M)$ is finite, the spectral side is an explicit computation with representations.
The work lies in the automorphic side, where we have to explain how vector bundles on a torus lead to irreducible representations of dimension two, and why the operators along knots are compatible with the product.

\emph{Reduction to line bundles.}
The sheaf $\bS_H$ is a direct summand of a sheaf induced from line bundles, so we can compute $\Vaut_n(M)$ from bundles in $\cB_n(X)$ with a full flag.
For $X=N$, the hermitian isomorphism $\cE\simeq\tau^*\overline{\cE}^{\vee}$ either carries a line bundle in the flag to itself or exchanges two of them.
The first kind gives the characters of $\pi_1(N)$.
An exchanged pair gives two conjugate characters of $\pi_1(E)$, and hence an induced representation of dimension two. If the two characters are equal, then the pair does not contribute.
For a solid torus, there are no exchanged pairs, and every step gives a character.

\emph{The product.}
Two flags can be concatenated, and this is an open embedding of stacks, so that the extension of classes by zero defines the product.
After a filtration by the number of exchanged pairs, every flag is described by single line bundles and pairs, and it follows that $\Vaut_\bullet(M)$ is a symmetric algebra with generators for $n=1$ and $n=2$.

\emph{The operators.}
It remains to show that the $D_{\gamma,k}$ are derivations, because then it is enough to compare them on the generators.
The difficulty is that $D_{\gamma,k}$ is a trace over all modifications of $\cE$ at a point, and most of them do not respect the flag.
We therefore introduce a second point, at which we modify the induced sheaf.
When it moves along a loop in $E$, the line bundle of each step moves along a loop in the space of line bundles, and the step is multiplied by the monodromy of the coefficients along this loop.
If these numbers are different, then they separate the contributions of the steps.
To make them different, we deform the coefficients, and with them $\bS_H$, in a family.
For a knot in $N$ that is not homotopic into $E$, the contributions of the exchanged pairs vanish, as do the traces in the induced representations.
The other contributions reduce to $n=1$, where the operator is the translation by the class of the knot on the space of line bundles on $M$.

\emph{Uniqueness.}
Two isomorphisms with the same properties can only differ by an automorphism of the spectral side.
It preserves the part of every $\rho$, because the traces $\tr\rho(\gamma)$ distinguish the representations.
For an irreducible $U$, this part has the dimension one in each of the degrees $0,-2,-4,\dots$, and $D_{1,1}$ connects these degrees, so that only a scalar $c_U$ remains.
The product then determines the automorphism for all other $\rho$.

\emph{Fixed rank and two cuts.}
For a fixed $n$, we cannot use products of elements for smaller $n$.
Instead, we compare fields of functions: a set $\Gamma$ determines $\Theta$ if and only if, for every $\rho$, its operators and the $D_{1,k}$ generate the same field as all operators.
Galois theory translates this into the condition in \cref{thm:knots}.
In \cref{thm:cuts}, the group $\pi_1(M_{r,s})$ is abelian, so that all generators have $n=1$, and both cuts give the homology of the space of line bundles on $M_{r,s}$.

All our theorems depend on results from the literature that we list in \cref{subsec:inputs}, including recent preprints.
We do not use the geometric Langlands equivalence \cite{GR24,GLC5}.

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{Automorphic forms on 3-manifolds.}
Ben-Zvi \cite[Section~6.2]{BZ26} states, without details, that the spaces of automorphic forms and their duality follow from the proof of the geometric Langlands conjecture, and \cref{conj:classical} is our formulation of this duality.
In a report on joint work in progress with Ben-Zvi, Gunningham and Jordan, Safronov \cite[p.~8]{Saf21} stated a conjecture of the same form for $\SL_2$, without operators of knots.
Its automorphic side is the homology of a space of connections on $M$, with a nilpotent condition.
The case where the group is a torus is announced there as a theorem, and the conjecture is said to hold for the 3-sphere, without proofs.
Apart from these statements, we know of no earlier computation of the automorphic side for a lens space or a prism manifold.

\emph{Real structures and twisted interval bundles.}
Baraglia and Schaposnik \cite[Sections~10 and~11]{BS14} associate branes in the moduli space of Higgs bundles on a curve $C$ to an antiholomorphic involution, and they propose a duality for these branes.
They also relate them to the quotient of $C\times[-1,1]$ by an involution, which is a twisted interval bundle if the involution of $C$ is free.
In gauge theory, Wu \cite[Section~4]{Wu18} studied the quotient of $S^1\times C$ by a free involution that reverses the orientations of both factors. It is a union of two twisted interval bundles over a non-orientable surface.
Wu tested the duality with branes from the Hitchin moduli space of this surface.
Gaiotto and Witten \cite[Section~6.2]{GW21} attach bundles with a real structure for a free antiholomorphic involution $\tau$ to a twisted interval bundle, in the analytic form of the geometric Langlands correspondence.
They also describe line operators along the intervals that join a point $y$ to $\tau y$.
Our object $\bS_N$ and the operators of knots in the interior of $N$ are counterparts of their constructions for sheaves with nilpotent singular support.

\emph{The quantum side.}
For generic parameter, the skein modules of these manifolds are well studied.
Hoste and Przytycki \cite{HP93} computed them for lens spaces.
Gilmer and Harris \cite[Theorem~2]{GH07} computed the Kauffman bracket skein module of $S^3/Q_8$, which has dimension five.
Gunningham and Safronov \cite[Theorem~5.4]{GS26} describe a completed form of the skein module for every $M$ for which the stack of local systems is a finite union of classifying stacks, which holds if $\pi_1(M)$ is finite.
Pei \cite[Section~2]{Pei26} discusses lens spaces for $\SL_2$ in gauge theory and notes that there are infinite towers of states above the local systems.
The polynomial rings in \eqref{eq:ring} are towers of this kind.

\emph{Excursion operators and Chern classes.}
The operators along loops are analogues of the excursion operators of V.~Lafforgue \cite{Laf18}, which Nadler and Yun \cite{NY16} constructed for sheaves with nilpotent singular support.
Feng, Yun and Zhang \cite{FYZ26} insert Chern classes into Hecke correspondences over function fields and let them act on the cohomology of the stack of bundles, to study volumes of moduli stacks of shtukas.
Wang and Wei \cite{WW26} describe the numbers that occur there by the dual group.
In our case, the point of the modification also moves along a knot.

\emph{Products for all $n$.}
Kinjo, Park and Safronov \cite[Theorem~9.15]{KPS24} construct a product by parabolic induction on the cohomology of the stacks of $\GL_n$-local systems on a closed spin 3-manifold, with coefficients in the Donaldson--Thomas sheaf, for all $n$ together.
At generic parameter, Bierent, Jordan, Vancraeynest and Vazirani \cite[Section~1.2]{BJVV25} expect that the derived skein modules of a 3-manifold for all $\GL_n$ form a symmetric algebra, with a product given by parabolic induction.
For torus bundles, we used such products on both sides in \cite{Ada27}.
For the cohomological Hall algebra of a quiver with potential, Davison \cite[Propositions~4.1 to~4.3]{Dav22} shows that two operators are derivations: the multiplication by a Chern class and the lowering operator given by the tensor product with line bundles.
They satisfy the relations of a Heisenberg algebra.
The operators $D_{1,1}$ and $L$ in \cref{subsec:twists} are analogues of these.

\emph{Hecke operators and products.}
For vector bundles on a curve over a finite field, Kapranov, Schiffmann and Vasserot \cite[Proposition~2.7]{KSV12} showed that the product of the Hall algebra is a morphism of modules over the Hecke algebra.
For the Hecke operator of the modifications of length one at a point, this is a product rule.
Braverman and Gaitsgory \cite[Theorem~2.3.7]{BG02} proved that the geometric Eisenstein series functors are compatible with the Hecke functors in the same way.
For operators along closed braids in torus bundles, which are traces over Hecke functors, we proved a product rule in \cite[Theorem~4.2]{Ada27}.
Here, we prove it for operators along the knots in a piece $X$, with Chern classes inserted.

\subsection{Outline}\label{subsec:outline}

\Cref{sec:setting} defines the two spaces and the operators.
\Cref{sec:piece,sec:interior} construct the sheaf $\bS_N$ and the operators of knots in the interior of $N$.
\Cref{sec:product} defines the product, and \cref{sec:product-rule} shows that the operators are derivations.
\Cref{sec:comparison} proves \cref{thm:comparison}, and \cref{sec:representations} treats the other representations of $\GL_n$.
\Cref{sec:knots} proves \cref{thm:knots}, and \cref{sec:cuts} proves \cref{thm:cuts}.
\Cref{sec:questions} contains open questions.

\subsection{Notation}\label{subsec:notation}

Stacks are over $\C$, except for the stacks of flat unitary bundles and the real analytic stacks in \cref{sec:piece}.
On the automorphic side, sheaves are for the analytic topology, and on the spectral side, we use ind-coherent sheaves on derived algebraic stacks.
Functors are derived, and degrees are cohomological.
The degree of a vector bundle is always called the degree of the bundle.
We write $\cE^\vee$ for the dual bundle and $\overline{\cE}$ for the complex conjugate bundle.

\subsection{AI disclosure}\label{subsec:ai}

The proofs of the main results were found with GPT-6.3 Astra and Claude Opus~5.6.
The text, the comparison with the literature and checks of the arguments were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research and is responsible for the submission.
\section{The two spaces and their operators}\label{sec:setting}

We define the spaces $\Vaut_n(M)$ and $\Vspec_n(M)$ and the operators on them.
We also compute the sheaf $\bS_Z$ of a solid torus and the operators along loops in the cutting torus.

\subsection{Inputs from the literature}\label{subsec:inputs}
We use the following results, besides general facts cited in place.
For a topological stack $\mathcal Y$, let $\Shv(\mathcal Y)$ be the category of sheaves on $\mathcal Y$ with values in the unbounded derived category of complex vector spaces.
If $\mathcal Y$ is a manifold, then this is the unbounded derived category of sheaves of complex vector spaces.
\begin{enumerate}[label=\textup{(Aut\arabic*)},leftmargin=*,widest=5]
\item\label{in:operations} \emph{Operations on sheaves.} For topological Artin stacks, there are the functors $f^*$, $f_*$, $f_!$, $f^!$ and $\otimes$ on the categories $\Shv(\mathcal Y)$. They satisfy base change for $f_!$ and $f^*$, the projection formula, homotopy invariance for vector bundles, and descent along smooth surjections. There are exact triangles for a closed substack and its open complement. If $f$ is smooth, then $f^!\simeq f^*\otimes\omega_f$, where $\omega_f$ is the orientation local system of the relative tangent bundle (for maps of stacks, of the relative tangent complex), shifted by the relative real dimension \cite[Theorem~1.2, in particular (ix), (x) and footnote~13, and Proposition~1.3]{Kha25}. The footnote is for differentiable maps, and all smooth maps to which we apply this formula are maps of differentiable stacks. The construction is in \cite[Section~8]{Kha25a}, and for spaces in \cite{Vol25}. No finiteness condition on the sheaves is needed.
\item\label{in:hecke} \emph{Hecke functors.} Let $F$ be a nilpotent sheaf on $\Bun_n(E)$. The family of its Hecke transforms at one or several points of $E$ has singular support in the product of the nilpotent cone and the zero section, also where points coincide \cite[Theorem~6.1.1]{NY16}. So the Hecke functors preserve nilpotent sheaves and are locally constant in the points. At every point, the tensor category $\mathrm{Rep}(\GL_n)$ of finite-dimensional representations acts on $\Shv_{\cN}(\Bun_n(E))$. The transport along a path of points is natural in $F$ and is an isomorphism between these actions, and it identifies the action at several points with the action of the tensor product at one point \cite[Propositions~6.3.2 and~6.3.3]{NY16}. All these actions come from an action of the tensor category of perfect complexes on $\Loc_n(E)$. A representation at the point $y$ acts through the corresponding vector bundle on $\Loc_n(E)$ \cite[Theorem~6.3.5]{NY16}. With a suitable convention for the direction of loops, the monodromy of $y$ along a loop acts through the holonomy of this vector bundle \cite[Proposition~6.3.3 and the proof of Theorem~6.3.5]{NY16}.
\item\label{in:satake} \emph{The Satake category.} Let $L^+\GL_n$ be the group of invertible matrices over $\C[[z]]$. By the geometric Satake equivalence, $\mathrm{Rep}(\GL_n)$ is equivalent, as a symmetric monoidal category, to the category of $L^+\GL_n$-equivariant perverse sheaves on the affine Grassmannian with the convolution product \cite{MV07,Zhu16}. The standard representation $\St$ corresponds to the constant sheaf, shifted by $n-1$, on a projective space of lattices that differ from the standard lattice by length one. In particular, the maps of degree zero between the unit and the sheaf of $\St^*\otimes\St$ form a line in each direction. The symmetry of $\St\otimes\St$ at one point is given by fusion. It is the transport to two different points, followed by the interchange of the two functors and by the transport back, up to the sign $(-1)^{n-1}$ that the shift of the kernel introduces \cite[Section~5, in particular (5.11), and Proposition~6.3]{MV07}.
\item\label{in:semistable} \emph{Semistable bundles of degree zero.} We use the compact generator of the category of nilpotent sheaves on semistable bundles and its endomorphisms \cite[Theorem~3.10 and Lemma~8.10]{Ada27}. We also use that the extension by zero from the semistable bundles preserves nilpotent sheaves \cite[Proposition~3.6]{Ada27}. These statements depend on inputs that are listed in \cite[Section~2.4]{Ada27}.
\end{enumerate}
\begin{enumerate}[label=\textup{(Spec\arabic*)},leftmargin=*,widest=3]
\item\label{in:indcoh} \emph{Ind-coherent sheaves.} For quasi-compact derived stacks almost of finite type with affine diagonal, such as the quotient of a quasi-projective derived scheme almost of finite type by a linear algebraic group, there are the push-forward and the functor $(-)^!$ on ind-coherent sheaves. They satisfy base change and the projection formula, and the push-forward and the functor $\Gamma$ of sections commute with colimits \cite[Theorem~5.9]{BZN13}. If $f$ is proper and schematic, then $f_*$ is left adjoint to $f^!$ \cite[Section~1.1]{BZN13}.
\item\label{in:support} \emph{Singular support.} We use the definition of ind-coherent sheaves with a given singular support on a quasi-smooth stack \cite[Sections~8.1 and~8.2]{AG15}. We also use the action of the ind-coherent sheaves on a self-intersection and the generation of the subcategory for a given support \cite[Sections~9.1, 9.2 and~9.4, Corollary~9.4.3]{AG15}. These statements are for global complete intersections, such as $\Loc_n(S^2)$, which is the quotient of a derived self-intersection of a point in $\gl_n$ by $\GL_n$. For the local models, we use Koszul duality \cite[Proposition~12.4.2 and Section~12.5.1]{AG15}.
\end{enumerate}

\subsection{The pairing and the sheaves of the pieces}\label{subsec:pairing}
We first explain why we expect the formula in \cref{conj:pieces} and what the object $\bS_X$ should be.
For a closed oriented surface $C$ with a complex structure, the Betti geometric Langlands conjecture predicts an equivalence between $\Shv_{\cN}(\Bun_n(C))$ and the category of ind-coherent sheaves with nilpotent singular support on $\Loc_n(C)$ \cite[Conjecture~1.5]{BZN16}.
Let $M=X\cup_CY$.
A local system on $M$ consists of local systems on $X$ and on $Y$ with an isomorphism of their restrictions to $C$, so that
\[
\Loc_n(M)=\Loc_n(X)\times_{\Loc_n(C)}\Loc_n(Y) .
\]
By base change, the sections of $\omega$ on $\Loc_n(M)$ are a pairing of the push-forwards of $\omega$ from $\Loc_n(X)$ and from $\Loc_n(Y)$ to $\Loc_n(C)$.
Hence $\bS_X$ should correspond to the push-forward from $\Loc_n(X)$, with nilpotent support.
This consideration only motivates our definitions.
We do not use a Langlands equivalence in any proof.

\subsubsection*{Nilpotent sheaves}
Let $\mathcal Y$ be $\Bun_n(E)$ or an open substack.
The objects of $\Shv_{\cN}(\mathcal Y)$ are the complexes whose pull-backs to smooth charts have nilpotent singular support.
On a chart, there is a stratification such that all these complexes are locally constant along its strata \cite[Section~2.4, (Aut1)]{Ada27}.
A \emph{local system} on a stack such as $\Pic^0(E)^n$ is a complex of sheaves whose cohomology sheaves are locally constant.
For $F,G\in\Shv_{\cN}(\mathcal Y)$, we put
\[
\pair FG=R\Gamma_c(\mathcal Y,F\otimes G),
\]
where $R\Gamma_c=f_!$ for the map $f$ from $\mathcal Y$ to a point.
This pairing is symmetric and preserves colimits in both arguments.
Let $\PN$ be the left adjoint of the inclusion of $\Shv_{\cN}(\mathcal Y)$ into $\Shv(\mathcal Y)$.

The next two lemmas show that $\PN$ exists and that the pairing does not distinguish $K$ and $\PN K$.
Our complexes can be unbounded with infinite-dimensional stalks, so that we cannot use the biduality of constructible sheaves.
Let $\omega=f^!\C$ be the dualizing complex, and for a sheaf $F$ let $\mathbf DF=R\mathcal Hom(F,\omega)$.

\begin{lemma}\label{lem:dual-support}
Let $F$ be a complex of sheaves on a real analytic manifold $Y$.
Then the singular support of $\mathbf DF$ is contained in the image of the singular support of $F$ under the multiplication by $-1$.
\end{lemma}

\begin{proof}
The idea is that the sections of $\mathbf DF$ are dual to the sections of $F$ with compact support.
These sections do not change if an open set moves in directions outside the singular support.

Let $\xi$ be a covector at a point of $Y$ such that $-\xi$ is not in the singular support of $F$.
Let $f$ be a continuously differentiable function near a point $y$ such that $f(y)=0$ and $df(y)$ is close to $\xi$.
We have to show that the stalk of $R\Gamma_{\{f\ge0\}}\mathbf DF$ at $y$ is zero \cite[Section~2.5]{Ada27}.
For an open set $U$, adjunction gives
\[
R\Gamma_{\{f\ge0\}}(U,\mathbf DF)=R\Gamma_c\bigl(U\cap\{f\ge0\},F\bigr)^\vee .
\]
Let $B$ be a small open ball around $y$.
We choose a smooth function $\varphi\ge0$ with compact support in $B$ and $\varphi(y)>0$, such that $\varphi$ and $d\varphi$ are small.
The stalk can be computed with the sets $U=\{x\in B\mid f(x)<\varphi(x)\}$, because $B$ is arbitrarily small.
For this $U$, the set $U\cap\{f\ge0\}$ is
\[
L=\{x\in B\mid0\le f(x)<\varphi(x)\}.
\]
So it suffices to show that $R\Gamma_c(L,F)=0$.

Let $B'\subset B$ be a closed ball whose interior contains the support of $\varphi$.
For $0\le s\le1$, let $A_s=\{x\in B'\mid f(x)\ge s\varphi(x)\}$.
These sets are compact, and $L=A_0\smallsetminus A_1$.
Hence $R\Gamma_c(L,F)$ is the fiber of the restriction from $R\Gamma(A_0,F)$ to $R\Gamma(A_1,F)$.
For a slightly larger open ball $B''\subset B$ and $\varepsilon>0$, let
\[
U_{s,\varepsilon}=\{x\in B''\mid f(x)>s\varphi(x)-\varepsilon\} .
\]
For fixed $s$, these sets form a basis of the neighborhoods of $A_s$.
For fixed $\varepsilon$ and $B''$, they increase if $s$ decreases, and they change only in the support of $\varphi$.
Near a boundary point in this support, $U_{s,\varepsilon}$ is given by $g<0$ for the function $g=s\varphi-\varepsilon-f$.
The covector $dg=s\,d\varphi-df$ is close to $-\xi$, so that the stalk of $R\Gamma_{\{g\ge0\}}F$ is zero there.
We apply the non-characteristic deformation lemma for unbounded complexes \cite[Theorem~2.3]{RS18} to the increasing family of the sets $U_{1-t,\varepsilon}$ for $0\le t\le1$, which we extend by constant families to all $t\in\mathbb R$.
So the restriction from $R\Gamma(U_{0,\varepsilon},F)$ to $R\Gamma(U_{1,\varepsilon},F)$ is an isomorphism.
In the colimit over $\varepsilon$ and $B''$, we obtain $R\Gamma(A_0,F)\simeq R\Gamma(A_1,F)$, and hence $R\Gamma_c(L,F)=0$.
\end{proof}

\begin{lemma}\label{lem:projection}
Let $\mathcal Y$ be $\Bun_n(E)$ or an open substack.
The functor $\PN$ exists.
For every sheaf $K$ on $\mathcal Y$ and every $F\in\Shv_{\cN}(\mathcal Y)$, the map $K\to\PN K$ induces an isomorphism $R\Gamma_c(\mathcal Y,K\otimes F)\simeq\pair{\PN K}F$, which is natural in $K$ and in $F$.
\end{lemma}

\begin{proof}
We first work on a chart, which is a real analytic manifold.
We choose a stratification $\mathfrak S$ of the chart for nilpotent complexes, as in \cite[Section~2.4, (Aut1)]{Ada27}, such that the conormal spaces of its strata contain the nilpotent cone and satisfy the condition of \cite[Appendix~A.1.3]{NY21}.
The complexes that are locally constant along the strata of $\mathfrak S$ form a presentable category, which is glued from categories of local systems.
It is closed under limits and colimits in all sheaves, because it is defined by a condition on the singular support \cite[Section~2.4, (Aut1)]{Ada27}.

Such a complex $F$ is nilpotent if and only if $m_f(F)=0$ for a set of functors $m_f$.
Here, $(y,\xi)$ is a smooth point of the union of the conormal spaces that is not in the nilpotent cone, and $f$ is a function with $f(y)=0$ whose differential meets this union transversely at $(y,\xi)$.
For a small ball $B$ around $y$, the complex $m_f(F)$ is the fiber of the restriction from $R\Gamma(B,F)$ to $R\Gamma(B\cap\{f<0\},F)$ \cite[Appendix~A.1.3]{NY21}.
Since $f$ is transverse to the fixed stratification, the functors $m_f$ preserve limits and colimits on this category. This is \cite[Lemma~A.1.5]{NY21} for the union of the conormal spaces as the given Lagrangian subset.
These statements are formulated for sheaves of rational vector spaces.
They hold for complex coefficients, because the functor that forgets the complex structure preserves limits and colimits, is conservative, and does not change sections and singular supports.

So the nilpotent sheaves on a chart are the common kernel of a set of functors that preserve colimits between presentable categories.
Hence they form a presentable category closed under limits and colimits in all sheaves.
Pull-back along smooth maps preserves limits and colimits.
By smooth descent, the same statements hold for $\Shv_{\cN}(\mathcal Y)\subset\Shv(\mathcal Y)$.
So the inclusion has a left adjoint by the adjoint functor theorem.

For the second statement, the map is natural in $K$ and $F$, because $K\to\PN K$ is natural in $K$.
To show that it is an isomorphism, we dualize.
Since $f_!$ is left adjoint to $f^!$, the dual of the complex $R\Gamma_c(\mathcal Y,K\otimes F)$ is
\[
\Hom(K\otimes F,\omega)=\Hom(K,\mathbf DF),
\]
and this identification is natural in $K$.
On a smooth chart, the pull-back of $\mathbf DF$ is the dual of the pull-back of $F$, up to a shift and an orientation.
The nilpotent cone is stable under the multiplication by $-1$.
So $\mathbf DF$ is nilpotent by \cref{lem:dual-support}.
Hence the composition with $K\to\PN K$ is an isomorphism from $\Hom(\PN K,\mathbf DF)$ to $\Hom(K,\mathbf DF)$.
This isomorphism is the dual of the map from $R\Gamma_c(\mathcal Y,K\otimes F)$ to $\pair{\PN K}F$.
A map of complexes of vector spaces is an isomorphism if its dual is one.
\end{proof}

Let $\Bun_n^{ss}(E)$ be the open substack of the semistable bundles of degree zero, and let $j$ be its inclusion into $\Bun_n(E)$.
By \ref{in:semistable}, the functor $j_!$ preserves nilpotent sheaves.
For a sheaf $K$ on $\Bun_n^{ss}(E)$ and a nilpotent sheaf $F$ on $\Bun_n(E)$, we have $\Hom(j_!K,F)=\Hom(K,j^*F)$.
Hence
\begin{equation}\label{eq:projection-open}
\PN(j_!K)=j_!\PN(K).
\end{equation}
By the projection formula,
\begin{equation}\label{eq:pairing-open}
\pair{F}{j_!G}=\pair{j^*F}{G}\qquad\text{for }F\in\Shv_{\cN}(\Bun_n(E)),\ G\in\Shv_{\cN}(\Bun_n^{ss}(E)).
\end{equation}
So if one argument is an extension by zero from $\Bun_n^{ss}(E)$, then we can compute the pairing on $\Bun_n^{ss}(E)$.
In this case, we also write $G$ for $j_!G$.

\subsubsection*{The sheaves of the pieces}
We now define the objects that we attach to a solid torus and to $N$.

\begin{definition}\label{def:pieces}
Let $Z$ be a solid torus with boundary $E$, or $Z=N$.
The stack $\cB_n(Z)$ and the map $k_Z\colon\cB_n(Z)\to\Bun_n(E)$ are as follows.
\begin{enumerate}
\item\label{it:piece-solid} If $Z$ is a solid torus, then $\cB_n(Z)$ is the stack of flat unitary bundles of rank $n$ on $Z$, and $k_Z$ is the restriction to $E$.
\item\label{it:piece-twisted} If $Z=N$, then $\cB_n(N)$ is the stack of pairs $(\cE,h)$ of a vector bundle $\cE$ of rank $n$ on $E$ and a hermitian isomorphism $h\colon\cE\simeq\tau^*\overline{\cE}^{\vee}$, and $k_N$ forgets $h$ (\cref{subsec:real-stack}).
\end{enumerate}
The \emph{sheaf of the piece} $Z$ is $\bS_Z=\PN(k_{Z!}\C)$.
\end{definition}
In \ref{it:piece-solid}, a flat unitary bundle on $E$ defines a holomorphic vector bundle, which is a point of $\Bun_n(E)$.
Since $\pi_1(Z)\simeq\Z$, the stack $\cB_n(Z)$ is the quotient $[U(n)/U(n)]$ for the action by conjugation.

By \cref{lem:projection} and the projection formula, for every $F\in\Shv_{\cN}(\Bun_n(E))$,
\begin{equation}\label{eq:piece-pairing}
\pair{\bS_Z}F\simeq R\Gamma_c\bigl(\cB_n(Z),k_Z^*F\bigr).
\end{equation}

\begin{definition}\label{def:vaut}
For $M=X\cup_EH$ as in \cref{subsec:results}, let $\Vaut_n(M)=H^\bullet\pair{\bS_X}{\bS_H}$.
\end{definition}

\begin{lemma}\label{lem:compact-supports}
Let a Lie group $K$ act smoothly on a manifold $Y$, and let $\cM$ be a local system on $[Y/K]$.
Let $Y_K$ be the Borel construction, and let $\ori$ be the product of the orientation characters of $Y$ and of the Lie algebra of $K$.
Then
\[
R\Gamma_c([Y/K],\cM)\simeq C_\bullet(Y_K;\cM\otimes\ori)[\dim K-\dim Y].
\]
This isomorphism is natural in $\cM$ and for isomorphisms of pairs $(Y,K)$, which act on $\ori$ through their effect on the orientations of $Y$ and of the Lie algebra of $K$.
For an open subset of $Y$ that is stable under $K$, it carries the extension by zero to the map of chains given by the inclusion.
\end{lemma}

\begin{proof}
Let $f$ be the map from $[Y/K]$ to a point, and let $d=\dim Y-\dim K$.
The map $f$ is smooth.
The relative tangent bundle of $Y\to[Y/K]$ is the product of $Y$ with the Lie algebra of $K$, so that $f^!\C=\ori[d]$.
Indeed, the composite $Y\to[Y/K]\to\mathrm{pt}$ is a map of manifolds, for which the formula in \ref{in:operations} is classical, and $Y\to[Y/K]$ is locally the projection from a product with $K$. All identifications are equivariant for $K$.
Hence the functor $f_\sharp=f_!(-\otimes f^!\C)$ is left adjoint to $f^*$.
By smooth descent along $Y\to[Y/K]$, $f_\sharp\cM$ is the colimit over $m$ of the same functor for the manifolds $Y\times K^m$.
For a manifold, this left adjoint on local systems is given by the chains with coefficients.
Hence $f_\sharp\cM=C_\bullet(Y_K;\cM)$.
Since $\ori\otimes\ori$ is trivial, $f_!\cM=f_\sharp(\cM\otimes\ori)[-d]$.
An isomorphism of pairs $(Y,K)$ induces isomorphisms of all objects in this argument, and it acts on $f^!\C$ through the orientations.
For an open embedding $j$, we have $j^!=j^*$, so the extension by zero is the counit of the adjunction of $j_\sharp=j_!$ and $j^*$.
On chains, this is the map given by the inclusion.
\end{proof}

\subsection{Semistable bundles of degree zero}\label{subsec:semistable}
We describe the nilpotent sheaves on $\Bun_n^{ss}(E)$ as modules over an algebra, and we express the pairing by a tensor product.
Let $\Fl_n$ be the stack of semistable bundles of degree zero with a full flag whose subquotients $\cL_1,\dots,\cL_n$ have degree zero.
It has the map $\flmap$ to $\Bun_n^{ss}(E)$, which forgets the flag, and the map $\gr=(\cL_1,\dots,\cL_n)$ to $\Pic^0(E)^n$.
The map $\flmap$ is representable and proper.
Put $\Ind=\flmap_!\gr^*$.
This functor sends local systems to nilpotent sheaves \cite[proof of Theorem~3.10]{Ada27}.

\subsubsection*{Loops}
We fix a point $o\in E$.
The Abel--Jacobi map $y\mapsto\cO(y-o)$ from $E$ to $\Pic^0(E)$ induces an isomorphism
\begin{equation}\label{eq:loops-picard}
\pi_1(E)\simeq\pi_1(\Pic^0(E)),
\end{equation}
which does not depend on $o$.
We identify the two groups by this isomorphism throughout and write $\Z^2$ for both.
For every line bundle $\cL$ of degree $-1$, the map $y\mapsto\cL(y)$ induces the same isomorphism.
Since $\pi_1(\Pic^0(E))=H^1(E;\Z)$, the isomorphism \eqref{eq:loops-picard} is Poincar\'e duality, up to a sign that depends on conventions.

For $\gamma\in\Z^2$ and $1\le i\le n$, let $\gamma_i\in\Z^{2n}$ be $\gamma$ in the $i$-th factor.
On a local system $\cM$ on $\Pic^0(E)^n$, let $\gamma_i$ act by the transport along the loop $\gamma$ in the $i$-th factor.
Since $\Pic^0(E)^n$ is a group, this is an automorphism of $\cM$, natural in $\cM$.

We say that line bundles are \emph{different} if they are not isomorphic.
We choose different line bundles $\cL_1,\dots,\cL_n$ of degree zero, and we put
\[
x=(\cL_1,\dots,\cL_n)\in\Pic^0(E)^n,\qquad\cE=\cL_1\oplus\dots\oplus\cL_n .
\]
Let $\cU$ be the universal local system on $\Pic^0(E)^n$ with the base point $x$, whose stalk at $x'$ is the complex of chains on the space of paths from $x$ to $x'$.
Let $\Lambda_n=\End(\Ind(\cU))$.

Let $\sfW_n=(\Z^2)^n\rtimes S_n$, where $S_n$ permutes the factors.
This group acts on $(\mathbb R^2)^n$ by translations and permutations.
We write $E=\mathbb R^2/\Z^2$ and consider the covering $(u_i)_i\mapsto(\cO(o-u_i))_i$ from $(\mathbb R^2)^n$ to the space of $n$-tuples of line bundles of degree zero.
Let $\ell$ be a point over $x$.
A loop at $\cE$ of sums of $n$ different line bundles lifts to a path from $\ell$ to $g(\ell)$ for an element $g\in\sfW_n$, which we call the \emph{deck element} of the loop.
Every element of $\sfW_n$ is the deck element of a loop \cite[proof of Theorem~3.10]{Ada27}.
For example, if the $i$-th line bundle moves along $\gamma$, then the deck element of the loop is $\gamma_i^{-1}$.

We also write $\cE$ for the map from a point to $\Bun_n^{ss}(E)$, so that $F_\cE=\cE^*F$ is the stalk of $F$.
For a loop $c$ at $\cE$, let $T_c$ be the transport along $c$ on $F_\cE$.
Products of loops are read from right to left.

\begin{proposition}\label{prop:semistable}
With the notation of \cref{subsec:semistable}, the functor $F\mapsto F_\cE$, the stalk at a sum $\cE$ of $n$ different line bundles of degree zero, is an equivalence from $\Shv_{\cN}(\Bun_n^{ss}(E))$ to the category of $\Lambda_n$-modules.
The cohomology of $\Lambda_n$ is $(\C[\Z^{2n}]\otimes\Lambda[\varepsilon_1,\dots,\varepsilon_n])\rtimes S_n$ with $\deg\varepsilon_i=-1$, where $S_n$ permutes the $\varepsilon_i$ without a further sign.
In particular, it is zero in positive degrees, and $H^0(\Lambda_n)=\C[\sfW_n]$.
An element $g\in\sfW_n$ acts on $H^\bullet(F_\cE)$ by the transport $T_c$ along the loops $c$ with the deck element $g^{-1}$.
The pairing is $\pair FG=F_\cE\otimes_{\Lambda_n}G_\cE$, where the right module structure of $F_\cE$ comes from an isomorphism of $\Lambda_n$ with the opposite algebra.
On $H^0(\Lambda_n)=\C[\sfW_n]$, this isomorphism is the involution that inverts the elements of $\sfW_n$.
\end{proposition}
We call the isomorphism with the opposite algebra the \emph{anti-involution} of $\Lambda_n$, although we only show that it is an involution on $H^0(\Lambda_n)$.

\begin{proof}
Let $\mathcal G=\Ind(\cU)$.
By \ref{in:semistable}, $\mathcal G$ is a compact generator of $\Shv_{\cN}(\Bun_n^{ss}(E))$.
So $F\mapsto\Hom(\mathcal G,F)$ is an equivalence to the category of right modules over $\Lambda_n$.
The cohomology of $\Lambda_n$ is computed in \cite[Lemma~8.10]{Ada27}.

\emph{The generator and the stalk.}
By adjunction, $\Hom(\mathcal G,F)$ is the stalk of $\gr_*\flmap^!F$ at $x$.
Since the $\cL_i$ are different, $\flmap$ is \'etale and $\gr$ is a local isomorphism at $\cE$ with the flag given by $x$.
Moreover, $\gr_*\flmap^!F$ is locally constant, and its stalk at $x$ is $F_\cE$ \cite[proof of Theorem~3.10]{Ada27}.
So $\Hom(\mathcal G,F)=F_\cE$.
Near $\cE$, the stack $\Bun_n^{ss}(E)$ is the product of a complex manifold of dimension $n$ with the classifying stack of $(\C^\times)^n$.
The shifts for the two factors cancel, so that $\cE^!F=\cE^*F=F_\cE$ with the complex orientations.
Hence
\[
\Hom\bigl(\PN(\cE_!\C),F\bigr)=\Hom(\cE_!\C,F)=\cE^!F=\Hom(\mathcal G,F),
\]
and $\mathcal G\simeq\PN(\cE_!\C)$ by the Yoneda lemma.
\Cref{lem:projection} gives
\begin{equation}\label{eq:generator-pairing}
\pair{\mathcal G}F=R\Gamma_c\bigl(\mathrm{pt},\cE^*F\bigr)=F_\cE .
\end{equation}

\emph{Two actions.}
The algebra $\Lambda_n$ acts on $F_\cE$ in two ways: from the right on $\Hom(\mathcal G,F)$ by composition, and from the left on $\pair{\mathcal G}F$ by functoriality.
We compare these actions through transport.
Let $c$ be a loop at $\cE$ of sums of different line bundles.
By the Yoneda lemma, there is a unique automorphism $m_c$ of $\mathcal G$ in the homotopy category such that the transport of $\cE^!F=\Hom(\mathcal G,F)$ along $c$ is the composition with $m_c^{-1}$ for all $F$.
Then $m_{cc'}=m_cm_{c'}$.

We claim that $m_c$ acts on $\pair{\mathcal G}F$ by $T_c$.
The dual of $\pair{\mathcal G}F$ is $\Hom(\mathcal G,\mathbf DF)=\cE^!\mathbf DF=(F_\cE)^\vee$.
The transport of $\cE^!\mathbf DF$ along $c$ is the dual of $T_c^{-1}$, and it is the composition with $m_c^{-1}$.
This composition is the dual of the action of $m_c^{-1}$ on $\pair{\mathcal G}F$.
So $m_c^{-1}$ acts by $T_c^{-1}$, which proves the claim.
Hence the left action of $m_c$ is the right action of $m_c^{-1}$.

By \cite[Theorem~3.10(b)]{Ada27}, the map that sends the inverse of the deck element of $c$ to $m_c$ is an isomorphism $\C[\sfW_n]\simeq H^0(\Lambda_n)$.
In this source, the covering is $(u_i)_i\mapsto(\cO(u_i-o))_i$.
We compose the isomorphism with the automorphism of $\sfW_n$ that inverts $\Z^{2n}$ and fixes $S_n$.
This proves the formula for the action of $g$ on the left module $\pair{\mathcal G}F$.

\emph{The anti-involution.}
For $F=\mathcal G$, the left action of $\Lambda_n$ on $\pair{\mathcal G}{\mathcal G}=\Lambda_n$ through the first argument commutes with the action through the second argument, which is the left multiplication.
So the former is the right multiplication by the image under a homomorphism $\iota$ from $\Lambda_n$ to the opposite algebra.
Since $\mathcal G$ is a generator, the left action of $a\in\Lambda_n$ on $F_\cE$ is the right action of $\iota(a)$ for every $F$.
Here, we pass between left modules over an algebra and right modules over its opposite with the usual signs for elements of odd degree.
By the comparison of the two actions, $\iota(g)=g^{-1}$ for $g\in\sfW_n$.
It remains to show that $\iota$ is an isomorphism.
The interchange of the two arguments gives an isomorphism $\mathsf s$ of $\pair{\mathcal G}{\mathcal G}=\Lambda_n$ with $\mathsf s(a)=u\,\iota(a)$ and $\mathsf s(\iota(a))=a\,u$ on cohomology for $u=\mathsf s(1)\in H^0(\Lambda_n)$.
Since $\mathsf s^2=1$, we have $u\,\iota(u)=1$.
The formula for $\iota(g)$ shows that $\iota^2=1$ on $H^0(\Lambda_n)$.
So $a\,u=\mathsf s(\iota(a))=u\,\iota^2(a)$ for all $a$ in the cohomology of $\Lambda_n$, and for $a=\iota(u)$, we obtain $\iota(u)\,u=u\,\iota(u)=1$.
Therefore, $u$ is a unit, $\iota^2$ is the conjugation by $u^{-1}$, and $\iota$ is an isomorphism.
Hence $\iota$ identifies right modules with left modules, and the first statement holds for the left modules $F_\cE=\pair{\mathcal G}F$.

\emph{The pairing.}
We regard $F_\cE=\Hom(\mathcal G,F)$ as a right module and $G_\cE=\pair{\mathcal G}G$ as a left module.
The functoriality of the pairing defines a natural map from $F_\cE\otimes_{\Lambda_n}G_\cE$ to $\pair FG$.
Both sides preserve colimits in $F$.
For $F=\mathcal G$, the map is the identity of $\pair{\mathcal G}G$.
Since $\mathcal G$ generates the category, the map is an isomorphism for all $F$.
\end{proof}

From now on, $F_\cE$ denotes the left module.
The loop in which the $i$-th line bundle moves along $\gamma$ has the deck element $\gamma_i^{-1}$, so that $\gamma_i\in\sfW_n$ acts on $H^\bullet(F_\cE)$ by the transport along this loop.
This agrees with the action of $\gamma_i$ on local systems.

In terms of modules, the local systems on $\Pic^0(E)^n$ are the modules over $\End(\cU)=\Lambda_1^{\otimes n}$, and $\Ind(\cU)$ corresponds to the free module $\Lambda_n$.
Since $\Ind$ preserves colimits, it corresponds to the induction of modules along the homomorphism $\Lambda_1^{\otimes n}\to\Lambda_n$ that $\Ind$ defines.
On cohomology, the image of this homomorphism is the subalgebra $\C[\Z^{2n}]\otimes\Lambda[\varepsilon_1,\dots,\varepsilon_n]$.
Indeed, if only the $\cL_i$ move, without a permutation, then the transport of $\Ind(\cU)$ is induced by that of $\cU$, and the scalars in the $i$-th summand come from $\cU$ as well.

We say that $F$ is \emph{in the heart} if $F_\cE$ is concentrated in degree zero.
It is then determined by the representation $F_\cE$ of $\sfW_n$.
Indeed, $\Lambda_n$ has no cohomology in positive degrees, so that the modules in degree zero form an abelian category, which is the category of modules over $H^0(\Lambda_n)$.
Between two sheaves in the heart, there are no maps of negative degree, and the maps of degree zero are the homomorphisms of representations.

Let $\cM$ be a local system in degree zero on $\Pic^0(E)^n$.
The flags of $\cE$ in $\Fl_n$ are given by the orders of the $\cL_i$.
So the stalk of $\Ind(\cM)$ at $\cE$ is the sum of the stalks of $\cM$ at the points $(\cL_{\sigma(1)},\dots,\cL_{\sigma(n)})$ for $\sigma\in S_n$.
The group $\sfW_n$ permutes these $n!$ summands transitively, and $\Z^{2n}$ is the stabilizer of the summand $\cM_x$.
Hence $\Ind(\cM)$ is in the heart, and
\begin{equation}\label{eq:induced-module}
\Ind(\cM)_\cE=\C[\sfW_n]\otimes_{\C[\Z^{2n}]}\cM_x .
\end{equation}

\subsection{Solid tori}\label{subsec:solid-tori}
We compute the pairing of $\bS_Z$ with induced sheaves and then the sheaf $\bS_Z$ itself.
The essential point is that a subbundle of degree zero of a flat unitary bundle is flat.

\begin{proposition}\label{prop:solid-pairing}
Let $Z$ be a solid torus with boundary $E$.
For every local system $\cM$ on $\Pic^0(E)^n$, there is an isomorphism
\begin{equation}\label{eq:solid-pairing}
\pair{\Ind(\cM)}{\bS_Z}\simeq R\Gamma_c\bigl(\cB_1(Z)^n,(k_{Z,1}^n)^*\cM\bigr),
\end{equation}
which is natural in $\cM$, where $k_{Z,1}\colon\cB_1(Z)\to\Pic^0(E)$ is the map $k_Z$ for $n=1$.
\end{proposition}

\begin{proof}
A flat unitary bundle on $E$ is a direct sum of flat line bundles, so that $k_Z$ has values in $\Bun_n^{ss}(E)$.
By \eqref{eq:piece-pairing}, base change and the projection formula, the left side is
\[
R\Gamma_c\bigl(\cB_n(Z),k_Z^*\flmap_!\gr^*\cM\bigr)=R\Gamma_c\bigl(\cB_n(Z)\times_{\Bun_n(E)}\Fl_n,\gr^*\cM\bigr).
\]
We show that the fiber product is $\cB_1(Z)^n$.
Let $Q$ be its pull-back along $U(n)\to[U(n)/U(n)]=\cB_n(Z)$.
A point of $Q$ consists of a matrix $g\in U(n)$ and a full flag of the corresponding bundle $\cE_g$ on $E$ whose subquotients have degree zero.

We have $\cE_g=\bigoplus_a\cL_a\otimes V_a$, where the $V_a\subset\C^n$ are the eigenspaces of $g$ and the $\cL_a$ are line bundles of degree zero.
Different eigenvalues give different line bundles, because a holomorphic line bundle of degree zero has only one flat unitary connection up to isomorphism.
The semistable bundles of degree zero form an abelian category, in which the $\cL_a$ are simple objects.
So a subbundle of degree zero of $\cE_g$ has the form $\bigoplus_a\cL_a\otimes V_a'$ with $V'_a\subset V_a$.
Hence the flags in $Q$ over $g$ correspond to the full flags of $\C^n$ that $g$ preserves.

A full flag of $\C^n$ is the same as an ordered orthogonal decomposition into lines, and the unitary matrices that preserve the flag are diagonal for this decomposition.
Let $T=U(1)^n$ be the group of diagonal matrices. Since $T$ is abelian, its action on itself by conjugation is trivial.
The pairs of $g$ and a flag that $g$ preserves form the space $U(n)\times_TT$.
We obtain a continuous $U(n)$-equivariant bijection from this compact space to $Q$.
Since $\flmap$ is representable and proper, $Q$ is Hausdorff.
So the bijection is a homeomorphism.
The quotient by $U(n)$ is $[T/T]=\cB_1(Z)^n$, and the map $\gr$ becomes $k_{Z,1}^n$.
\end{proof}

\begin{proposition}\label{prop:solid-torus}
Let $Z$ be a solid torus with boundary $E$ and meridian $\mu_Z\in\pi_1(E)$.
The sheaf $\bS_Z$ is the extension by zero of its restriction to $\Bun_n^{ss}(E)$, and this restriction is in the heart.
Its stalk is $K_Z=\C[(\Z^2/\mu_Z)^n]$, where $\Z^{2n}$ acts by translations and $S_n$ by permutations.

Let $\bS_{Z,1}$ be the sheaf for $n=1$.
Over the sums of $n$ different line bundles, a flag is an order of the line bundles.
There is a unique action of $S_n$ on $\Ind(\bS_{Z,1}^{\boxtimes n})$ that permutes these orders together with the factors of $\bS_{Z,1}^{\boxtimes n}$.
For a tuple $x=(\cL_1,\dots,\cL_n)$ of different line bundles of degree zero with the sum $\cE$, \eqref{eq:generator-pairing}, \eqref{eq:solid-pairing} and the K\"unneth formula give an isomorphism
\begin{equation}\label{eq:ordered-stalk}
\varphi_x\colon(\bS_Z)_{\cE}\simeq\bigotimes_{i=1}^n(\bS_{Z,1})_{\cL_i}.
\end{equation}
There is a unique isomorphism
\begin{equation}\label{eq:solid-summand}
\bS_Z\simeq\Ind\bigl(\bS_{Z,1}^{\boxtimes n}\bigr)^{S_n}
\end{equation}
whose component at the order $x$ is $\varphi_x$ for every such $x$.
\end{proposition}

\begin{proof}
The map $k_Z$ has values in $\Bun_n^{ss}(E)$, so that the first statement follows from \eqref{eq:projection-open}.

\emph{The stalk.}
By \eqref{eq:generator-pairing} and \eqref{eq:solid-pairing}, the stalk of $\bS_Z$ at $\cE$ is
\[
\pair{\Ind(\cU)}{\bS_Z}=R\Gamma_c\bigl([T/T],(k_{Z,1}^n)^*\cU\bigr),
\]
where the action of $T=U(1)^n$ on itself by conjugation is trivial.
In \cref{lem:compact-supports}, the dimensions of the manifold and of the group are equal here, and the orientation characters are trivial.
So the stalk is the complex of chains on $T\times BT$ with coefficients in the pull-back of $\cU$.
These are the chains on the homotopy fiber of $k_{Z,1}^n$ over $x$.

A flat unitary line bundle on $E$ extends to $Z$ if and only if its holonomy along $\mu_Z$ is trivial.
For the line bundle $\cO(u-o)$ with $u\in E=\mathbb R^2/\Z^2$ and $o=0$, this holonomy is $\exp(2\pi i\det(\mu_Z,u))$, up to the sign of the exponent.
Since $\mu_Z$ is primitive, it is trivial if and only if $u$ is in the circle $\mathbb R\mu_Z/\Z\mu_Z$.
So up to homotopy, $k_{Z,1}$ is the product of the inclusion of this circle into $E$ with the identity of $BU(1)$.
Its homotopy fiber is the discrete set $\Z^2/\mu_Z$, and the transport along $\gamma\in\pi_1(\Pic^0(E))$ acts on it by the translation by $\gamma$.
Hence the stalk of $\bS_Z$ is in degree zero and has the basis $(\Z^2/\mu_Z)^n$, where $\gamma_i$ acts by the translation by $\gamma$ in the $i$-th factor.

\emph{The change of the order.}
The maps $\varphi_x$ are defined with the universal local system for the base point $x$, so they commute with the transport when the line bundles $\cL_i$ move without becoming isomorphic.
Let $D$ be a small disk around the trivial line bundle in the torus of line bundles of degree zero, which is invariant under $\cL\mapsto\cL^{-1}$.
We trivialize $\bS_{Z,1}$ over $D$ and identify its stalk with $\C[\Z^2/\mu_Z]$, where $1$ is the constant path at the trivial line bundle.
For $x\in D^n$, we regard $\varphi_x$ as a map to $K_Z$.

For $\sigma\in S_n$, let $\sigma x$ be the tuple in which the entry $\cL_i$ is at the place $\sigma(i)$.
It has the same sum $\cE$.
Both $\varphi_x$ and $\varphi_{\sigma x}$ are isomorphisms to the free module $K_Z$ of rank one over $\C[(\Z^2/\mu_Z)^n]$, and the loop $\gamma$ of $\cL_i$ acts by $\gamma_i$ on the first and by $\gamma_{\sigma(i)}$ on the second.
So $\varphi_{\sigma x}=u_\sigma\sigma\varphi_x$ with a unit $u_\sigma$ of this ring.
The space of the tuples of different elements of $D$ is connected, so that $u_\sigma$ does not depend on $x$.
The ring is a ring of Laurent polynomials, and $u_\sigma=c_\sigma v_\sigma$ with $c_\sigma\in\C^\times$ and $v_\sigma\in(\Z^2/\mu_Z)^n$.

We show that $v_\sigma=1$.
The inversion of the group $E$ extends to $Z$, and it acts on all stacks and sheaves in the construction of $\varphi_x$.
On line bundles, it is $\cL\mapsto\cL^{-1}$, which preserves the complex orientations.
So it carries $\varphi_x$ to $\varphi_{x^{-1}}$, and the map on the right side of \eqref{eq:ordered-stalk} is the tensor product of the maps for $n=1$.
For $n=1$, it fixes the constant path up to a sign, and it inverts $\Z^2/\mu_Z$.
Hence on $K_Z$, it is the inversion of $(\Z^2/\mu_Z)^n$ up to a sign, which commutes with $\sigma$.
Since $u_\sigma$ does not depend on $x$, it is invariant under the inversion, so that $v_\sigma=1$.
It follows that $\sigma\mapsto c_\sigma$ is a character of $S_n$.

To show that this character is trivial, we pair $\bS_Z$ with the constant sheaf $\C$ on $\Bun_n^{ss}(E)$.
The constant sheaf is in the heart and corresponds to the trivial representation of $\sfW_n$.
Since $U(n)$ is connected, the orientation characters in \cref{lem:compact-supports} are trivial for $[U(n)/U(n)]$.
So \eqref{eq:piece-pairing} gives
\[
H^0\pair{\bS_Z}{\C}=H^0R\Gamma_c\bigl([U(n)/U(n)],\C\bigr)=H_0\bigl(U(n)_{U(n)};\C\bigr)=\C .
\]
By \cref{prop:semistable}, this space is the space of coinvariants of $\sfW_n$ on the stalk of $\bS_Z$, since $\Lambda_n$ has no cohomology in positive degrees.
The coinvariants of $\Z^{2n}$ are a line, on which $S_n$ acts by $\sigma\mapsto c_\sigma^{\pm1}$.
Since the coinvariants of $\sfW_n$ are not zero, this character is trivial.

\emph{The summand.}
Let $\cM=\bS_{Z,1}^{\boxtimes n}$.
By the case $n=1$, its stalk at $x$ is $K_Z$ as a representation of $\Z^{2n}$.
By \eqref{eq:induced-module}, $\Ind(\cM)$ is in the heart with the stalk $\C[\sfW_n]\otimes_{\C[\Z^{2n}]}K_Z$.
The permutation of the orders and of the factors by $\sigma\in S_n$ acts on this stalk by
\begin{equation}\label{eq:geometric-permutation}
g\otimes v\longmapsto g\sigma^{-1}\otimes\sigma v\qquad\text{for }g\in\sfW_n,\ v\in K_Z .
\end{equation}
This map commutes with $\sfW_n$.
Since $\Ind(\cM)$ is in the heart, it comes from a unique automorphism of $\Ind(\cM)$, and we obtain an action of $S_n$.

Let $\bar g\in S_n$ be the image of $g\in\sfW_n$.
The map $g\otimes v\mapsto\bar g\otimes gv$ is an isomorphism to $\C[S_n]\otimes K_Z$, on which $\sfW_n$ acts diagonally.
Under this isomorphism, $\sigma$ acts by $\bar g\otimes v\mapsto\bar g\sigma^{-1}\otimes v$.
So the $S_n$-invariant part is $K_Z$, a direct summand given by the idempotent $\frac1{n!}\sum_\sigma\sigma$.

On the stalk at $\cE$, the map $m\mapsto(\varphi_{\sigma x}(m))_\sigma$ from $(\bS_Z)_\cE$ to the sum over all orders has invariant values, because $\varphi_{\sigma x}=\sigma\varphi_x$.
It is an isomorphism to the invariant part, and it commutes with $\sfW_n$, since the $\varphi_{\sigma x}$ commute with the transport of ordered tuples.
Both sheaves are in the heart, so it comes from a unique isomorphism of sheaves.
Its component at every order is the prescribed map, by transport.
\end{proof}

For $n=1$, the pairing has a topological description, which also includes the piece $N$.

\begin{proposition}[Rank one]\label{prop:rank-one}
Let $M=X\cup_EH$ be a lens space or a prism manifold.
Then
\[
\Vaut_1(M)\simeq H_\bullet(\Map(M,BU(1));\C)\simeq\C[H_1(M;\Z)]\otimes\C[x]^\vee,\qquad\deg x=2 .
\]
The first isomorphism is given by the gluing equality
\begin{equation}\label{eq:gluing-line-bundles}
\Map(M,BU(1))=\Map(X,BU(1))\times_{\Map(E,BU(1))}\Map(H,BU(1)).
\end{equation}
\end{proposition}

\begin{proof}
The equality \eqref{eq:gluing-line-bundles} of homotopy types holds because $M$ is the homotopy pushout of $X$ and $H$ along $E$.
We compare its right side with the stacks $\cB_1(X)$ and $\cB_1(H)$.

Let $Z$ be $X$ or $H$.
The stack $\cB_1(Z)$ is the stack of the unitary characters of $\pi_1(Z)$, and $k_{Z,1}$ is the restriction to $E$.
For a solid torus, this holds by definition, and for $Z=N$, it is \cref{lem:real-line-bundles}.
The universal family of flat line bundles defines a map from the homotopy type of $\cB_1(Z)$ to $\Map(Z,BU(1))$, which is natural in $Z$.
It is an equivalence.
Indeed, the group of unitary characters has the group of components $H^2(Z;\Z)_{\mathrm{tors}}$, and its identity component is a torus with the fundamental group $H^1(Z;\Z)$.
The homotopy groups of $\Map(Z,BU(1))$ are $H^2(Z;\Z)$, $H^1(Z;\Z)$ and $H^0(Z;\Z)$, and $H^2(Z;\Z)$ is zero for a solid torus and $\Z/2$ for $N$.
The map induces isomorphisms on them: the Chern class on components, the class of a loop of characters on $\pi_1$, and the identity of $\pi_1(U(1))=\Z$ on $\pi_2$.
In the same way, $\Pic^0(E)$ has the homotopy type of the component of $\Map(E,BU(1))$ of the maps of degree zero.
The restrictions of line bundles on $X$ and $H$ to $E$ have degree zero, so that only this component matters in \eqref{eq:gluing-line-bundles}.

For $n=1$, the nilpotent sheaves on $\Pic^0(E)$ are the local systems.
Every component of $\cB_1(Z)$ is the quotient of a circle by the trivial action of $U(1)$.
For $Z=N$, we orient the two circles of $\cB_1(N)$ by the coordinate $\eta$ of \cref{lem:real-line-bundles}.
For a solid torus, we orient the circle by a generator of $\pi_1(Z)$, and we fix an orientation of $U(1)$.
Other choices change the isomorphism at most by a global sign.
By \eqref{eq:piece-pairing} and \cref{lem:compact-supports}, for every local system $\cM$ on $\Pic^0(E)$,
\begin{equation}\label{eq:rank-one-chains}
\pair{\bS_{Z,1}}{\cM}=C_\bullet\bigl(\cB_1(Z);k_{Z,1}^*\cM\bigr).
\end{equation}
For $\cM=\cU$, this shows that the restriction of $\bS_{Z,1}$ to $\Pic^0(E)$ is the local system of the chains on the homotopy fibers of $k_{Z,1}$.
We apply \eqref{eq:rank-one-chains} to $Z=H$ and $\cM=\bS_{X,1}$.
The result is the complex of chains on the homotopy fiber product of $\cB_1(X)$ and $\cB_1(H)$ over $\Pic^0(E)$, which is the right side of \eqref{eq:gluing-line-bundles}.

The components of $\Map(M,BU(1))$ correspond to $H^2(M;\Z)\simeq H_1(M;\Z)$.
Since $\pi_1(M)$ is finite, $H^1(M;\Z)=0$, and every component is equivalent to $BU(1)$.
The homology of $BU(1)$ has dimension one in the degrees $0,-2,-4,\dots$, and it is the graded dual $\C[x]^\vee$ of the cohomology, where $x$ is the first Chern class.
\end{proof}

\subsection{The operators}\label{subsec:operators}
We define operators by letting a Hecke functor move along a loop, and we compute them on semistable bundles and at a point.

\subsubsection*{Definition}
For a point $y\in E$, consider the stack of pairs $\cE'\subset\cE$ of vector bundles of rank $n$ such that $\cE/\cE'$ has length one at $y$.
Let $p$ be its map to $\cE$ and $q$ its map to $\cE'$.
Both maps are bundles of projective spaces of complex dimension $n-1$.
We put
\begin{equation}\label{eq:hecke-functors}
\Hk_y=q_!\,p^*[n-1],\qquad\Hk_y^*=p_!\,q^*[n-1].
\end{equation}
So the stalk of $\Hk_yF$ at $\cE'$ is computed from the stalks of $F$ at the bundles $\cE$ that contain $\cE'$.
We normalize the Satake equivalence such that $\Hk_y$ is the Hecke functor of the standard representation $\St$ of $\GL_n$, and $\Hk_y^*$ is that of its dual.

Let $t\colon\Hk_y\to\Hk_y[2]$ be the cup product with the first Chern class of the line bundle $\cE/\cE'$.
Let $\coev\colon\mathrm{id}\to\Hk_y^*\Hk_y$ and $\ev\colon\Hk_y^*\Hk_y\to\mathrm{id}$ be the coevaluation and the evaluation.
They are given by the maps $\C\to\St^*\otimes\St$ and $\St^*\otimes\St\to\C$ in $\mathrm{Rep}(\GL_n)$ with its usual symmetry.
Hence $\ev\circ\coev=n$, and not $(-1)^{n-1}n$.

\begin{definition}\label{def:operators}
Let $S\in\Shv_{\cN}(\Bun_n(E))$, and let $\psi\colon\Hk_yS\to\Hk_yS[d]$ be a map.
Its trace is $\tr_{\Hk}(\psi)=\ev\circ\Hk_y^*(\psi)\circ\coev\colon S\to S[d]$.
For $\gamma\in\pi_1(E,y)$, let $\gamma$ also denote the monodromy of $\Hk_yS$ when $y$ moves along $\gamma$.
We put $D_{\gamma,k}=\tr_{\Hk}(\gamma t^k)\colon S\to S[2k]$.
\end{definition}
The monodromy exists by \ref{in:hecke}.
It commutes with $t$, because the line bundle $\cE/\cE'$ is defined for all $y\in E$ at once.
All maps in the definition are natural in $S$, as maps in the homotopy category.
So for $\gamma\in\pi_1(E)$, the operator $D_{\gamma,k}$ is a natural transformation from the identity functor of the homotopy category of $\Shv_{\cN}(\Bun_n(E))$ to the shift by $2k$.
By \ref{in:hecke}, $D_{\gamma,0}$ is the action of the function $\rho\mapsto\tr\rho(\gamma)$ on $\Loc_n(E)$, so that it comes from a natural transformation of functors of $\infty$-categories.

On $\Vaut_n(M)=H^\bullet\pair{\bS_X}{\bS_H}$, the operators act through $S=\bS_X$.
For $X=N$, \cref{sec:interior} defines $D_{\gamma,k}$ for all $\gamma\in\pi_1(N)$.

\subsubsection*{Hecke functors and flags}
The Hecke transform of an induced sheaf has a filtration whose subquotients are again given by flags.
For $1\le i\le n$, let $\Fl_n^{(i)}$ be the stack of vector bundles with a full flag whose $i$-th subquotient has degree $-1$ and whose other subquotients have degree zero.
Let $\flmap^{(i)}$ be its map to $\Bun_n(E)$.
For $y\in E$, let $a_{i,y}\colon\Fl_n^{(i)}\to\Pic^0(E)^n$ be the map that sends a flag with the subquotients $\cL'_1,\dots,\cL'_n$ to $(\cL'_1,\dots,\cL'_i(y),\dots,\cL'_n)$.

\begin{lemma}\label{lem:hecke-filtration}
Let $\cM$ be a local system on $\Pic^0(E)^n$, and let $y\in E$.
The sheaf $\Hk_y\Ind(\cM)$ has a finite filtration, natural in $\cM$, with the subquotients
\[
A_i(\cM)=\flmap^{(i)}_!a_{i,y}^*\cM\,[n+1-2i],\qquad1\le i\le n .
\]
The monodromy along $\gamma\in\pi_1(E,y)$ and the map $t$ preserve the filtration.
On $A_i(\cM)$, the monodromy is induced by the automorphism $\gamma_i$ of $\cM$.
The map $t$ is induced by the cup product on $\cM$ with the first Chern class $x_i$ of the line bundle on $\Pic^0(E)^n$ with the fiber $(\cL_i)_y$.
\end{lemma}

\begin{proof}
Let $\mathcal Z$ be the stack of pairs $\cE'\subset\cE$ as in \eqref{eq:hecke-functors} with a full flag $\cE_1\subset\dots\subset\cE_n=\cE$ whose subquotients $\cL_1,\dots,\cL_n$ have degree zero.
By base change, $\Hk_y\Ind(\cM)$ is the push-forward with compact support of the pull-back of $\cM$ along the map $\mathcal Z\to\Bun_n(E)$ to $\cE'$, shifted by $n-1$.

\emph{The filtration.}
Let $\mathcal Z_i\subset\mathcal Z$ be the part where $\cE_i$ is the first step of the flag on which $\cE\to\cE/\cE'$ is not zero.
The union of the $\mathcal Z_m$ with $m\le i$ is the locus where $\cE_i\to\cE/\cE'$ is not zero, and it is open.
The triangles for these open parts give a finite filtration, whose subquotients are the push-forwards from the $\mathcal Z_i$.

On $\mathcal Z_i$, the bundles $\cE'_m=\cE_m\cap\cE'$ form a full flag of $\cE'$.
Its subquotients are $\cL'_m=\cL_m$ for $m\ne i$ and $\cL'_i=\cL_i(-y)$.
This defines a map $\mathcal Z_i\to\Fl_n^{(i)}$.
Conversely, let a flag in $\Fl_n^{(i)}$ be given.
The bundles $\cE\supset\cE'$ with $\cE/\cE'$ of length one at $y$ correspond to the lines in the fiber of $\cE'(y)$ at $y$.
Such a bundle, with the saturations of the $\cE'_m$, belongs to $\mathcal Z_i$ if and only if the line lies in the fiber of $\cE'_i(y)$ and not in that of $\cE'_{i-1}(y)$.
These lines form an affine space of complex dimension $i-1$.
So the push-forward of the constant sheaf along $\mathcal Z_i\to\Fl_n^{(i)}$ is $\C[-2(i-1)]$.
The map from $\mathcal Z_i$ to $\Pic^0(E)^n$ is the composite with $a_{i,y}$, and the total shift is $(n-1)-2(i-1)=n+1-2i$.

\emph{The map $t$.}
The line bundle $\cE/\cE'$ is defined on $\mathcal Z$, so that $t$ preserves the filtration.
On $\mathcal Z_i$, the map $\cE_i\to\cE/\cE'$ induces an isomorphism $(\cL_i)_y\simeq\cE/\cE'$.

\emph{The monodromy.}
The stacks $\mathcal Z$ and $\mathcal Z_i$ are defined over all $y\in E$ at once, and they give a filtration of a sheaf on $\Bun_n(E)\times E$.
Let $B\subset E$ be a disk.
Since $\cM$ is locally constant, its pull-back to $\Fl_n^{(i)}\times B$ under the maps $a_{i,y}$ comes from $\Fl_n^{(i)}$.
So over $B$, the subquotients of the filtration are pull-backs along the projection $\Bun_n(E)\times B\to\Bun_n(E)$.
The pull-back along this projection is fully faithful, and its image is closed under extensions.
Hence all steps of the filtration are locally constant in $y$, and the monodromy preserves them.
If $y$ moves along $\gamma$, then $\cL'_i(y)$ moves along the loop $\gamma$ in $\Pic^0(E)$.
So $\gamma$ acts on $A_i(\cM)$ by the transport $\gamma_i$ of $\cM$.
\end{proof}

\subsubsection*{Loops in the torus}
We can now compute $D_{\gamma,0}$ on the sheaves in the heart.

\begin{proposition}\label{prop:central-action}
Let $S\in\Shv_{\cN}(\Bun_n^{ss}(E))$ be in the heart, extended by zero, and let $\gamma\in\pi_1(E)$.
Then $D_{\gamma,0}$ acts on the stalk $S_\cE$ by the central element $\sum_{i=1}^n\gamma_i$ of $\C[\sfW_n]$, where $\gamma_i$ is $\gamma$ in the $i$-th factor of $\Z^{2n}$.
\end{proposition}

\begin{proof}
Since $D_{\gamma,0}$ is a natural transformation of the identity functor, it acts on all stalks $S_\cE$ by one element $z_\gamma$ of the center of $H^0(\Lambda_n)=\C[\sfW_n]$.
An element of the center is supported on finite conjugacy classes.
An element of $\sfW_n$ with a nontrivial permutation has infinitely many conjugates under $\Z^{2n}$.
So the center is $\C[\Z^{2n}]^{S_n}$.
If $\gamma$ is trivial, then $z_\gamma=\ev\circ\coev=n$.

Let $\gamma$ be nontrivial.
We compute the value of $z_\gamma$ at sufficiently many characters, by comparing two polynomial equations for the monodromy.
Let $\chi_1,\dots,\chi_n\colon\Z^2\to\C^\times$ be characters such that the numbers $c_i=\chi_i(\gamma)$ are pairwise different.
Let $\cM$ be the local system of rank one on $\Pic^0(E)^n$ on which $\delta_i$ acts by $\chi_i(\delta)$ for $\delta\in\Z^2$, and let $S=\Ind(\cM)$.
By \eqref{eq:induced-module}, $S_\cE$ is the representation of $\sfW_n$ induced from the character $(\chi_1,\dots,\chi_n)$ of $\Z^{2n}$.
It is irreducible, because no nontrivial permutation fixes this character.
It does not change, up to isomorphism, if the $\chi_i$ are permuted.
So all endomorphisms of $S$ of degree zero are scalars.

\emph{The first equation.}
By \ref{in:hecke}, the functions $\rho\mapsto\tr\Lambda^k\rho(\gamma)$ on $\Loc_n(E)$ act on $S$, and they act by numbers.
Let $\nu_1,\dots,\nu_n$ be the complex numbers whose $k$-th elementary symmetric function is the number for $\Lambda^k$, for $1\le k\le n$.
Then $D_{\gamma,0}$ acts on $S$ by $\sum_m\nu_m$.
The holonomy along $\gamma$ is an automorphism of the vector bundle on $\Loc_n(E)$ for $\St$ at $y$.
Since $\GL_n$ is reductive, the endomorphisms of degree zero of this vector bundle are the invariant matrices over a commutative algebra of functions.
So the holonomy satisfies its characteristic equation, by the theorem of Cayley and Hamilton.
Hence the monodromy $\gamma$ of $\Hk_yS$ satisfies $\prod_m(\gamma-\nu_m)=0$.

\emph{The second equation.}
By \cref{lem:hecke-filtration}, $\gamma$ acts on the subquotient $A_i(\cM)$ of $\Hk_yS$ by the number $c_i$.
Since these numbers are different, the filtration splits.
Thus $\Hk_yS$ is the direct sum of the generalized eigenspaces of $\gamma$, and the one for $c_i$ is isomorphic to $A_i(\cM)$.

We show that $A_n(\cM)\ne0$.
Consider the sum $\cE'$ of $n-1$ different line bundles of degree zero and a line bundle $\cL'$ of degree $-1$.
A line bundle of degree zero has no nonzero map to a line bundle of degree $-1$.
So if the last quotient of a flag of $\cE'$ has degree $-1$, then it is the projection to $\cL'$.
Hence $\cE'$ has exactly $(n-1)!$ flags in $\Fl_n^{(n)}$, and the stalk of $A_n(\cM)$ at $\cE'$ has the dimension $(n-1)!$.

Hence $\prod_m(c_n-\nu_m)=0$, so that $c_n$ is one of the $\nu_m$.
Since $S$ does not change if the $\chi_i$ are permuted, every $c_i$ is one of the $\nu_m$.
The $c_i$ are $n$ different numbers.
So they are the numbers $\nu_1,\dots,\nu_n$, and $D_{\gamma,0}$ acts on $S$ by $\sum_i\chi_i(\gamma)$.

Therefore, $z_\gamma$ and $\sum_i\gamma_i$ have the same value at the character $(\chi_1,\dots,\chi_n)$.
The characters of this form are Zariski dense in the torus of characters of $\Z^{2n}$, and hence $z_\gamma=\sum_i\gamma_i$.
\end{proof}

The operators along loops in $E$ can also be computed on the second argument of the pairing.

\begin{lemma}\label{lem:two-arguments}
The following statements hold.
\begin{enumerate}
\item\label{it:two-bimodule} A natural transformation of degree $d$, of functors of $\infty$-categories, from the identity functor of $\Shv_{\cN}(\Bun_n^{ss}(E))$ to itself is given by an endomorphism of degree $d$ of the bimodule $\Lambda_n$. On a pairing $\pair FG$, this endomorphism can be applied to $F$ or, through the anti-involution, to $G$, with the same result.
\item\label{it:two-heart} Let $S\in\Shv_{\cN}(\Bun_n(E))$ be arbitrary, let $G$ be a sheaf in the heart on $\Bun_n^{ss}(E)$, extended by zero, and let $\gamma\in\pi_1(E)$. The operator $D_{\gamma,0}$ of $S$ acts on $H^\bullet\pair SG$ as the map that the action of $\sum_i\gamma_i^{-1}\in\C[\sfW_n]$ on $G_\cE$ induces.
\item\label{it:two-solid} Let $H$ be a solid torus with boundary $E$ and meridian $\mu_H$, and let $S$ and $\gamma$ be as in \ref{it:two-heart}. The operator $D_{\gamma,0}$ of $S$ on $H^\bullet\pair S{\bS_H}$ is induced by the action of $\sum_i\gamma_i^{-1}$ on $K_H$, and it depends only on the class of $\gamma$ in $\pi_1(E)/\mu_H$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:two-bimodule} The functors between module categories that preserve colimits are given by bimodules, and the identity functor is given by $\Lambda_n$.
An endomorphism $\zeta$ of the bimodule $\Lambda_n$ acts on the middle factor of
\[
\pair FG=F_\cE\otimes_{\Lambda_n}\Lambda_n\otimes_{\Lambda_n}G_\cE .
\]
This action equals that of $\zeta$ on the right module $F_\cE$ and on the left module $G_\cE$.
The anti-involution relates left modules and right modules, and hence the natural transformations for the two kinds of modules.

\ref{it:two-heart} The map $j_!j^*S\to S$ induces an isomorphism $\pair{j_!j^*S}G\simeq\pair SG$ by \eqref{eq:pairing-open}.
It commutes with $D_{\gamma,0}$, because $D_{\gamma,0}$ is natural.
So we can assume that $S=j_!j^*S$, and we apply \ref{it:two-bimodule} to the restriction of $D_{\gamma,0}$ to the sheaves that are extended by zero.
This is possible, because $D_{\gamma,0}$ is the action of a function on $\Loc_n(E)$.
Let $\zeta$ be the corresponding endomorphism of the bimodule $\Lambda_n$, for the right modules in the first argument.
By \cref{prop:central-action}, $D_{\gamma,0}$ acts on left modules in the heart by $\sum_i\gamma_i$.
On the corresponding right modules, this is the right action of $\sum_i\gamma_i^{-1}$ by \cref{prop:semistable}.
So the class of $\zeta$ in $H^0(\Lambda_n)$ is $\sum_i\gamma_i^{-1}$, and $\zeta$ acts on $H^0(G_\cE)$ by this element.
Since $G$ is in the heart, an endomorphism of degree zero of $G$ is determined by this action.

\ref{it:two-solid} By \cref{prop:solid-torus}, $\bS_H$ is the extension by zero of a sheaf in the heart with the stalk $K_H=\C[(\Z^2/\mu_H)^n]$, and $\gamma_i$ acts by the translation by $\gamma$ in the $i$-th factor.
By \ref{it:two-heart} for $G=\bS_H$, the operator $D_{\gamma,0}$ of $S$ is induced by the action of $\sum_i\gamma_i^{-1}$ on $K_H$.
The translation by $\gamma$ depends only on the class of $\gamma$ in $\Z^2/\mu_H$.
\end{proof}

\subsubsection*{Knots in the second piece}
The knots in $H$ act on $\bS_H$.
By \cref{lem:two-arguments}, a loop in $E$ acts on the second argument of the pairing in the opposite direction.

\begin{definition}\label{def:second-piece}
Let $\gamma\in\pi_1(H)$, and let $\tilde\gamma\in\pi_1(E)$ be an element with the image $\gamma$.
The operator of $\gamma$ on $\bS_H$ is $D_{\tilde\gamma^{-1},0}\colon\bS_H\to\bS_H$.
\end{definition}

\begin{lemma}\label{lem:second-piece}
The operator of $\gamma\in\pi_1(H)$ on $\bS_H$ does not depend on the choice of $\tilde\gamma$.
On $\Vaut_n(X\cup_EH)$, it induces the operator $D_{\tilde\gamma,0}$ of $\bS_X$.
\end{lemma}

\begin{proof}
By \cref{prop:central-action}, $D_{\tilde\gamma^{-1},0}$ acts on the left module $K_H$ of $\bS_H$ by $\sum_i\tilde\gamma_i^{-1}$.
This depends only on the class of $\tilde\gamma$ in $\pi_1(E)/\mu_H=\pi_1(H)$, and it determines the operator, because $\bS_H$ is in the heart.
By \cref{lem:two-arguments}\ref{it:two-solid}, the operator $D_{\tilde\gamma,0}$ of $\bS_X$ is induced by the same endomorphism of $K_H$.
\end{proof}

Without the inversion, the lemma is false, already for $L(3,1)$ and $n=1$, because the two arguments then translate $\Z/3$ by inverse elements.
For $k\ge1$, we use the operators only through the first argument.

\subsubsection*{Operators at a point}
For the trivial loop, the operators are characteristic classes.

\begin{proposition}\label{prop:point-operators}
Let $y\in E$ and $k\ge0$.
For every $S\in\Shv_{\cN}(\Bun_n(E))$, the operator $D_{1,k}$ is the cup product with the $k$-th power sum of the Chern roots of the vector bundle on $\Bun_n(E)$ with the fiber $\cE_y$.
On $\Ind(\cM)$, it is induced by the cup product with $\sum_ix_i^k$ on $\cM$, where $x_i$ is the first Chern class of the line bundle on $\Pic^0(E)^n$ with the fiber $(\cL_i)_y$.
\end{proposition}

\begin{proof}
The idea is to write the coevaluation and the evaluation as maps of sheaves on a space of lattices, so that the trace becomes an integral over a projective space.
We choose a coordinate $z$ of $E$ at $y$.
The functor $\Hk_y^*\Hk_y$ and the maps $\coev$, $\ev$ and $t$ come from objects and maps in the category of $L^+\GL_n$-equivariant sheaves on the affine Grassmannian.
So we compute in this category.

\emph{The spaces.}
Let $\Lambda_0=\C[[z]]^n$ be the standard lattice, which corresponds to the bundle at which we compute the stalk.
Let $Q$ be the quotient by $L^+\GL_n$ of the space of pairs of lattices $(\Lambda',\Lambda)$ such that $\Lambda_0\supset\Lambda'\subset\Lambda$ and both inclusions have colength one.
Let $s\colon P\to Q$ be the inclusion of the closed substack where $\Lambda=\Lambda_0$.
Let $\Delta$ be the quotient of a point by $L^+\GL_n$, with the map $\pi\colon P\to\Delta$.
Let $m$ be the map from $Q$ to the quotient of the affine Grassmannian that forgets $\Lambda'$, and let $\iota_0$ be the inclusion of $\Delta$ into this quotient as the point $\Lambda_0$.
Then $m\circ s=\iota_0\circ\pi$.
All lattices here lie between $z\Lambda_0$ and $z^{-1}\Lambda_0$, so that $L^+\GL_n$ acts on them through $\GL_n(\C[z]/z^2)$, and the kernel is pro-unipotent.
So we can replace $L^+\GL_n$ by this finite-dimensional group, and \ref{in:operations} applies.
The unit of the convolution is $\iota_{0*}\C$, and the kernel of $\Hk_y^*\Hk_y$ is $m_*\C_Q[2(n-1)]$.

Let $V=\Lambda_0/z\Lambda_0$, with the Chern roots $x_1,\dots,x_n$ over $\Delta$.
On $\Bun_n(E)$, this vector bundle becomes the one with the fiber $\cE_y$.
A lattice $\Lambda'\subset\Lambda_0$ as above corresponds to the hyperplane $\Lambda'/z\Lambda_0$ of $V$.
So $P$ is the bundle of the projective spaces of hyperplanes in $V$, and $\Lambda_0/\Lambda'$ is the universal quotient line bundle on $P$.
Its first Chern class is the restriction of $t$ to $P$, which we also denote by $t$.

\emph{Coevaluation and evaluation.}
The map $Q\to P$ that forgets $\Lambda$ is a bundle of projective spaces of complex dimension $n-1$, and $s$ is a section of it.
So $s^!\C_Q=\C_P[-2(n-1)]$.
Since $m$ is proper and $\pi^!\C=\C_P[2(n-1)]$, adjunction gives
\begin{align*}
\Hom\bigl(\iota_{0*}\C,m_*\C_Q[2(n-1)]\bigr)&=\Hom\bigl(\C,\pi_*s^!\C_Q[2(n-1)]\bigr)=R\Gamma(P,\C),\\
\Hom\bigl(m_*\C_Q[2(n-1)],\iota_{0*}\C\bigr)&=\Hom\bigl(\pi_!\C_P[2(n-1)],\C\bigr)=R\Gamma(P,\C).
\end{align*}
In degree zero, both spaces have dimension one.
Let $g_1$ and $g_2$ be the maps that correspond to $1\in H^0(P)$.
Since $\ev\circ\coev=n$ is not zero, $\coev$ and $\ev$ are nonzero multiples of $g_1$ and $g_2$.

\emph{The trace.}
Let $e$ be the Euler class of the normal bundle of $s$.
The map $g_1$ is given by the Gysin map of $s$, and $g_2$ by the restriction to $P$ and the integration along $\pi$.
The composite of the Gysin map with the restriction to $P$ is the multiplication by $e$.
So $g_2\circ t^k\circ g_1$ is the multiplication by the class $\int_\pi e\,t^k\in H^{2k}(\Delta)$.

We compute $e$.
For a given $\Lambda'$, the lattices $\Lambda$ correspond to the lines $z\Lambda/z\Lambda'$ in $\Lambda'/z\Lambda'$.
The tangent space of this projective space at $\Lambda=\Lambda_0$ is
\[
\Hom\bigl(z\Lambda_0/z\Lambda',\Lambda'/z\Lambda_0\bigr).
\]
The line bundle $z\Lambda_0/z\Lambda'$ has the Chern class $t$, because the multiplication by $z$ identifies it with $\Lambda_0/\Lambda'$.
Let $f(\theta)=\prod_i(\theta-x_i)$.
The hyperplane $\Lambda'/z\Lambda_0$ is the kernel of $V\to\Lambda_0/\Lambda'$.
So $f(\theta)=(\theta-t)f_1(\theta)$, where the roots of the polynomial $f_1$ are the Chern roots of $\Lambda'/z\Lambda_0$.
Hence $e=(-1)^{n-1}f_1(t)=(-1)^{n-1}f'(t)$.

The ring $H^\bullet(P)$ is $H^\bullet(\Delta)[t]/(f(t))$.
The integral $\int_\pi$ is zero on $t^a$ for $a<n-1$, and it is $1$ on $t^{n-1}$, because $t$ is the hyperplane class.
By the interpolation formula of Lagrange, for every polynomial $\phi$,
\[
\int_\pi\phi(t)=\sum_{i=1}^n\frac{\phi(x_i)}{f'(x_i)} .
\]
For $\phi(t)=f'(t)t^k$, we obtain $\sum_ix_i^k$.
So $D_{1,k}$ is the multiplication by $c\sum_ix_i^k$ with a constant $c$ that does not depend on $k$.
For $k=0$, we have $D_{1,0}=\ev\circ\coev=n$, and hence $c=1$.

\emph{Induced sheaves.}
On $\Fl_n$, the pull-back of the vector bundle with the fiber $\cE_y$ has a filtration with the subquotients $(\cL_i)_y$.
So the pull-back of the $k$-th power sum is $\gr^*\sum_ix_i^k$, and the last statement follows from the projection formula for $\flmap$.
\end{proof}

\subsection{The spectral side}\label{subsec:spectral}
We now define the space $\Vspec_n(M)$, by a condition at a ball that is removed from $M$.
Let $M$ be a closed connected oriented 3-manifold, and let $\Loc_n(M)$ be the derived stack of local systems of rank $n$ on $M$.

The singular support of \cite{AG15} in \ref{in:support} is defined on quasi-smooth stacks, whose tangent complexes have no cohomology in degrees above one.
The tangent complex of $\Loc_n(M)$ at $\rho$ is $C^\bullet(M;\gl_\rho)[1]$, where $\gl_\rho$ is the local system of the endomorphisms of $\rho$.
Its cohomology in degree two is $H^3(M;\gl_\rho)$.
This space is dual to $H^0(M;\gl_\rho)$, which contains the scalars, so that it is not zero.
So $\Loc_n(M)$ is never quasi-smooth.
Let $M^\circ$ be the complement of an open ball in $M$.
It is homotopy equivalent to a finite complex of dimension two, and hence $\Loc_n(M^\circ)$ is quasi-smooth.
We impose the nilpotent condition on the boundary of the ball.

All stacks in this subsection are finite disjoint unions of quotients of affine derived schemes by reductive groups.
For such a quotient, $\Gamma$ denotes the sections of an ind-coherent sheaf on the scheme, followed by the invariants of the group, which are exact.
The functor $\Gamma$ commutes with colimits, and we use base change and the projection formula for push-forward and $(-)^!$ from \ref{in:indcoh}.

\subsubsection*{Local systems on the sphere}
For a finite-dimensional vector space $W$, let $\mathbb T(W)=\Spec\Sym(W^*[1])$, which is the derived fiber product of the origin with itself over $W$.
The sphere is the union of two disks, and $g\mapsto g-1$ is an equivariant open embedding of $\GL_n$ into $\gl_n$.
Hence
\[
\Loc_n(S^2)=B\GL_n\times_{[\GL_n/\GL_n]}B\GL_n=[\mathbb T(\gl_n)/\GL_n].
\]
Let $i\colon B\GL_n\to\Loc_n(S^2)$ be the inclusion of the trivial local system, which is also the restriction from $\Loc_n(B^3)$.
We identify $\gl_n$ with its dual by the trace form $(\eta,\xi)\mapsto\tr(\eta\xi)$.
Thus $\cS=\Sym(\gl_n[-2])$ is the algebra of polynomial functions of a matrix $\xi\in\gl_n$ of degree two.
Its algebra of invariants is $\cP=\C[c_1,\dots,c_n]$, where $c_j(\xi)$ is the trace of $\Lambda^j\xi$ and has the degree $2j$.
The common zeros of $c_1,\dots,c_n$ are the nilpotent matrices.
The sign of $\xi$ depends on the order of the two disks, and the sign of the class $t$ in \cref{subsec:operators} on a convention.
Our results hold for all choices, because $(\rho,\xi)\mapsto(\rho,-\xi)$ is compatible with direct sums and multiplies $\tr(\rho(\gamma)\xi^k)$ by $(-1)^k$.

\begin{lemma}[Koszul duality]\label{lem:koszul}
Let $L$ be a connected reductive group over $\C$, let $W$ be a finite-dimensional representation of $L$, and let $i_W\colon BL\to[\mathbb T(W)/L]$ be the inclusion of the origin.
\begin{enumerate}
\item\label{it:koszul-equivalence} The functor $i_W^!$ is an equivalence from $\IndCoh([\mathbb T(W)/L])$ to the category of modules over $\Sym(W[-2])$ in complexes of representations of $L$.
\item\label{it:koszul-sections} Let $W=W_1\oplus W_2$ as representations, and let $j\colon[\mathbb T(W_2)/L]\to[\mathbb T(W)/L]$ be the inclusion. There is an isomorphism
\[
\Gamma(j^!K)\simeq\bigl(\Sym(W_1[-2])\otimes_{\Sym(W[-2])}i_W^!K\bigr)^L,
\]
natural in $K\in\IndCoh([\mathbb T(W)/L])$, where $\Sym(W[-2])\to\Sym(W_1[-2])$ is the projection that is zero on $W_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:koszul-equivalence} The map $i_W$ is a closed embedding that is bijective on points.
So $i_W^!$ commutes with colimits, is conservative, and has the left adjoint $i_{W*}$.
Hence $\IndCoh([\mathbb T(W)/L])$ is the category of modules over the monad $i_W^!i_{W*}$.
This monad is the tensor product with the self-extensions of the trivial module of $\Sym(W^*[1])$.
The Koszul resolution of this module computes them, and $\Sym(W[-2])$ acts on the resolution by contractions.
So the algebra of self-extensions is $\Sym(W[-2])$, also as a differential graded algebra with the action of $L$.

\ref{it:koszul-sections} We have $i_W=j\circ i_{W_2}$, so that $i_{W_2}^!j^!K$ is $i_W^!K$ with the action of the subalgebra $\Sym(W_2[-2])$.
Let $F=j^!K$.
The functor $V\mapsto\Gamma(i_{W_2*}V)=V^L$ is given by the trivial representation $\C$ with an action of the algebra $\Sym(W_2[-2])$ of endomorphisms of $i_{W_2*}$.
This action is the augmentation, also up to all higher homotopies.
Indeed, an operation with $m\ge1$ inputs from the augmentation ideal has the degree $1-m$, and the inputs have total degree at least $2m$.
So its value has positive degree, where $\C$ is zero.
Hence the counit $i_{W_2*}i_{W_2}^!F\to F$ induces a map
\begin{equation}\label{eq:koszul-sections}
\bigl(\C\otimes_{\Sym(W_2[-2])}i_{W_2}^!F\bigr)^L\longrightarrow\Gamma(F).
\end{equation}
Both sides commute with colimits in $F$.
For $F=i_{W_2*}V$ with a representation $V$ of $L$, we have $i_{W_2}^!F=V\otimes\Sym(W_2[-2])$, and both sides are $V^L$.
By \ref{it:koszul-equivalence}, these objects generate the category.
Hence \eqref{eq:koszul-sections} is an isomorphism for all $F$.
Since $\Sym(W[-2])=\Sym(W_1[-2])\otimes\Sym(W_2[-2])$, the left side is the complex in the statement.
\end{proof}

For $L=\GL_n$ and $W=\gl_n$, part~\ref{it:koszul-equivalence} is \cite[Proposition~12.4.2]{AG15}, up to a shift by $n^2$.
Under this equivalence, the singular support of an object is the support of the $\cS$-module \cite[Section~12.5.1]{AG15}.

\subsubsection*{The nilpotent condition}
Let $\delta=i_*\omega_{B\GL_n}$.
It corresponds to the $\cS$-module $\cS[-n^2]$, because $\omega_{B\GL_n}$ is the trivial representation in degree $n^2$.
Let $\delta_{\cN}\to\delta$ be the universal map from an object with nilpotent singular support.
It corresponds to the derived sections with support in the common zeros of $c_1,\dots,c_n$.
So $\delta_{\cN}$ is obtained from $\delta$ by taking successively, for $j=1,\dots,n$, the fiber of the localization at $c_j$.

\begin{definition}\label{def:vspec}
Let $s\colon\Loc_n(M^\circ)\to\Loc_n(S^2)$ be the restriction to the boundary of $M^\circ$.
We put
\[
R\Gamma_{\cN}\bigl(\Loc_n(M),\omega\bigr)=\Gamma\bigl(\Loc_n(M^\circ),s^!\delta_{\cN}\bigr),
\]
and $\Vspec_n(M)$ is the cohomology of this complex.
\end{definition}

A different ball gives an isomorphic space, because any two closed balls in $M$ are isotopic.
The stack $\Loc_n(M)$ is the fiber product of $\Loc_n(M^\circ)$ and $B\GL_n$ over $\Loc_n(S^2)$, since $M$ is the union of $M^\circ$ and a ball.
By base change, $\Gamma(\Loc_n(M^\circ),s^!\delta)=\Gamma(\Loc_n(M),\omega)$.
The elements $c_j$ act on $\delta$, and hence on this complex.
The functor $K\mapsto\Gamma(\Loc_n(M^\circ),s^!K)$ is exact and commutes with colimits.
Therefore, $R\Gamma_{\cN}(\Loc_n(M),\omega)$ is the complex of derived sections of $\Gamma(\Loc_n(M),\omega)$ with support in the common zeros of the operators $c_1,\dots,c_n$.

\subsubsection*{The operators of loops}
Let $y$ be a point of the boundary of $M^\circ$, and let $\mathcal V$ be the vector bundle on $\Loc_n(S^2)$ whose fiber at a local system is its stalk at $y$.
The matrix $\xi$ is an invariant element of $\cS\otimes\End(\St)$ of degree two.
By \cref{lem:koszul}, it defines a map $\xi\colon\mathcal V\otimes K\to\mathcal V\otimes K[2]$ for every $K\in\IndCoh(\Loc_n(S^2))$, which is natural in $K$.
A loop $\gamma\in\pi_1(M^\circ,y)$ defines an automorphism $\rho(\gamma)$ of $s^*\mathcal V$, the holonomy along $\gamma$.

\begin{definition}\label{def:spectral-operators}
Let $\gamma\in\pi_1(M^\circ,y)=\pi_1(M,y)$ and $k\ge0$.
The \emph{operator of $\tr(\rho(\gamma)\xi^k)$} is the endomorphism of degree $2k$ of $\Vspec_n(M)$ that is induced by the composite
\[
s^!\delta_{\cN}\longrightarrow s^*\mathcal V^\vee\otimes s^*\mathcal V\otimes s^!\delta_{\cN}\longrightarrow s^*\mathcal V^\vee\otimes s^*\mathcal V\otimes s^!\delta_{\cN}[2k]\longrightarrow s^!\delta_{\cN}[2k].
\]
The first map is the coevaluation of $s^*\mathcal V$, the second is $\rho(\gamma)\circ\xi^k$ on $s^*\mathcal V\otimes s^!\delta_{\cN}$, and the third is the evaluation.
\end{definition}

For $k=0$, the operator of \cref{def:spectral-operators} is the multiplication by the function $\rho\mapsto\tr\rho(\gamma)$ on $\Loc_n(M^\circ)$.
For $\gamma=1$, it is the action of the invariant polynomial $\tr(\xi^k)\in\cP$ on $\delta_{\cN}$.
If $\pi_1(M)$ is finite, then the operator depends only on the conjugacy class of $\gamma$ (\cref{prop:spectral}).

\subsection{Finite fundamental groups}\label{subsec:finite-groups}
We now compute $\Vspec_n(M)$ and the operators if $\pi_1(M)$ is finite.
We first describe the ring $\cR_n(M)$ of the invariant functions of pairs $(\rho,\xi)$.
Let $G$ be a finite group.
For a representation $\rho=\bigoplus_UU^{m_U}$ of $G$ of dimension $n$, with different irreducible representations $U$ and $m_U\ge1$, let
\begin{equation}\label{eq:ring}
\cR_\rho=\bigotimes_U\C[x_{U,1},\dots,x_{U,m_U}]^{S_{m_U}},\qquad\deg x_{U,i}=2,
\end{equation}
and for $\gamma\in G$ and $k\ge0$ let
\begin{equation}\label{eq:power-sums}
p_{\gamma,k}=\sum_U\tr_U(\gamma)\sum_{i=1}^{m_U}x_{U,i}^k\in\cR_\rho .
\end{equation}

\begin{lemma}\label{lem:generators}
The elements $p_{\gamma,k}$ for $\gamma\in G$ and $k\ge0$ generate the algebra $\cR_\rho$.
\end{lemma}

\begin{proof}
For an irreducible constituent $U$ of $\rho$, the orthogonality of characters gives
\[
\frac1{\lvert G\rvert}\sum_{\gamma\in G}\tr_U(\gamma^{-1})\,p_{\gamma,k}=\sum_{i=1}^{m_U}x_{U,i}^k .
\]
In characteristic zero, these power sums generate the symmetric polynomials in the $x_{U,i}$, $1\le i\le m_U$.
\end{proof}

For $G=\pi_1(M)$, let $\cR_n(M)$ be the ring of functions on the scheme of pairs $(\rho,\xi)$ that are invariant under conjugation by $\GL_n$.
Here, $\rho\colon\pi_1(M)\to\GL_n(\C)$ is a representation, and $\xi\in\gl_n$ is a matrix of degree two that commutes with $\rho$.

\begin{lemma}\label{lem:ring}
Let $M$ have a finite fundamental group.
The ring $\cR_n(M)$ is $\prod_\rho\cR_\rho$, where $\rho$ runs over the finite set of isomorphism classes of representations of $\pi_1(M)$ of dimension $n$.
The component of $\tr(\rho(\gamma)\xi^k)$ in $\cR_\rho$ is $p_{\gamma,k}$.
The functions $\tr(\rho(\gamma)\xi^k)$ for $\gamma\in\pi_1(M)$ and $k\ge0$ generate $\cR_n(M)$.
\end{lemma}

\begin{proof}
Since $H^1(\pi_1(M);\gl_\rho)=0$ for every $\rho$, the scheme of representations is smooth, and every orbit of $\GL_n$ in it is open.
So it is the disjoint union of finitely many orbits $\GL_n/Z_\rho$, where $Z_\rho$ is the centralizer of $\rho$.
The scheme of pairs is a vector bundle over it, whose fiber at $\rho$ is the Lie algebra $\mathfrak z_\rho$ of $Z_\rho$.
Hence $\cR_n(M)$ is the product over $\rho$ of the rings of $Z_\rho$-invariant polynomials on $\mathfrak z_\rho$.

By Schur's lemma, $Z_\rho=\prod_U\GL_{m_U}$.
An element $\xi\in\mathfrak z_\rho$ consists of matrices $\xi_U\in\gl_{m_U}$, and it acts on $\bigoplus_UU\otimes\C^{m_U}$ by $\bigoplus_U1_U\otimes\xi_U$.
The invariant polynomials of $\xi_U$ are the symmetric polynomials of its eigenvalues $x_{U,1},\dots,x_{U,m_U}$.
This gives the first two statements, because
\begin{equation}\label{eq:trace-formula}
\tr(\rho(\gamma)\xi^k)=\sum_U\tr_U(\gamma)\tr(\xi_U^k).
\end{equation}

The functions $\tr\rho(\gamma)$ are constant on the component of $\rho$, and they separate the components, because a representation of a finite group is determined by its character.
So the algebra that they generate contains the idempotents of the components.
The last statement now follows from \cref{lem:generators}.
\end{proof}

Let $\mathfrak n_\rho\subset\gl_n$ be the orthogonal complement of $\mathfrak z_\rho$ for the trace form.
The trace form is nondegenerate on $\mathfrak z_\rho$, since it is a sum of positive multiples of the trace forms of the factors $\gl_{m_U}$.
Hence $\gl_n=\mathfrak z_\rho\oplus\mathfrak n_\rho$ as representations of $Z_\rho$.

\begin{lemma}\label{lem:local-structure}
With the notation of \cref{subsec:spectral,subsec:finite-groups}, let $M$ have a finite fundamental group.
The stack $\Loc_n(M^\circ)$ is the disjoint union of the stacks $[\mathbb T(\mathfrak n_\rho)/Z_\rho]$ over the isomorphism classes of $\rho$.
On the component of $\rho$, the following statements hold.
\begin{enumerate}
\item\label{it:local-map} The map $s$ is the composite of the inclusion $j\colon[\mathbb T(\mathfrak n_\rho)/Z_\rho]\to[\mathbb T(\gl_n)/Z_\rho]$ and the projection $q\colon[\mathbb T(\gl_n)/Z_\rho]\to[\mathbb T(\gl_n)/\GL_n]$.
\item\label{it:local-holonomy} The bundle $s^*\mathcal V$ is the trivial bundle with the fiber $\St$, on which $Z_\rho$ acts through $Z_\rho\subset\GL_n$. The holonomy along $\gamma$ is homotopic to the constant matrix $\rho(\gamma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Spec A$ be the derived scheme of local systems on $M^\circ$ with a basis of the stalk at $y$, so that $\Loc_n(M^\circ)=[\Spec A/\GL_n]$.
The ring $H^0(A)$ consists of the functions on the scheme of representations of $\pi_1(M^\circ)=\pi_1(M)$.
By the proof of \cref{lem:ring}, this scheme is the disjoint union of the orbits $\GL_n/Z_\rho$.
We fix $\rho$ and replace $A$ by its factor for $\rho$, so that $H^0(A)$ is the ring $B=\cO(\GL_n/Z_\rho)$.

\emph{The tangent complex.}
At $\rho$, the tangent complex of $\Loc_n(M^\circ)$ is $C^\bullet(M^\circ;\gl_\rho)[1]$.
We have $H^0(M^\circ;\gl_\rho)=\mathfrak z_\rho$ and $H^1(M^\circ;\gl_\rho)=H^1(\pi_1(M);\gl_\rho)=0$, and there is no cohomology in degrees above two.
For the boundary $S^2$, duality gives the exact sequence
\[
H_1(M^\circ;\gl_\rho)\longrightarrow H^2(M^\circ;\gl_\rho)\longrightarrow H^2(S^2;\gl_\rho)=\gl_n\longrightarrow H_0(M^\circ;\gl_\rho).
\]
The first group is zero, because $\pi_1(M)$ is finite.
The last group is the space of coinvariants of $\pi_1(M)$ on $\gl_n$, and the last map is the projection to it, up to sign.
Its kernel is the kernel of the average over $\pi_1(M)$.
This average is the orthogonal projection to $\mathfrak z_\rho$, because the trace form is invariant.
So $H^2(M^\circ;\gl_\rho)=\mathfrak n_\rho$, and the tangent map of $s$ in degree one is the inclusion $\mathfrak n_\rho\subset\gl_n$.

\emph{The structure of $A$.}
The ring $B$ is smooth, and $\GL_n$ is reductive.
We lift the identity of $B$ to an equivariant map $B\to A$ step by step through the truncations of $A$.
In the step for $m\ge1$, the obstruction is an invariant class in $\Ext^{m+1}_B(\Omega_B,H^{-m}(A))$.
This group is zero, because the module $\Omega_B$ of differentials is projective, and taking invariants is exact.
So we can choose such a map.
Let $L_{A/B}$ be the relative cotangent complex.
By the calculation of the tangent complex, $L_{A/B}\otimes_AB=P[1]$ for an equivariant vector bundle $P$ on $\GL_n/Z_\rho$ with the fiber $\mathfrak n_\rho^*$ at $\rho$.
Since $H^0(A)=B$, we have $H^{-1}(A)=H^{-1}(L_{A/B}\otimes_AB)=P$.
The equivariant module $P$ is projective, so that this isomorphism lifts to an equivariant map $P[1]\to A$ of modules over $B$.
It extends to a map $\Sym_B(P[1])\to A$ of algebras.
This map is an isomorphism on $H^0$ and on the restrictions of the relative cotangent complexes to $B$.
Hence it is an equivalence, since otherwise the first nonzero relative cohomology group would appear in the relative cotangent complex.
It follows that $[\Spec A/\GL_n]=[\mathbb T(\mathfrak n_\rho)/Z_\rho]$.

\emph{The map and the bundle.}
The restriction to the sphere is a $\GL_n$-equivariant map $\Spec A\to\mathbb T(\gl_n)$.
It is determined by its restriction to the fiber $\mathbb T(\mathfrak n_\rho)$ over $\rho$, which is equivariant under $Z_\rho$.
An equivariant map from $\mathbb T(\mathfrak n_\rho)$ to $\mathbb T(\gl_n)$ is given by an equivariant map from $\gl_n^*[1]$ to $\Sym(\mathfrak n_\rho^*[1])$.
Up to homotopy, this is a linear map from $\gl_n^*$ to the part $\mathfrak n_\rho^*$ of degree $-1$.
It is dual to the tangent map, which we have calculated.
This proves \ref{it:local-map}.

The bundle $s^*\mathcal V$ is the trivial bundle on $\Spec A$ with the fiber $\St$ and the standard action of $\GL_n$.
Its restriction to $\mathbb T(\mathfrak n_\rho)$ is as in \ref{it:local-holonomy}.
The holonomy is an element of $H^0$ of the invariants of $\Sym(\mathfrak n_\rho^*[1])\otimes\End(\St)$.
This algebra has degrees $\le0$ and no differential, and its part of degree zero is $\End(\St)$.
So the holonomy is a constant matrix up to homotopy, and its value at the point $\rho$ is $\rho(\gamma)$.
\end{proof}

For a graded vector space $Y$ with finite-dimensional parts, let $Y^\vee$ be the graded dual, whose part of degree $-j$ is the dual of $Y^j$.

\begin{proposition}\label{prop:spectral}
Let $M$ have a finite fundamental group.
There is an isomorphism $\Vspec_n(M)\simeq\cR_n(M)^\vee$ of graded vector spaces under which, for all $\gamma\in\pi_1(M)$ and $k\ge0$, the operator of $\tr(\rho(\gamma)\xi^k)$ is the transpose of the multiplication by this function on $\cR_n(M)$.
\end{proposition}

\begin{proof}
By \cref{lem:local-structure}, $\Vspec_n(M)$ is the direct sum of the contributions of the components.
We fix $\rho$ and write $d_\rho=\dim\mathfrak z_\rho=\sum_Um_U^2$.

\emph{The complex.}
Let $K\in\IndCoh(\Loc_n(S^2))$.
The map $q$ in \cref{lem:local-structure} is smooth of relative dimension $n^2-d_\rho$.
Its relative canonical bundle is given by the determinant of $\mathfrak n_\rho^*$.
This is a trivial representation, because $\mathfrak n_\rho$ has an invariant nondegenerate quadratic form and $Z_\rho$ is connected.
So the restriction of $q^!K$ to the origin is $i^!K[n^2-d_\rho]$, as a representation of $Z_\rho$.
By \cref{lem:koszul}\,\ref{it:koszul-sections} for the group $Z_\rho$ and $\gl_n=\mathfrak z_\rho\oplus\mathfrak n_\rho$, the contribution of $\rho$ to $\Gamma(\Loc_n(M^\circ),s^!K)$ is
\begin{equation}\label{eq:spectral-complex}
\bigl(\Sym(\mathfrak z_\rho[-2])\otimes_{\cS}i^!K\bigr)^{Z_\rho}[n^2-d_\rho],
\end{equation}
naturally in $K$.
The map $\cS\to\Sym(\mathfrak z_\rho[-2])$ is given by the orthogonal projection $\gl_n\to\mathfrak z_\rho$.
In terms of functions, it is the restriction of polynomials from $\gl_n$ to $\mathfrak z_\rho$, because $\tr(\eta\xi)$ for $\xi\in\mathfrak z_\rho$ depends only on the projection of $\eta$.
So $\Sym(\mathfrak z_\rho[-2])^{Z_\rho}=\cR_\rho$ by the proof of \cref{lem:ring}.

For $K=\delta_{\cN}$, the module $i^!K$ is the complex of derived sections of $\cS[-n^2]$ with support in $c_1=\dots=c_n=0$.
This complex is constructed from localizations at the invariant elements $c_j$, and taking invariants is exact.
Hence \eqref{eq:spectral-complex} is
\begin{equation}\label{eq:spectral-local}
R\Gamma_{(c_1,\dots,c_n)}(\cR_\rho)[-d_\rho],
\end{equation}
where $c_j$ acts on $\cR_\rho$ by its restriction to $\mathfrak z_\rho$.

\emph{The local cohomology.}
For $1\le j\le m_U$, let $c_{U,j}$ be the $j$-th elementary symmetric polynomial in $x_{U,1},\dots,x_{U,m_U}$.
Then $\cR_\rho$ is the polynomial ring in the $c_{U,j}$.
On $\mathfrak z_\rho$, the characteristic polynomial of $\xi$ is $\prod_{U,i}(z-x_{U,i})^{\dim U}$.
So modulo the $c_j$, every $x_{U,i}$ and hence every $c_{U,j}$ is nilpotent.
Conversely, the $c_j$ have positive degree and belong to the ideal of the $c_{U,j}$.
Derived sections with support depend only on the radical of the ideal, so that we can replace the $c_j$ in \eqref{eq:spectral-local} by the $c_{U,j}$.
Let $m=\sum_Um_U$ be their number.
The complex is the tensor product of the complexes $\C[c_{U,j}]\to\C[c_{U,j}^{\pm1}]$.
Its cohomology is
\[
\Bigl(\bigotimes_{U,j}c_{U,j}^{-1}\C[c_{U,j}^{-1}]\Bigr)[-m-d_\rho].
\]
The monomial $\prod c_{U,j}^{-1}$ has the degree $-\sum_U\sum_{j=1}^{m_U}2j=-\sum_U(m_U^2+m_U)=-d_\rho-m$ before the shift, and hence the degree zero after it.
The coefficient of this monomial in a product defines a pairing of $\cR_\rho$ with the cohomology.
The pairing is perfect in every degree, and multiplication by an element of $\cR_\rho$ is adjoint to itself.
So the contribution of $\rho$ is $\cR_\rho^\vee$, and $\cR_\rho$ acts by the transposes of the multiplications.

\emph{The operators.}
The isomorphism with \eqref{eq:spectral-complex} is natural in $K$, and it is compatible with the tensor product with $\mathcal V$ and its dual, which are representations of $\GL_n$.
Hence $\xi^k$ acts through its image in $\Sym(\mathfrak z_\rho[-2])\otimes\End(\St)$, the $k$-th power of the matrix $\bigoplus_U1_U\otimes\xi_U$ of polynomial functions on $\mathfrak z_\rho$.
The holonomy is $\rho(\gamma)$ by \cref{lem:local-structure}\,\ref{it:local-holonomy}.
So by \eqref{eq:trace-formula}, the operator of $\tr(\rho(\gamma)\xi^k)$ is the action of $p_{\gamma,k}\in\cR_\rho$.
By \cref{lem:ring}, this is the component of the function $\tr(\rho(\gamma)\xi^k)$.
\end{proof}

In particular, $\Vspec_n(M)$ is zero in positive degrees, and its dimension in degree zero is the number of isomorphism classes of representations of $\pi_1(M)$ of dimension $n$.
Since the functions $\tr(\rho(\gamma)\xi^k)$ generate $\cR_n(M)$, \cref{prop:spectral} makes $\Vspec_n(M)$ a module over $\cR_n(M)$.
For the 3-sphere, $\rho$ is trivial and $\Vspec_n(S^3)$ is the graded dual of $\C[x_1,\dots,x_n]^{S_n}$.

\subsubsection*{Direct sums}
We now let $n$ vary, and we put $\cR_0(M)=\C$.
The direct sum of pairs $(\rho_1,\xi_1)$ and $(\rho_2,\xi_2)$ defines homomorphisms of rings
\begin{equation}\label{eq:block-restriction}
\cR_{n_1+n_2}(M)\to\cR_{n_1}(M)\otimes\cR_{n_2}(M),
\end{equation}
which are coassociative and cocommutative.
Their graded transposes define the product of a commutative graded algebra on the direct sum of the $\cR_n(M)^\vee$.
By \cref{prop:spectral}, we regard it as an algebra structure on
\[
\Vspec_\bullet(M)=\bigoplus_{n\ge0}\Vspec_n(M),\qquad\Vspec_0(M)=\C.
\]
For an irreducible representation $U$ of $\pi_1(M)$, the component of $\rho=U$ in $\cR_{\dim U}(M)$ is $\cR_U=\C[x]$ with $\deg x=2$.

\begin{proposition}\label{prop:spectral-algebra}
Let $M$ have a finite fundamental group.
Then $\Vspec_\bullet(M)$ is the symmetric algebra of $\bigoplus_U\cR_U^\vee$, where $U$ runs over the irreducible representations of $\pi_1(M)$.
The operator of $\tr(\rho(\gamma)\xi^k)$ is a derivation of this algebra for every $\gamma$ and $k$, and it acts on $\cR_U^\vee$ by $\tr_U(\gamma)$ times the transpose of the multiplication by $x^k$.
\end{proposition}

\begin{proof}
Let $\rho=\bigoplus_UU^{m_U}$.
The iterated homomorphism \eqref{eq:block-restriction} for the constituents of $\rho$ is the inclusion of $\cR_\rho=\bigotimes_U\C[x_{U,1},\dots,x_{U,m_U}]^{S_{m_U}}$ into $\bigotimes_U\C[x_{U,1},\dots,x_{U,m_U}]$.
Its transpose is the projection of $\bigotimes_U(\C[x]^\vee)^{\otimes m_U}$ to the coinvariants of $\prod_US_{m_U}$, which are $\bigotimes_U\Sym^{m_U}(\C[x]^\vee)$.
The sum over all $\rho$ proves the first statement.

The trace of a direct sum is the sum of the traces.
So \eqref{eq:block-restriction} maps the function $f=\tr(\rho(\gamma)\xi^k)$ on $\cR_{n_1+n_2}(M)$ to $f\otimes1+1\otimes f$.
Since \eqref{eq:block-restriction} is a homomorphism of rings, the transpose of the multiplication by $f$ is a derivation.
The last statement is \eqref{eq:power-sums} for $\rho=U$.
\end{proof}

\begin{example}\label{ex:projective-space}
Let $M=L(2,1)$ be the real projective space of dimension three, and let $n=1$.
We write down both spaces and compare them.

The space $\Map(M,BU(1))$ of line bundles has two components, for the trivial and for the nontrivial line bundle.
So \cref{prop:rank-one} gives $\Vaut_1(M)=(\C\delta_0\oplus\C\delta_1)\otimes\C[x]^\vee$, where $\delta_0$ and $\delta_1$ are the classes of a point in the two components.
The core $\lambda$ generates $\pi_1(M)=\Z/2$.
A modification of a line bundle at a point that moves along $\lambda$ changes the component, and $D_{\lambda,k}$ is the exchange of $\delta_0$ and $\delta_1$, followed by the transpose of the multiplication by $x^k$ (\cref{lem:rank-one-operators}).

On the spectral side, there are two characters of $\pi_1(M)$, with the values $1$ and $-1$ at $\lambda$.
By \cref{prop:spectral}, $\Vspec_1(M)$ is the sum of two copies of $\C[x]^\vee$, and the operator of $\tr(\rho(\lambda)\xi^k)$ is the transpose of the multiplication by $x^k$ on the first copy and by $-x^k$ on the second one.

The vectors $\delta_0+\delta_1$ and $\delta_0-\delta_1$ are eigenvectors of the exchange for the eigenvalues $1$ and $-1$.
So up to scalars, $\Theta$ maps them to the generators of degree zero in the copies of $\C[x]^\vee$ for the two characters.
For $n=1$, the comparison is thus the Fourier transform on the finite group $H_1(M;\Z)$.
\end{example}
\section{The sheaf of the twisted interval bundle}\label{sec:piece}

In this section, we construct the sheaf $\bS_N$ and compute its pairing with induced sheaves.

By \eqref{eq:solid-summand}, the sheaf $\bS_H$ of the second piece is the invariant part of a sheaf induced from $\Pic^0(E)^n$.
So we have to integrate over the stack of bundles with a hermitian form and a full flag.
The relative position of a flag and its orthogonal flag cuts this stack into strata, one for every involution in $S_n$.
A fixed point of the involution contributes a line bundle with a hermitian form, and a two-cycle contributes an isotropic line bundle.
In \cref{sec:comparison}, we will see that the two-cycles account for the irreducible representations of $\pi_1(M)$ of dimension two.

In place of the coefficients given by $H$, we use universal coefficients on $\Pic^0(E)^n$.
They form a family over the torus $\Spec\sfB$ defined in \cref{subsec:universal}, and $\bS_H$ belongs to one point of this torus.
This family allows us to divide by differences of eigenvalues, which can vanish at the point of $\bS_H$.
The same coefficients work if the first piece is a solid torus, and we treat both cases together from \cref{subsec:universal} on.

\subsection{Bundles with a hermitian form}\label{subsec:real-stack}

We first define the stack $\cB_n(N)$ and show that it has dimension zero.
As in \cref{subsec:results}, the torus $E$ has a complex structure for which the deck transformation $\tau$ of $E$ over the Klein bottle is antiholomorphic.
For example, we can take $E=\C/(\Z+i\Z)$ and $\tau(z)=\bar z+\tfrac12$.
In this case, $a$ is the lift $z\mapsto\bar z+\frac12$ of $\tau$ to $\C$, and $b$ is the translation by $i$.
Hence $a^2$ is the translation by $1$, and $aba^{-1}=b^{-1}$.

For a vector bundle $\cE$ on $E$, let $\cE^\sigma=\tau^*\overline{\cE}^\vee$.
The functor $\cE\mapsto\cE^\sigma$ is contravariant, and $(\cE^\sigma)^\sigma=\cE$.
It changes the sign of the degree of the bundle, because $\tau$ reverses the orientation, and complex conjugation and duality both change the sign of the first Chern class.
An isomorphism $h\colon\cE\to\cE^\sigma$ is \emph{hermitian} if $h^\sigma=h$.
Such an $h$ is a family of nondegenerate sesquilinear pairings $h\colon\cE_y\times\cE_{\tau y}\to\C$ with $h(v',v)=\overline{h(v,v')}$.
If $h$ exists, then the degree of the bundle $\cE$ is zero.

A unitary representation of $\pi_1(N)$ gives an example.
It defines a flat unitary bundle on the Klein bottle.
Let $\cE$ be its pull-back to $E$, and let $\tilde\tau\colon\cE_{\tau y}\to\cE_y$ be the canonical isomorphism.
Then $h(v,v')=\langle v,\tilde\tau v'\rangle$ is hermitian, because $\tilde\tau$ is unitary and $\tilde\tau^2=1$.

To define families of pairs $(\cE,h)$, we use real algebraic geometry.
By descent, the pair $(E,\tau)$ is $E_{\RP}\times_{\RP}\C$ for a smooth projective curve $E_{\RP}$ over $\RP$ without real points.
For an $\RP$-scheme $S$ and a vector bundle $\cE$ on $E_{\RP}\times_{\RP}\C\times_{\RP}S$, let $\cE^\sigma$ be the dual of the pull-back of $\cE$ under the complex conjugation of the factor $\C$.
For $S=\Spec\RP$, this agrees with the definition above.
Let $\cB_n^{\mathrm{alg}}(S)$ be the groupoid of pairs $(\cE,h)$ of a vector bundle $\cE$ of rank $n$ and an isomorphism $h\colon\cE\to\cE^\sigma$ with $h^\sigma=h$.
We require that the degree of the bundle $\cE$ is zero on every geometric component of the fibers over $S$.

\begin{proposition}\label{prop:real-stack}
The stack $\cB_n^{\mathrm{alg}}$ is algebraic and smooth of dimension zero over $\RP$, and its groupoid of real points is the groupoid of the pairs in \cref{def:pieces}\ref{it:piece-twisted}.
The real points form a real analytic stack $\cB_n(N)$ that is smooth of dimension zero.
It is a union of open substacks $[Y/\GL_m(\C)]$ with real analytic manifolds $Y$ of dimension $2m^2$, and $k_N$ is given by equivariant real analytic maps from the manifolds $Y$ to charts of $\Bun_n(E)$.
\end{proposition}

\begin{proof}
Let $\Bun_{n,0}$ be the stack of vector bundles on $E$ of rank $n$ and degree zero.
It is the union of an increasing sequence of open substacks $[Q/\GL_m]$, where $Q$ is a smooth quasi-projective scheme over $\C$, an open part of a Quot scheme.
Let $\mathcal R$ be the Weil restriction of $\Bun_{n,0}$ from $\C$ to $\RP$, and let $\mathcal G_m$ be that of $\GL_m$.
Since the sequence is increasing, every map from a quasi-compact scheme to $\mathcal R$ factors through the Weil restriction of one $[Q/\GL_m]$.
Hence $\mathcal R$ is the union of the open substacks $[Q'/\mathcal G_m]$, where $Q'$ is the Weil restriction of $Q$.

The map $\cB_n^{\mathrm{alg}}\to\mathcal R$ that forgets $h$ is representable and affine.
Indeed, the homomorphisms $\cE\to\cE^\sigma$ are represented by an affine scheme of finite type over the base, and the condition $h^\sigma=h$ is closed.
The pairs of a homomorphism and its inverse form a closed subscheme of the pairs of homomorphisms.
So $\cB_n^{\mathrm{alg}}$ is algebraic, and it is the union of open substacks $[Y'/\mathcal G_m]$ with $Y'$ affine over $Q'$.

Over $\C$, the curve $E_{\RP}\times_{\RP}\C\times_{\RP}\C$ is a disjoint union of two curves, and the conjugation of the first factor $\C$ exchanges them.
So $\cE$ is a pair of bundles, one on each curve, and $h$ identifies the second one with the dual of the first.
Therefore, $\cB_n^{\mathrm{alg}}\times_{\RP}\C\simeq\Bun_{n,0}$, which is smooth of dimension zero.
Hence $\cB_n^{\mathrm{alg}}$ is smooth of dimension zero, and $Y'$ is smooth of dimension $\dim_{\RP}\mathcal G_m=2m^2$.

A real point of $[Y'/\mathcal G_m]$ is a $\mathcal G_m$-torsor over $\RP$ with an equivariant map to $Y'$.
The torsor is trivial, because $H^1(\RP,\mathcal G_m)=H^1(\C,\GL_m)=0$ by Shapiro's lemma and Hilbert's theorem~90.
So the groupoid of real points is that of $[Y/\GL_m(\C)]$, where $Y=Y'(\RP)$ is a real analytic manifold of dimension $2m^2$.
If $Y'_1$ and $Y'_2$ are two charts of the same open substack, then $Y'_1\times_{\cB_n^{\mathrm{alg}}}Y'_2$ is a torsor over each of them.
Hilbert's theorem~90 also holds over semilocal rings, so the real points of this torsor are a principal bundle.
Hence the quotient stacks of the two charts agree, and they glue to a real analytic stack.
On the chart $Y$, the map $k_N$ is the map $Y'(\RP)\to Q'(\RP)=Q(\C)$.
\end{proof}

The same construction applies to the other stacks over $\cB_n(N)$, such as the stacks of flags and their strata.
They are real points of algebraic stacks over $\RP$ that are locally quotients by groups $\mathcal G_m$.
By \ref{in:operations}, the functors $k_{N!}$ and $k_N^*$ exist for all complexes of sheaves, with base change and the projection formula.

The tangent complex of $\cB_n(N)$ at $(\cE,h)$ is $R\Gamma_{\RP}(\End(\cE))[1]$, where $R\Gamma_{\RP}(\End(\cE))$ is the following real form of $R\Gamma(E,\End(\cE))$.
Let $\phi^*=h^{-1}\phi^\sigma h$ be the adjoint of an endomorphism $\phi$ with respect to $h$.
Then $\phi\mapsto-\phi^*$ is an antilinear involution of $R\Gamma(E,\End(\cE))$, and $R\Gamma_{\RP}(\End(\cE))$ is its fixed part.

\begin{remark}\label{rem:flat-unitary}
Unlike for a solid torus, the stack of flat unitary bundles on $N$ has the wrong dimension, already for $n=2$.
Let $0<\arg\zeta<\pi$ and $\lvert\theta\rvert=1$.
The character of $\pi_1(E)$ with the values $\theta$ at $a^2$ and $\zeta$ at $b$ induces an irreducible unitary representation of $\pi_1(N)$ of dimension two.
These representations, an open annulus with the stabilizer $U(1)$, form a stack of dimension $2-1=1$.
The pull-back of $\bS_H$ to the annulus is a local system in degree zero with the fiber $\C[(\Z^2/\mu_H)^2]$.
For a suitable generator of $\Z^2/\mu_H\simeq\Z$, the loop of the annulus acts by the translation by $(r,r)$.
By \cref{lem:compact-supports}, the open annulus contributes $\C[\Z^2/(r,r)]\otimes\C[x]^\vee[-1]$ to the cohomology with compact support.
This contribution lies in degrees at most $1$, and it has infinite dimension in degree $1$.
On the spectral side, all degrees are at most zero.
The pair $(\cE,h)$ of such a representation has the automorphism group $\{(z,\bar z^{-1})\}\simeq\C^\times$ in place of $U(1)$, which corrects the dimension to zero.
We do not claim that the contribution of the annulus survives in the cohomology of the whole stack of flat unitary bundles.
\end{remark}

\subsection{Quotients of vector bundles}\label{subsec:vector-stacks}

The strata of the stack of flags are built from quotients $[V_1/V_0]$ of vector bundles in which the rank of the map $V_0\to V_1$ need not be constant.
In this subsection, we integrate over such quotients and keep track of the orientations.
For a real vector bundle $V$, let $\ori(V)$ be the local system of its orientations.
Its square is trivial.

\begin{proposition}\label{prop:vector-stacks}
Let $d\colon V_0\to V_1$ be a map of real vector bundles of ranks $r_0,r_1$ on a stack $B$, and let $q\colon\mathcal T\to B$ be a torsor for $[V_1/V_0]$, where all data are differentiable.
Then $q_!q^*F\simeq F\otimes\ori(V_1)\otimes\ori(V_0)[r_0-r_1]$ for every sheaf $F$ on $B$.
Where $d$ is an isomorphism, the identification $q_!q^*F=F$ corresponds to the trivialization of $\ori(V_1)\otimes\ori(V_0)$ by $d$.
\end{proposition}

\begin{proof}
By the projection formula, we may assume that $F=\C$.
First, let $\mathcal T=[V_1/V_0]$.
Let $p\colon V_1\to\mathcal T$ be the quotient map, and let $\tilde q=qp\colon V_1\to B$ be the projection.
The map $p$ is a torsor for the vector bundle $V_0$.
The map $p_!p^!\C\to\C$ is an isomorphism, because this can be checked on a smooth cover, where the torsor is trivial.
Since $p^!\C=\ori(V_0)[r_0]$, we obtain $p_!\C=\ori(V_0)[-r_0]$.
In the same way, $\tilde q_!\C=\ori(V_1)[-r_1]$.
The formula follows from $\tilde q_!=q_!p_!$.
If $d$ is an isomorphism, then $\mathcal T=B$ and $p=\tilde q$ is the projection of $V_1$, on which $V_0$ acts through $d$.
So the two descriptions of $p_!\C$ are compared by $d$.

Now, let $\mathcal T$ be any torsor, and let $L=\ori(V_1)\otimes\ori(V_0)[r_1-r_0]$.
The relative tangent complex of $q$ is the pull-back of $V_0\to V_1$, and we obtain $q^!\C=q^*L$.
Indeed, where the torsor is trivial, this follows from $\tilde q^!=p^!q^!$ and the formulas for $p$ and $\tilde q$.
Two trivializations differ by the translation by a section of $[V_1/V_0]$, which preserves the orientations, because its differential on the fibers is the identity. So the local isomorphisms glue.
We claim that the map $q_!q^!\C\to\C$ is an isomorphism.
This can be checked after the base change to a smooth cover of $B$ on which the torsor is trivial, so we may assume that $\mathcal T=[V_1/V_0]$.
Let $p$ and $\tilde q=qp$ be as above.
The composite of $q_!p_!p^!q^!\C\to q_!q^!\C$ and $q_!q^!\C\to\C$ is the map $\tilde q_!\tilde q^!\C\to\C$.
The first map and the composite are isomorphisms by homotopy invariance, because $p$ and $\tilde q$ are locally projections of vector bundles.
This proves the claim.
Hence $q_!\C\otimes L=\C$ by the projection formula.
\end{proof}

We apply \cref{prop:vector-stacks} to the cohomology of families of vector bundles on a curve.
Such a family gives a complex on the base $B$ that is locally represented by a map $d\colon V_0\to V_1$ as in the proposition.
Two representatives differ by acyclic complexes $V'_0\simeq V'_1$, whose orientation systems cancel by the differential.
So the local system $\ori(V_1)\otimes\ori(V_0)$, the \emph{orientation system} of the family, is defined on all of $B$.
It has a canonical trivialization on the open set where the complex is acyclic.

\begin{lemma}\label{lem:crossing}
Let $B$ be an open interval around $0$, and let $d\colon V_0\to V_1$ be a smooth map of real vector bundles on $B$ that is an isomorphism outside $0$.
Assume that the kernel and the cokernel of $d$ at $0$ are lines, and that the derivative of $d$ at $0$ induces an isomorphism between them.
Then the trivializations of $\ori(V_1)\otimes\ori(V_0)$ by $d$ on the two sides of $0$ differ by the sign $-1$.
\end{lemma}

\begin{proof}
We trivialize $V_0$ and $V_1$.
Choose complements of the kernel and of the image of $d$ at $0$.
In block form with respect to these decompositions, one diagonal block is invertible at $0$, and the other blocks vanish at $0$.
The other diagonal block is a function whose derivative at $0$ is not zero.
Hence $\det d$ has a simple zero at $0$, and it changes its sign there.
\end{proof}

\subsection{Line bundles with a hermitian form}\label{subsec:real-line-bundles}

We now describe $\cB_1(N)$.
A line bundle $\cL$ of degree zero on $E$ has a unique structure of a flat unitary line bundle up to a scalar.
Let $\theta$ and $\zeta$ be its holonomies along $a^2$ and $b$.
They identify $\Pic^0(E)$ with the stack $[U(1)^2/\C^\times]$ for the trivial action of $\C^\times$.
The map $\tau$ sends $a^2$ to $a^2$ and $b$ to $b^{-1}$ in $\pi_1(E)$, and the conjugate dual of a unitary line bundle has the same holonomies.
Hence
\begin{equation}\label{eq:sigma-holonomy}
\cL^\sigma\ \text{has the holonomies}\ (\theta,\zeta^{-1}).
\end{equation}

\begin{lemma}\label{lem:real-line-bundles}
The stack $\cB_1(N)$ is the stack of unitary characters of $\pi_1(N)$.
It has two components, for the values $\zeta=\pm1$ of the character at $b$, and each of them is the product of the circle of the values $\eta$ at $a$ with $BU(1)$.
The map $k_N\colon\cB_1(N)\to\Pic^0(E)$ is the restriction of characters, $(\eta,\zeta)\mapsto(\eta^2,\zeta)$.
\end{lemma}

\begin{proof}
A unitary character of $\pi_1(N)$ is given by its values $\eta$ and $\zeta$ with $\zeta=\zeta^{-1}$, which gives the stated stack.
By the construction in \cref{subsec:real-stack}, a unitary character defines a pair $(\cL,h)$, and $\cL$ has the holonomies $(\eta^2,\zeta)$.
We show that the resulting map to $\cB_1(N)$ is an isomorphism.

By \eqref{eq:sigma-holonomy}, a line bundle $\cL$ of degree zero has a hermitian form if and only if $\zeta=\pm1$.
In this case, the hermitian maps $\cL\to\cL^\sigma$ form a real line, and an automorphism $z\in\C^\times$ of $\cL$ multiplies them by $\lvert z\rvert^{2}$ or by its inverse.
So there are two classes of $h$, which differ by the sign, and the automorphism group of $(\cL,h)$ is $U(1)$.
The two values of $\eta$ with $\eta^2=\theta$ also differ by the sign, and a change of the sign of $\eta$ changes the sign of $h$.
Hence the map is a bijection on isomorphism classes and an isomorphism on automorphism groups.
The tangent complex of $\cB_1(N)$ has the cohomology $i\RP$ in degree $-1$ and a real line in degree $0$.
The derivative in the direction of $\eta$ is not zero in this line, because the holonomy $\eta^2$ changes.
So the map is also an isomorphism on tangent complexes, and therefore an isomorphism of smooth stacks.
\end{proof}

\subsection{Universal coefficients}\label{subsec:universal}

In this subsection, we replace the coefficients of the solid torus $H$ by a family that contains them.
Let $M=X\cup_EH$ be a lens space or a prism manifold, so that $X$ is a solid torus or $X=N$.
We fix a basis $a_1,a_2$ of $\pi_1(E)$.
For $X=N$, we take $a_1=a^2$ and $a_2=b$, and the meridian of $H$ is $\mu_H=a^{2r}b^s$ with coprime integers $r,s$ and $rs\ne0$.
For a solid torus $X$, we take $a_1=\lambda$, whose image generates $\pi_1(X)$, and we take for $a_2$ the meridian $\mu$ of $X$.
Then $\mu_H=\lambda^p\mu^q$ with coprime integers $p\ge1$ and $q$, and $\pi_1(M)=\Z^2/\langle\mu,\mu_H\rangle\simeq\Z/p$.

By \eqref{eq:loops-picard}, loops of line bundles of degree zero correspond to elements of $\pi_1(E)$, by Poincar\'e duality up to a sign.
For $X=N$, the loop in which the holonomy $\theta$ along $a^2$ moves once around the circle corresponds to $b^{\pm1}$.
The loop in which the holonomy $\zeta$ along $b$ moves once around the circle corresponds to $a^{\mp2}$.

Let $\sfA=\C[\Z^{2n}]=\C[\alpha_i^{\pm1},\beta_i^{\pm1}]$, where $\alpha_i,\beta_i$ are $a_1,a_2$ in the $i$-th factor.
For $\gamma\in\pi_1(E)$, we write $\gamma_i\in\sfA$ for $\gamma$ in the $i$-th factor.
Let $\mu_i$ be the meridian $\mu_H$ in the $i$-th factor, so that $\mu_i=\alpha_i^r\beta_i^s$ for $X=N$ and $\mu_i=\alpha_i^p\beta_i^q$ for a solid torus.
Let $\sfB=\C[\mu_1^{\pm1},\dots,\mu_n^{\pm1}]\subset\sfA$.
Let $\cM_{\sfA}$ be the local system on $\Pic^0(E)^n$ with the fiber $\sfA$ on which $\gamma$ in the $i$-th factor of $\pi_1(\Pic^0(E)^n)=\Z^{2n}$ acts by the multiplication by $\gamma_i^{-1}$.
We use the inverse, because a loop in one argument of the pairing becomes the inverse loop in the other argument.
Put
\[
\sfQ=H^\bullet\pair{\bS_X}{\Ind(\cM_{\sfA})}.
\]
With the inverse, a loop $\gamma$ in $E$ acts on $\sfQ$ through $\bS_X$ as the multiplication by $\sum_i\gamma_i$ (\cref{lem:boundary-loops}).

Since $\sfA$ is commutative, it acts on $\cM_{\sfA}$ by multiplication and hence on $\sfQ$.
The cup product with the class $x_i$ of \cref{prop:point-operators} is a map $\cM_{\sfA}\to\cM_{\sfA}[2]$, and it acts on $\sfQ$ as an operator of degree $2$.
For $v\in S_n$, let $v\colon\Pic^0(E)^n\to\Pic^0(E)^n$ be the map that moves the $i$-th entry to the place $v(i)$.
It lifts to $\cM_{\sfA}$ by the automorphism $\alpha_i\mapsto\alpha_{v(i)}$, $\beta_i\mapsto\beta_{v(i)}$ of $\sfA$, where the fiber at the tuple of trivial line bundles is identified with $\sfA$.
Let $\Bun_n^{\mathrm{reg}}\subset\Bun_n(E)$ be the open substack of the sums of $n$ different line bundles of degree zero.
A flag in $\Fl_n$ of such a bundle is an order of its summands.
So $\flmap$ is a torsor for $S_n$ over $\Bun_n^{\mathrm{reg}}$, where $v\in S_n$ maps the flag with the subquotients $(\cL_i)$ to the flag with the subquotients $v(\cL_i)$.
Together with the lifts to $\cM_{\sfA}$, this gives an action of $S_n$ on the restriction of $\Ind(\cM_{\sfA})=\flmap_!\gr^*\cM_{\sfA}$ to $\Bun_n^{\mathrm{reg}}$.

The stalk of $\Ind(\cM_{\sfA})$ at a sum of $n$ different line bundles is the direct sum of $n!$ copies of $\sfA$, one for every order, in degree zero.
So $\Ind(\cM_{\sfA})$ is in the heart.
By \cref{prop:semistable} and the remarks after its proof, the endomorphisms of degree zero of an object in the heart are those of its stalk as a representation of $\sfW_n$.
This representation is given by the restriction to $\Bun_n^{\mathrm{reg}}$.
Hence the action of $S_n$ extends uniquely to $\Ind(\cM_{\sfA})$.
By functoriality, $S_n$ acts on $\sfQ$.
For $v\in S_n$, we have $v\,\alpha_i\,v^{-1}=\alpha_{v(i)}$ and $v\,\beta_i\,v^{-1}=\beta_{v(i)}$ on $\sfQ$, so that the action is semilinear over $\sfA$.

\begin{lemma}\label{lem:boundary-loops}
With the notation of \cref{subsec:universal}, every operator on $\sfQ$ that is induced by a map $\bS_X\to\bS_X[j]$ commutes with $\sfA$, with the $x_i$ and with $S_n$.
For $\gamma\in\pi_1(E)$, the operator $D_{\gamma,0}$ of $\bS_X$ acts on $\sfQ$ as the multiplication by $\sum_{i=1}^n\gamma_i\in\sfA$.
\end{lemma}

\begin{proof}
The first statement holds because the pairing is a functor of two arguments.
For the second, $\Ind(\cM_{\sfA})$ is in the heart.
By \cref{lem:two-arguments}\ref{it:two-heart}, $D_{\gamma,0}$ acts on $\sfQ$ through the action of $\sum_i\gamma_i^{-1}\in\C[\sfW_n]$ on the stalk of $\Ind(\cM_{\sfA})$.
By the definition of $\cM_{\sfA}$, this element acts on each of the $n!$ summands of the stalk as the multiplication by $\sum_i\gamma_i\in\sfA$.
\end{proof}

\begin{lemma}\label{lem:specialization}
With the notation of \cref{subsec:universal}, let $\C$ be the $\sfB$-module on which every $\mu_i$ acts by $1$.
\begin{enumerate}
\item\label{it:special-free} The $\sfB$-module $\sfQ$ is free of finite rank in every degree, and it is zero in odd and in positive degrees.
\item\label{it:special-iso} There is an isomorphism $\Vaut_n(M)\simeq(\sfQ\otimes_{\sfB}\C)^{S_n}$ of graded vector spaces. It commutes with all operators that are induced by maps $\bS_X\to\bS_X[j]$, in particular with the $D_{\gamma,k}$.
\end{enumerate}
\end{lemma}

For a solid torus $X$, \ref{it:special-free} is part of \cref{lem:solid-universal}, and for $X=N$, it follows from \cref{prop:strata}.
The proofs of these statements do not use \ref{it:special-iso}.

\begin{proof}[Proof of \ref{it:special-iso}]
Let $\cM_1=\cM_{\sfA}\otimes_{\sfB}\C$, which is a local system with the fiber $\sfA\otimes_{\sfB}\C=\C[(\Z^2/\mu_H)^n]$.
Since $\sfA$ is free over $\sfB$, this is also the derived tensor product.
The augmentation ideal of $\sfB$ is stable under $S_n$, so $S_n$ acts on $\Ind(\cM_1)=\Ind(\cM_{\sfA})\otimes_{\sfB}\C$.
The local system $\cM_1$ is the external tensor power of the local system for $n=1$, which has the fiber $\C[\Z^2/\mu_H]$ on which $\gamma$ acts by the multiplication by $\gamma^{-1}$.
By \cref{prop:solid-torus} for $n=1$, the inversion of the group $\Z^2/\mu_H$ identifies the latter with $\bS_{H,1}$.
So $\cM_1\simeq\bS_{H,1}^{\boxtimes n}$, compatibly with the permutations of the factors, and \eqref{eq:solid-summand} identifies $\Ind(\cM_1)^{S_n}$ with $\bS_H$.

Invariants of a finite group are exact, and the pairing preserves colimits.
So $\Vaut_n(M)$ is the part that is fixed by $S_n$ in the cohomology of $\pair{\bS_X}{\Ind(\cM_{\sfA})}\otimes_{\sfB}\C$, where the tensor product is derived.
By \ref{it:special-free}, the cohomology $\sfQ$ of the first factor is flat over $\sfB$ in every degree, and $\C$ has a finite free resolution over $\sfB$.
Hence the cohomology of the tensor product is $\sfQ\otimes_{\sfB}\C$.
The isomorphism is induced by maps of the second argument of the pairing, so it commutes with all operators that are induced by maps of the first argument.
\end{proof}

\subsubsection*{Solid tori}
If $X$ is a solid torus, then $\sfQ$ has a simple description.
Let $\cX=\C[x_1,\dots,x_n]$ with $\deg x_i=2$, and let $\cX^\vee$ be its graded dual, on which $\cX$ acts by the transpose of the multiplication.
We write $\sfQ^{(1)}$ for the space $\sfQ$ with $n=1$.

\begin{lemma}\label{lem:solid-universal}
Let $X$ be a solid torus, and let $T\subset\Spec\sfA$ be given by $\beta_i=1$ for all $i$.
Then $\sfQ\simeq(\sfQ^{(1)})^{\otimes n}$, and $S_n$ permutes the factors.
As a module over $\sfA\otimes\cX$, $\sfQ$ is isomorphic to $\cO(T)\otimes\cX^\vee$.
The scheme $T$ is finite and \'etale over $\Spec\sfB$, and $\sfQ$ is free of finite rank over $\sfB$ in every degree.
\end{lemma}

\begin{proof}
By \eqref{eq:solid-pairing}, $\sfQ=H^\bullet R\Gamma_c\bigl(\cB_1(X)^n,(k_{X,1}^n)^*\cM_{\sfA}\bigr)$.
The K\"unneth formula gives the tensor power.
The stack $\cB_1(X)$ is $U(1)\times BU(1)$, where the circle parametrizes the unitary characters of $\pi_1(E)$ that are trivial on $\mu$.
A generator of its fundamental group is a primitive class in $H^1(E;\Z)$ that vanishes on $\mu$, so it corresponds to $\mu^{\pm1}$ under Poincar\'e duality.
Hence it acts on $\cM_{\sfA}$ for $n=1$ by $\beta_1^{\pm1}$.
Since $\beta_1-1$ is not a zero divisor in $\sfA$, the homology of the circle is $\sfA/(\beta_1-1)$ in degree zero.
By \cref{lem:compact-supports}, $\sfQ^{(1)}$ is the tensor product of this space with $H_\bullet(BU(1);\C)=\C[x_1]^\vee$, without a shift.
This proves the description of $\sfQ$.
On $T$, we have $\mu_i=\alpha_i^p$ with $p\ge1$, which gives the last statement.

Over the open part of $\cB_1(X)^n$ where the restrictions of the line bundles to $E$ are pairwise not isomorphic, a flag is an order of the summands, and $S_n$ acts by the permutation of the factors.
The action of $S_n$ on $\sfQ$ is induced by that on $\Ind(\cM_{\sfA})$.
Since \cref{lem:projection} and the extension by zero from this open part are natural in the second argument of the pairing, the map from the cohomology with compact support of the open part, with the group $U(1)^n$, to $\sfQ$ is equivariant.
We take the union of the translates of a small ball under $S_n$.
Its cohomology with compact support already maps onto $\sfQ$.
Indeed, the homology of the ball in degree zero is the fiber $\sfA$, and $\cO(T)$ is the space of coinvariants of this fiber.
Hence $S_n$ permutes the factors of $\sfQ$.
There is no sign, because $\sfQ^{(1)}$ is in even degrees.
\end{proof}

\subsection{The strata}\label{subsec:strata}

From here to the end of this section, let $X=N$.
We cut the stack of flags into strata and compute the contribution of every stratum to $\sfQ$.
Let $\Fl_n(N)=\cB_n(N)\times_{\Bun_n(E)}\Fl_n$.
By \cref{lem:projection}, base change and the projection formula,
\begin{equation}\label{eq:flags-integral}
\pair{\bS_N}{\Ind(\cM)}\simeq R\Gamma_c\bigl(\cB_n(N),k_N^*\Ind(\cM)\bigr)\simeq R\Gamma_c\bigl(\Fl_n(N),\gr^*\cM\bigr)
\end{equation}
for every local system $\cM$ on $\Pic^0(E)^n$.

\subsubsection*{The relative position}
A point of $\Fl_n(N)$ is a semistable bundle $\cE$ of degree zero with a hermitian isomorphism $h$ and a flag $0=\cE_0\subset\cE_1\subset\dots\subset\cE_n=\cE$ whose subquotients $\cL_i=\cE_i/\cE_{i-1}$ have degree zero.
Let $\cE_i^\perp\subset\cE$ be the kernel of the map $\cE\simeq\cE^\sigma\to\cE_i^\sigma$.
Then $\cE=\cE_0^\perp\supset\dots\supset\cE_n^\perp=0$ is the \emph{orthogonal flag}, and $\cE_{j-1}^\perp/\cE_j^\perp\simeq\cL_j^\sigma$.

The semistable bundles of degree zero form an abelian category, in which all objects have finite length and the line bundles of degree zero are simple.
In this category, we compare the two flags as in the Jordan--H\"older theorem.
For every $i$, the filtration of $\cL_i$ induced by the orthogonal flag has exactly one nonzero step, and we write $w(i)=j$ if this step is the one of $\cE_{j-1}^\perp/\cE_j^\perp$.
Then $w$ is a permutation, which we call the \emph{relative position} of the two flags, and $\cL_i\simeq\cL_{w(i)}^\sigma$.
Since $h$ is hermitian, we have $(\cE_i^\perp)^\perp=\cE_i$, and duality exchanges the roles of the two flags.
Hence $w^{-1}=w$.

We call the two-cycles of an involution $w$ its \emph{pairs}.
We write $l$ for their number and $f=n-2l$ for the number of fixed points of $w$.
Let $\Fl_w\subset\Fl_n(N)$ be the stratum where the flag and its orthogonal flag have the relative position $w$.
For $w=1$, every $\cL_i$ maps isomorphically to $\cL_i^\sigma$, and $\cE$ is an orthogonal sum of line bundles with hermitian forms.
For $n=2$, there is one other stratum.
It consists of the bundles with an isotropic line subbundle $\cL_1=\cE_1=\cE_1^\perp$, and $\cE$ is an extension of $\cL_1^\sigma$ by $\cL_1$.

The rank of the map $\cE_i\to\cE/\cE_j^\perp$ on a stratum is the number $m_{ij}(w)$ of all $k\le i$ with $w(k)\le j$.
It is the same at all points of $E$, because the kernels and images in the abelian category are subbundles.
The numbers $m_{ij}(w)$ determine $w$.
So we can define a partial order on the involutions, where $w'\le w$ if $m_{ij}(w')\le m_{ij}(w)$ for all $i$ and $j$.
The condition that a map of vector bundles has at least a given rank is open.
Hence the strata are locally closed, and the closure of $\Fl_w$ is contained in the union of the $\Fl_{w'}$ with $w'\le w$.
We choose a total order $w_1,w_2,\dots$ of the involutions such that $w'\le w$ implies that $w$ does not come after $w'$.
Then the union $\Fl_{\le m}$ of the strata of $w_1,\dots,w_m$ is open for every $m$, and $w_1=1$.

\subsubsection*{The structure of a stratum}
For an involution $w$, let
\[
\cB_w=\cB_1(N)^f\times\Pic^0(E)^l,
\]
with one factor $\cB_1(N)$ for every fixed point and one factor $\Pic^0(E)$ for every pair.
Let $g_w\colon\cB_w\to\Pic^0(E)^n$ be the map with the following components $\cL_1,\dots,\cL_n$.
For a fixed point $i$, the component $\cL_i$ is the underlying line bundle of the $i$-th factor.
For a pair $i<j$ with the factor $\cL\in\Pic^0(E)$, the components are $\cL_i=\cL$ and $\cL_j=\cL^\sigma$.
The subquotients of the flag define a map $\Fl_w\to\cB_w$, and $\gr$ is its composite with $g_w$.

For a pair $i<j$ of $w$, the line bundle $\cL_i\otimes\cL_j^{-1}=\cL\otimes(\cL^\sigma)^{-1}$ on $E$ has a natural isomorphism with its complex conjugate pulled back by $\tau$.
Let $R\Gamma_{\RP}(\cL\otimes(\cL^\sigma)^{-1})$ be the fixed part of the involution $\phi\mapsto-\phi^*$ on its cohomology, where $\phi^*$ is the adjoint as in \cref{subsec:real-stack}.
Let $\ori_{ij}$ be the orientation system of this family of complexes on $\cB_w$, in the sense of \cref{subsec:vector-stacks}.

\begin{lemma}\label{lem:stratum}
With the notation of \cref{subsec:strata}, let $w\in S_n$ be an involution, and let $\cM$ be a local system on $\Pic^0(E)^n$.
\begin{enumerate}
\item\label{it:stratum-integral} There is a natural isomorphism $R\Gamma_c(\Fl_w,\gr^*\cM)\simeq R\Gamma_c\bigl(\cB_w,g_w^*\cM\otimes\bigotimes\ori_{ij}\bigr)$, where the tensor product is over the pairs $i<j$ of $w$.
\item\label{it:stratum-regular} Over the open part of $\cB_w$ where the line bundles $\cL_1,\dots,\cL_n$ are different, the map $\Fl_w\to\cB_w$ is an isomorphism. There the isomorphism in \ref{it:stratum-integral} is given by the canonical trivializations of the $\ori_{ij}$ on the locus where $R\Gamma_{\RP}(\cL_i\otimes\cL_j^{-1})=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is to write $\Fl_w$ as a stack of torsors for a group whose unipotent radical has a central filtration.
Each step of the filtration gives a torsor for a quotient of vector bundles, and we apply \cref{prop:vector-stacks}.

\emph{The group.}
Let $\cE^0=\cO^n$ with the standard basis $e_1,\dots,e_n$ and the standard flag.
Let $h^0$ be the hermitian form for which $e_i$ and $e_{w(i)}$ have the pairing $1$ and all other pairings of basis vectors are zero.
Then $\cE_j^{0,\perp}$ is generated by the $e_k$ with $w(k)>j$, and the relative position is $w$.
Let $\mathcal G_w$ be the group scheme over $E_{\RP}$ of the automorphisms of $(\cE^0,h^0)$ that preserve the flag.
We claim that every point of $\Fl_w$ is locally isomorphic to the standard one.
After the pull-back along the \'etale map $E\to E_{\RP}$, a pair $(\cE,h)$ is the same as the bundle $\cE$ alone, because the second of the two components of $E\times_{E_{\RP}}E$ carries the bundle determined by $h$.
In this form, a flag becomes a pair of flags of $\cE$, the given one and the orthogonal one.
On a stratum, all intersections of the terms of the two flags are subbundles.
So there is locally a basis $e_1,\dots,e_n$ of $\cE$ such that $e_i$ is a section of $\cE_i\cap\cE_{w(i)-1}^\perp$ that generates $\cL_i$.
This proves the claim.
Therefore, $\Fl_w$ is the stack of $\mathcal G_w$-torsors on $E_{\RP}$ for which the line bundles $\cL_i$ have degree zero.
The same argument holds in families over a base $S$.

\emph{The filtration.}
Let $e_{ik}$ be the matrix entry that maps $e_k$ to $e_i$.
Over $E$, the group $\mathcal G_w$ is the group of invertible matrices that preserve both flags.
Its Levi quotient is the group of diagonal matrices. The torsors for the real form of this quotient, with line bundles of degree zero, are the points of $\cB_w$.
The unipotent radical $\mathcal K$ has the entries $e_{ik}$ with $i<k$ and $w(k)<w(i)$.
Put $\ell(i,k)=(k-i)+(w(i)-w(k))$, which is at least $2$ for these entries.
If $e_{ik}$ and $e_{km}$ are two entries of $\mathcal K$, then $e_{im}$ is one, and $\ell(i,m)=\ell(i,k)+\ell(k,m)$.
The adjoint with respect to $h^0$ maps the entry $(i,k)$ to the entry $(w(k),w(i))$, and $\ell(w(k),w(i))=\ell(i,k)$.
So the entries with $\ell\ge c$ define a normal subgroup $\mathcal K_c$ of $\mathcal G_w$ over $E_{\RP}$.
The quotient $\mathcal K_c/\mathcal K_{c+1}$ is a vector group, and it is central in $\mathcal K/\mathcal K_{c+1}$.

\emph{One step.}
Let $P$ be a torsor for $\mathcal G_w/\mathcal K_c$ over $E_{\RP}\times S$, where $S$ is affine, and let $\mathcal V_P$ be the vector bundle obtained from $\mathcal K_c/\mathcal K_{c+1}$ by twisting with $P$.
Since the conjugation by $\mathcal K$ is the identity on $\mathcal K_c/\mathcal K_{c+1}$, the bundle $\mathcal V_P$ depends only on the image of $P$ in $\cB_w$.
The obstruction to lifting $P$ to a torsor for $\mathcal G_w/\mathcal K_{c+1}$ lies in $H^2(E_{\RP}\times S,\mathcal V_P)=0$.
So the lifts form a torsor for the stack of $\mathcal V_P$-torsors.
If $V_0\to V_1$ represents $R\Gamma(E_{\RP}\times S,\mathcal V_P)$ locally on $S$, then the stack of $\mathcal V_P$-torsors is $[V_1/V_0]$.
This also describes the real points, because torsors for vector bundles over an affine scheme are trivial.
The local descriptions glue.
Indeed, the formation of $R\Gamma(E_{\RP}\times S,\mathcal V_P)$ commutes with base change, and two representatives differ by acyclic complexes, whose orientations cancel.
Another choice of the lift translates $[V_1/V_0]$, which does not change the orientations.
Hence $\Fl_w\to\cB_w$ is a finite composition of maps to which \cref{prop:vector-stacks} applies.

\emph{The orbits of entries.}
After the pull-back to $E$, the bundle $\mathcal V_P$ is the sum of the line bundles $\cL_i\otimes\cL_k^{-1}$ over the entries with $\ell(i,k)=c$.
Its real form is the fixed part of the involution $\phi\mapsto-\phi^*$, which maps the summand of $(i,k)$ to that of $(w(k),w(i))$.
We consider the orbits of this involution on the entries.
An orbit with two elements contributes the complex $R\Gamma(E,\cL_i\otimes\cL_k^{-1})$, regarded as a complex of real vector spaces.
An orbit with one element has $k=w(i)$, so it belongs to a pair $i<k$ of $w$.
Conversely, every pair $i<j$ of $w$ gives the entry $(i,j)$ of $\mathcal K$, and its orbit has one element.
It contributes $R\Gamma_{\RP}(\cL_i\otimes\cL_j^{-1})$.

All line bundles $\cL_i\otimes\cL_k^{-1}$ have degree zero, so all these complexes have the Euler characteristic zero.
Hence there is no shift in \cref{prop:vector-stacks}.
For an orbit with two elements, $V_0$ and $V_1$ are complex vector bundles, and $d$ is complex linear.
So their complex orientations trivialize the orientation system, and this trivialization agrees with the one by $d$ where $d$ is an isomorphism.
The remaining orientation systems are the $\ori_{ij}$.
This proves \ref{it:stratum-integral}.

If the line bundles $\cL_1,\dots,\cL_n$ are different, then all the complexes are acyclic.
So every step is an isomorphism, and \ref{it:stratum-regular} follows from the last statement of \cref{prop:vector-stacks}.
\end{proof}

\begin{lemma}\label{lem:orientation}
With the notation of \cref{subsec:strata}, let $w\in S_n$ be an involution with a pair $i<j$, and let $\zeta$ be the holonomy of $\cL_i$ along $b$, as a function on $\cB_w$.
The complex $R\Gamma_{\RP}(\cL_i\otimes\cL_j^{-1})$ is acyclic if and only if $\zeta\ne\pm1$.
The local system $\ori_{ij}$ is trivial.
It has a global trivialization that, on the locus $\zeta\ne\pm1$, is the canonical trivialization times the sign of the imaginary part of $\zeta$.
\end{lemma}

\begin{proof}
The local system is pulled back from the factor $\Pic^0(E)$ of the pair.
Let $\cL=\cL_i$ have the holonomies $(\theta,\zeta)$.
By \eqref{eq:sigma-holonomy}, the line bundle $\cL\otimes(\cL^\sigma)^{-1}$ has the holonomies $(1,\zeta^2)$.
So it is trivial if and only if $\zeta=\pm1$, and otherwise its cohomology is zero.

We fix $\theta$ and let $\zeta$ cross $1$ or $-1$ with nonzero speed.
At the crossing, $H^0$ and $H^1$ of the trivial line bundle are complex lines, and their real forms are real lines.
The derivative of the family $\cL\otimes(\cL^\sigma)^{-1}$ is a nonzero class in $H^1(E,\cO)$, because $\zeta^2$ has a nonzero derivative.
The derivative of the complex induces the cup product with this class from $H^0$ to $H^1$, which is an isomorphism of complex lines.
The complexes and their real forms are defined for the whole family, so that this map commutes with the real structures.
Hence it restricts to an isomorphism between the real forms.
By \cref{lem:crossing}, the canonical trivializations on the two sides of the crossing differ by $-1$.

A loop in the direction of $\zeta$ crosses $1$ and $-1$ once each, so the monodromy along this loop is $(-1)^2=1$.
A loop in the direction of $\theta$ with a constant $\zeta\ne\pm1$ meets no crossing.
Since $B\C^\times$ is simply connected, $\ori_{ij}$ is trivial.
The locus $\zeta\ne\pm1$ has two components, which are distinguished by the sign of the imaginary part of $\zeta$.
A global trivialization agrees with the canonical one on one component and with its negative on the other.
We choose the sign of the global trivialization as stated.
\end{proof}

\subsubsection*{The contribution of a stratum}
Let $T_w\subset\Spec\sfA$ be the closed subscheme given by $\beta_i^2=1$ if $w(i)=i$, and by $\alpha_i=\alpha_j$, $\beta_i\beta_j=1$ if $w(i)=j\ne i$.
Let $\cX_w=\cX/(x_i-x_{w(i)})_i$.
We write $\cX_w^\vee$ for the graded dual, on which $\cX$ acts by the transpose of the multiplication.

\begin{proposition}\label{prop:strata}
With the notation of \cref{subsec:universal,subsec:strata}, let $r,s$ be coprime integers with $rs\ne0$, and let $w\in S_n$ be an involution with $f$ fixed points.
The space $\sfQ_w=H^\bullet R\Gamma_c(\Fl_w,\gr^*\cM_{\sfA})$ is isomorphic to $\cO(T_w)\otimes(\C^2)^{\otimes f}\otimes\cX_w^\vee$ as a module over $\sfA\otimes\cX$.
It is in even degrees at most zero, and it is free of finite rank over $\sfB$ in every degree.
The scheme $T_w$ is finite and \'etale over $\Spec\sfB$.
The space $\sfQ$ has a finite filtration by $\sfA\otimes\cX$-submodules, indexed by a total order of the strata that refines the closure order, with the associated graded module $\bigoplus_w\sfQ_w$.
Its steps are the images of $H^\bullet R\Gamma_c(\Fl_{\le m},\gr^*\cM_{\sfA})$ for the open unions $\Fl_{\le m}$ of strata.
\end{proposition}

\begin{proof}
The idea is to compute each stratum by the homology of a manifold with local coefficients, and to use that all degrees are even.

\emph{Reduction to homology.}
By \cref{lem:real-line-bundles} and the description of $\Pic^0(E)$ in \cref{subsec:real-line-bundles}, we have $\cB_w=[Y/K]$ with
\[
Y=\bigl(U(1)\times\{\pm1\}\bigr)^f\times(U(1)^2)^l,\qquad K=U(1)^f\times(\C^\times)^l,
\]
where the action of $K$ is trivial.
The coordinates on $Y$ are $(\eta_i,\zeta_i)$ for a fixed point $i$ and the holonomies $(\theta,\zeta)$ of $\cL_i$ for a pair $i<j$.
Both $Y$ and $K$ have dimension $f+2l=n$.
Since $Y$ and $K$ are orientable, and the $\ori_{ij}$ are trivial, \cref{lem:compact-supports,lem:stratum,lem:orientation} give
\begin{equation}\label{eq:stratum-homology}
\sfQ_w\simeq H_\bullet(Y;g_w^*\cM_{\sfA})\otimes H_\bullet(BK;\C),
\end{equation}
without a shift, where homology of degree $j$ is in degree $-j$.
This isomorphism is natural in the coefficients, so it is linear over $\sfA$.

\emph{The homology of $Y$.}
We compute the monodromy of $g_w^*\cM_{\sfA}$ with the description of the loops in \cref{subsec:universal}.
For a fixed point $i$, the loop in $\eta_i$ maps to twice the loop in $\theta_i=\eta_i^2$.
It acts by the multiplication by $\beta_i^{2}$ or its inverse.
For a pair $i<j$, the line bundles $\cL_i$ and $\cL_j$ have the holonomies $(\theta,\zeta)$ and $(\theta,\zeta^{-1})$.
So the loop in $\theta$ acts by $\beta_i\beta_j$ or its inverse, and the loop in $\zeta$ acts by $\alpha_i\alpha_j^{-1}$ or its inverse.
On every component of $Y$, the homology is the Koszul homology of $\sfA$ for the elements $\beta_i^2-1$ of the fixed points and $\beta_i\beta_j-1$, $\alpha_i\alpha_j^{-1}-1$ of the pairs, up to units.
The variables of different fixed points and pairs are disjoint, and $\beta_i\beta_j-1$ generates a prime ideal that does not contain $\alpha_i\alpha_j^{-1}-1$.
Hence these elements form a regular sequence, and the homology is the quotient $\cO(T_w)$ in degree zero.
The signs $\zeta_i$ of the fixed points give $2^f$ components.
This gives the factor $(\C^2)^{\otimes f}$.

\emph{The Chern classes.}
The class $x_i$ is the first Chern class of the line bundle with the fiber $(\cL_i)_y$.
On $[Y/K]$, it is pulled back from $BK$, because the bundle $(\cL_i)_y$ on $Y$ is trivialized by a rigidification of $\cL_i$ at $y$.
For a fixed point, it is the generator of $H^2(BU(1))$ for the $i$-th factor.
For a pair, we have $(\cL^\sigma)_y=(\overline{\cL_{\tau y}})^\vee$.
Conjugation and duality both change the sign of the first Chern class, and the classes for $y$ and $\tau y$ agree because $E$ is connected.
Hence $x_i=x_j$, and this is the generator of $H^2(B\C^\times)$ for the pair.
So $H^\bullet(BK;\C)=\cX_w$, and $H_\bullet(BK;\C)=\cX_w^\vee$.
By the projection formula, the isomorphisms of \cref{lem:stratum} commute with cup products with classes of $\cB_w$.
Hence the description of $\sfQ_w$ is linear over $\sfA\otimes\cX$.

\emph{Finiteness.}
All degrees are even, and $\cX_w^\vee$ has finite dimension in every degree.
The ring $\cO(T_w)$ is a tensor product over the fixed points and the pairs.
For a fixed point, it is $\C[\alpha_i^{\pm1}]$ for each of the values $\beta_i=\pm1$, and $\mu_i=\beta_i^s\alpha_i^r$.
For each value, this is a free module of rank $\lvert r\rvert$ over $\C[\mu_i^{\pm1}]$, so that both together have the rank $2\lvert r\rvert$.
For a pair, it is $\C[\alpha_i^{\pm1},\beta_i^{\pm1}]$ with $\mu_i=\alpha_i^r\beta_i^s$ and $\mu_j=\alpha_i^r\beta_i^{-s}$.
These two monomials generate a sublattice of index $2\lvert rs\rvert$ in $\Z^2$, so the ring is a free module of this rank over $\C[\mu_i^{\pm1},\mu_j^{\pm1}]$.
In both cases, the map of spectra is, up to signs, an isogeny of tori on every component.
It is \'etale, because the characteristic is zero.

\emph{The filtration.}
Let $\sfQ_{\le m}=H^\bullet R\Gamma_c(\Fl_{\le m},\gr^*\cM_{\sfA})$.
The stratum of $w_m$ is closed in $\Fl_{\le m}$, and its complement is $\Fl_{\le m-1}$.
Since all $\sfQ_w$ are in even degrees, induction on $m$ shows that $\sfQ_{\le m}$ is in even degrees and that the sequences
\[
0\to\sfQ_{\le m-1}\to\sfQ_{\le m}\to\sfQ_{w_m}\to0
\]
are exact.
All maps are linear over $\sfA\otimes\cX$, because $\sfA$ acts on the coefficients, and extension by zero and restriction commute with cup products.
By \eqref{eq:flags-integral}, the last $\sfQ_{\le m}$ is $\sfQ$.
\end{proof}

All the sequences in the proof of \cref{prop:strata} split over $\sfB$, because the quotients are free.
So $\sfQ$ is free of finite rank over $\sfB$ in every degree and zero in positive degrees, which is \cref{lem:specialization}\ref{it:special-free}.

\subsection{The action of the symmetric group}\label{subsec:symmetric-group}

We determine the action of $S_n$ on the subquotients $\sfQ_w$.
The group $S_n$ acts on flags only if the line bundles $\cL_i$ are different.
We show that the flags with such line bundles suffice to determine the action on $\sfQ$, and we then compute the signs.

Let $\Fl_n^{\mathrm{reg}}(N)\subset\Fl_n(N)$ be the open substack where the $\cL_i$ are different, and let $\Fl_w^{\mathrm{reg}}$ be its intersection with $\Fl_w$.
On $\Fl_w^{\mathrm{reg}}$, the bundle $\cE$ is the direct sum of the $\cL_i$, and $w$ is the only permutation with $\cL_{w(i)}\simeq\cL_i^\sigma$ for all $i$.
For each $w$, these conditions are closed in $\Fl_n^{\mathrm{reg}}(N)$.
So $\Fl_n^{\mathrm{reg}}(N)$ is the disjoint union of the finitely many open and closed substacks $\Fl_w^{\mathrm{reg}}$.
In particular, $\Fl_w^{\mathrm{reg}}$ is open in $\Fl_n(N)$ and in $\Fl_w$.
Put
\[
\sfQ_w^{\mathrm{reg}}=H^\bullet R\Gamma_c(\Fl_w^{\mathrm{reg}},\gr^*\cM_{\sfA}).
\]

The group $S_n$ acts on $\Fl_n^{\mathrm{reg}}(N)$ over $\cB_n(N)$ by permutations of the summands $\cL_i$.
An element $v\in S_n$ maps a flag with the subquotients $\cL_i$ to the flag with the subquotients $\cL'_{v(i)}=\cL_i$.
If the first flag has the relative position $w$, then $\cL'_{v(w(i))}=\cL_{w(i)}\simeq(\cL'_{v(i)})^\sigma$.
Hence $v$ maps $\Fl_w^{\mathrm{reg}}$ to $\Fl_{vwv^{-1}}^{\mathrm{reg}}$.
Together with the lift of $v$ to $\cM_{\sfA}$, this defines an isomorphism $\sfQ_w^{\mathrm{reg}}\to\sfQ_{vwv^{-1}}^{\mathrm{reg}}$.
We call the resulting action of $S_n$ on $\bigoplus_w\sfQ_w^{\mathrm{reg}}$ the \emph{geometric action}.

\begin{lemma}\label{lem:regular-part}
With the notation of \cref{subsec:symmetric-group}, the following statements hold for the extension by zero from the substacks $\Fl_w^{\mathrm{reg}}$.
\begin{enumerate}
\item\label{it:regular-surjective} The maps $\sfQ_w^{\mathrm{reg}}\to\sfQ_w$ for every involution $w\in S_n$ and $\bigoplus_w\sfQ_w^{\mathrm{reg}}\to\sfQ$ are surjective.
\item\label{it:regular-equivariant} The map $\bigoplus_w\sfQ_w^{\mathrm{reg}}\to\sfQ$ is equivariant for $S_n$, where $v\in S_n$ acts on the left side by the geometric action.
\item\label{it:regular-chern} Every $v\in S_n$ satisfies $v\,x_i\,v^{-1}=x_{v(i)}$ on $\sfQ$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:regular-surjective} By \cref{lem:stratum}\ref{it:stratum-regular}, $\Fl_w^{\mathrm{reg}}$ is an open part $[Y^{\mathrm{reg}}/K]$ of $\cB_w=[Y/K]$, with the notation of the proof of \cref{prop:strata}.
The condition $\cL_i\simeq\cL_k$ with $i\ne k$ defines a proper closed real analytic subset in every component of $Y$.
If $i,k$ is a pair, then it is the subset $\zeta=\pm1$. Otherwise, the holonomies of $\cL_i$ and $\cL_k$ along $a^2$ are functions on different factors of $Y$.
So every component $Y_c$ of $Y$ contains a small open ball $Y_0\subset Y^{\mathrm{reg}}$.
On $Y_0$, all orientation systems and their trivializations are constant up to a sign.
By \cref{lem:compact-supports}, the extension by zero from $[Y_0/K]$ to $[Y_c/K]$ is the map
\[
H_\bullet(Y_0;g_w^*\cM_{\sfA})\otimes H_\bullet(BK;\C)\to H_\bullet(Y_c;g_w^*\cM_{\sfA})\otimes H_\bullet(BK;\C).
\]
The homology of $Y_0$ is the fiber of the local system in degree zero.
The homology of $Y_c$ is in degree zero by the proof of \cref{prop:strata}, so it is the space of coinvariants of this fiber.
Hence the map is surjective, and so is $\sfQ_w^{\mathrm{reg}}\to\sfQ_w$.

Since $\Fl_{w_m}^{\mathrm{reg}}$ is open in $\Fl_{\le m}$, the image of $\sfQ_{w_m}^{\mathrm{reg}}$ in $\sfQ$ lies in $\sfQ_{\le m}$, and it maps onto $\sfQ_{w_m}$.
By induction on $m$, the images of the first $m$ of these spaces generate $\sfQ_{\le m}$.
This proves the second surjectivity.

\ref{it:regular-equivariant} Let $j_{\mathrm{reg}}$ be the inclusion of $\Bun_n^{\mathrm{reg}}$ into $\Bun_n(E)$, and let $G=\Ind(\cM_{\sfA})$.
The isomorphism $R\Gamma_c(\Bun_n(E),k_{N!}\C\otimes G)\simeq\pair{\bS_N}{G}$ of \cref{lem:projection} is natural in $G$, so it is equivariant for $S_n$.
The map $j_{\mathrm{reg}!}j_{\mathrm{reg}}^*G\to G$ is natural as well, and it induces an equivariant map
\[
R\Gamma_c\bigl(\Bun_n(E),k_{N!}\C\otimes j_{\mathrm{reg}!}j_{\mathrm{reg}}^*G\bigr)\to R\Gamma_c\bigl(\Bun_n(E),k_{N!}\C\otimes G\bigr).
\]
By base change as in \eqref{eq:flags-integral}, the left side is $R\Gamma_c(\Fl_n^{\mathrm{reg}}(N),\gr^*\cM_{\sfA})$, and the map is the extension by zero.
By its definition in \cref{subsec:universal}, the action of $S_n$ on $j_{\mathrm{reg}}^*G$ is the action on the flags of a bundle in $\Bun_n^{\mathrm{reg}}$, together with the lifts to $\cM_{\sfA}$.
After the base change to $\cB_n(N)$, this is the geometric action.

\ref{it:regular-chern} Since $v$ moves $\cL_i$ to the place $v(i)$, the geometric action carries the cup product with $x_i$ to that with $x_{v(i)}$.
The cup products commute with the extension by zero.
So the relation on $\sfQ$ follows from \ref{it:regular-surjective} and \ref{it:regular-equivariant}.
\end{proof}

For constant coefficients and a pair, the homology class of the loop in $\zeta$ on $U(1)^2$ does not come from the part $\zeta\ne\pm1$, so that $\sfQ_w^{\mathrm{reg}}\to\sfQ_w$ is not surjective.

For $v\in S_n$, the permutation of the indices by $v$ defines an isomorphism
\[
\Pi_v\colon\cO(T_w)\otimes(\C^2)^{\otimes f}\otimes\cX_w^\vee\to\cO(T_{vwv^{-1}})\otimes(\C^2)^{\otimes f}\otimes\cX_{vwv^{-1}}^\vee.
\]
It is induced by $\alpha_i\mapsto\alpha_{v(i)}$, $\beta_i\mapsto\beta_{v(i)}$ and $x_i\mapsto x_{v(i)}$, and it maps the factor $\C^2$ of a fixed point $i$ to that of $v(i)$.
Here, the basis of $\C^2$ is given by the two signs $\zeta_i$.

\begin{proposition}[Signs]\label{prop:signs}
The geometric action of $S_n$ on $\bigoplus_w\sfQ_w^{\mathrm{reg}}$ descends to an action on $\bigoplus_w\sfQ_w$.
With a suitable choice of the isomorphisms in \cref{prop:strata}, an element $v\in S_n$ maps $\sfQ_w$ to $\sfQ_{vwv^{-1}}$ by $(-1)^{\delta(v,w)}\Pi_v$, where $\delta(v,w)$ is the number of pairs $i<j$ of $w$ with $v(i)>v(j)$.
In particular, the exchange of the two elements of a pair acts with the sign $-1$, and permutations of the fixed points or of the pairs that preserve the order in each pair act without a sign.
If $v$ commutes with $w$, then the sign does not change if the order $i<j$ in the definition of $\delta(v,w)$ is replaced by any other choice of an order in each pair.
\end{proposition}

\begin{proof}
Let $w'=vwv^{-1}$.
The permutation of the line bundles defines an isomorphism $\tilde v\colon\cB_w\to\cB_{w'}$ with $g_{w'}\tilde v=vg_w$.
On the factor of a pair $i<j$ with $v(i)>v(j)$, it is the map $\cL\mapsto\cL^\sigma$, because the factor $\Pic^0(E)$ parametrizes the line bundle with the smaller index.
On the regular parts, $\tilde v$ is the action on flags.
We compare three identifications that enter \eqref{eq:stratum-homology}: the trivializations of the $\ori_{ij}$, the orientations of $Y$ and $K$, and the trivializations of the coefficients.

\emph{The systems $\ori_{ij}$.}
On the regular part, the isomorphism in \cref{lem:stratum}\ref{it:stratum-integral} is induced by the isomorphism $\Fl_w\to\cB_w$ and the canonical trivializations, by \cref{lem:stratum}\ref{it:stratum-regular}.
The action on flags respects both.
The isomorphism \eqref{eq:stratum-homology} uses the global trivializations of \cref{lem:orientation}.
For a pair $i<j$ of $w$, the two trivializations differ by the sign of $\operatorname{Im}\zeta_i$, where $\zeta_i$ is the holonomy of $\cL_i$ along $b$.
If $v(i)<v(j)$, then the sign for the image pair of $w'$ is the same.
If $v(i)>v(j)$, then the sign for the image pair is that of $\operatorname{Im}\zeta_j=-\operatorname{Im}\zeta_i$.
So the action of $v$ on the regular part differs from the map induced by $\tilde v$ and the global trivializations by the constant $(-1)^{\delta(v,w)}$.
The map induced by $\tilde v$ is defined on $\sfQ_w$.
Hence the action of $v$ descends to an isomorphism $\sfQ_w\to\sfQ_{w'}$.
These isomorphisms form an action of $S_n$, because the maps $\sfQ_w^{\mathrm{reg}}\to\sfQ_w$ are surjective.

\emph{The orientations of $Y$ and $K$.}
The isomorphism of \cref{lem:compact-supports} is natural for isomorphisms of pairs $(Y,K)$.
Such an isomorphism acts on homology, and in addition by the sign of its effect on the chosen orientations of $Y$ and of the Lie algebra of $K$.
We orient the circles in $Y$ and $K$ for the fixed points, the tori $U(1)^2$ for the pairs by the coordinates $(\arg\theta,\arg\zeta)$, and the groups $\C^\times$ by $(\log\lvert z\rvert,\arg z)$.
We compute the two signs for three types of permutations, which are sufficient, since $\tilde v$ is a composition of them.
\begin{itemize}
\item A transposition of two fixed points exchanges two circles in $Y$ and two circles in $K$. Each exchange reverses the product orientation, so the two signs are $-1$ and $-1$.
\item A transposition of two pairs exchanges two factors of dimension two in $Y$ and in $K$. Both signs are $+1$.
\item The reversal of the order in a pair is the map $\cL\mapsto\cL^\sigma$. On $U(1)^2$, it is $(\theta,\zeta)\mapsto(\theta,\zeta^{-1})$ by \eqref{eq:sigma-holonomy}, whose differential has the determinant $-1$. An automorphism $z$ of $\cL$ corresponds to the automorphism $\bar z^{-1}$ of $\cL^\sigma$. The map $z\mapsto\bar z^{-1}$ fixes $\arg z$ and changes the sign of $\log\lvert z\rvert$, so its differential also has the determinant $-1$.
\end{itemize}
In all cases, the product of the two signs is $1$.
The map $z\mapsto\bar z^{-1}$ is the identity on $U(1)$, so it acts as the identity on $H_\bullet(B\C^\times;\C)=H_\bullet(BU(1);\C)$.
Hence the only sign is $(-1)^{\delta(v,w)}$, which comes from the systems $\ori_{ij}$.

\emph{The coefficients.}
The homology of a component of $Y$ is the space of coinvariants of the fiber of $g_w^*\cM_{\sfA}$ at a base point.
For a fixed point $i$, we choose the base point $\eta_i=1$ and $\zeta_i=\pm1$, and for a pair, we choose $\cL=\cO$.
The fiber of $\cM_{\sfA}$ at the tuple of trivial line bundles is $\sfA$.
For the entries with $\zeta_i=-1$, we transport the fiber along one fixed path in $\Pic^0(E)$ from the trivial line bundle to the line bundle with the holonomies $(1,-1)$, the same path for all $i$.
Since $\cO^\sigma=\cO$, the map $\tilde v$ permutes the base points and the paths.
So on the coinvariants, $\tilde v$ acts by the permutation of the indices in $\sfA$ and of the signs $\zeta_i$.
On the classes of $BK$, it permutes the $x_i$.
Hence $\tilde v$ induces $\Pi_v$, and $v$ acts by $(-1)^{\delta(v,w)}\Pi_v$.

\emph{The choice of the orders.}
Suppose that $v$ commutes with $w$, so that it permutes the pairs of $w$.
If we reverse the order in one pair, then $v$ changes from preserving to reversing the order, or conversely, at this pair and at its preimage under $v$.
If the two pairs are equal, then nothing changes.
So the parity of the number of reversed pairs stays the same.
\end{proof}

\begin{example}\label{ex:quaternion-strata}
Let $M=M_{1,2}=S^3/Q_8$ and $n=2$.
We compute the contributions of the two strata to $\Vaut_2(M)$ in degree zero.
Here, $\mu_i=\alpha_i\beta_i^2$, and by \cref{lem:specialization}, we have to set $\mu_i=1$ and to take the invariants of $S_2$.

On the stratum of $w=1$, the bundle $\cE$ is an orthogonal sum of two line bundles with hermitian forms.
On $T_1$, we have $\beta_i=\pm1$, and hence $\alpha_i=1$.
So there are two points for every $i$, and with the factor $\C^2$ in \cref{prop:strata}, every $i$ contributes a space of dimension four, which is $\Vaut_1(M)$ in degree zero.
The invariants of $S_2$ in the tensor square of this space have the dimension $10$.

On the stratum of $w=(1\,2)$, the bundle $\cE$ is an extension of $\cL_1^\sigma$ by an isotropic line bundle $\cL_1$.
On $T_w$, we have $\alpha_1=\alpha_2$ and $\beta_1\beta_2=1$.
With $\mu_1=\mu_2=1$, this gives $\beta_1^4=1$ and $\alpha_1=\beta_1^2$.
So the contribution before taking invariants is the space of functions $f$ of $\beta_1\in\{\pm1,\pm\sqrt{-1}\}$.
These four points are the characters $\chi$ of the cyclic subgroup of order four of $Q_8$ that is generated by $b$, with $\beta_1=\chi(b)$.
By \cref{prop:signs}, the exchange maps $f(\beta_1)$ to $-f(\beta_1^{-1})$.
So an invariant function vanishes at $\pm1$ and has opposite values at $\pm\sqrt{-1}$, and the invariants have the dimension one.

The characters with $\chi(b)=\pm\sqrt{-1}$ are conjugate in $Q_8$, and they induce the irreducible representation $U$ of dimension two.
The characters with $\chi(b)=\pm1$ extend to $Q_8$, and the sign in the action of the exchange removes them.
Without this sign, the stratum would contribute three dimensions in place of one.
\end{example}
\section{Knots in the interior}\label{sec:interior}

In this section, we construct the operators $D_{\gamma,k}$ on $\bS_N$ for all $\gamma\in\pi_1(N)$.
For $\gamma\in\pi_1(E)$, the operators are those of \cref{def:operators}.
The subgroup $\pi_1(E)$ has index two in $\pi_1(N)$.
A loop outside $\pi_1(E)$ corresponds to a path in $E$ from a point $y$ to $\tau y$.
The hermitian form provides the required isomorphism $\Hk_y\bS_N\simeq\Hk_{\tau y}\bS_N$.

Throughout this section, maps of sheaves are maps in the homotopy category.
In particular, $\pi_1(N)$ acts on objects of the homotopy category, and we make no statement on higher coherence.
For sheaves $F$ and $G$, a \emph{map of degree $d$} from $F$ to $G$ is a map $F\to G[d]$.

We first exchange $y$ and $\tau y$ on the stack of modifications, and then pass to the projection $\bS_N=\PN(k_{N!}\C)$.
We write a point of the stack of modifications as $\cE'\subset\cE$, where $\cE/\cE'$ has length one.
Up to a shift, $\Hk_yF$ is the push-forward along $(\cE'\subset\cE)\mapsto\cE'$, over the modifications at $y$, of the pull-back of $F$ along $(\cE'\subset\cE)\mapsto\cE$.

\subsection{The geometric exchange}\label{subsec:exchange}
Let $(\cE,h)$ be a point of $\cB_n(N)$ and $\cE'\subset\cE$ a modification at $y$.
The isomorphism $h\colon\cE\simeq\tau^*\overline{\cE}^{\vee}$ is a pairing.
For a section $e$ of $\cE$ near $y$ and a section $f$ of $\cE$ near $\tau y$, it gives a holomorphic function $(e,f)_h$ near $y$, which is linear in $e$ and antilinear in $f$.
Let $(\cE')^{\perp}$ be the sheaf of the meromorphic sections $f$ of $\cE$ near $\tau y$ such that $(e,f)_h$ is holomorphic for all sections $e$ of $\cE'$ near $y$.
We define a bundle $\cE_1$ that agrees with $\cE'$ outside $\tau y$ and with $(\cE')^{\perp}$ near $\tau y$.
The three bundles agree outside $y$ and $\tau y$, and near these points they are as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
 & $\cE$ & $\cE'$ & $\cE_1$\\
\midrule
near $y$ & $\cE$ & $\cE'$ & $\cE'$\\
near $\tau y$ & $\cE$ & $\cE$ & $(\cE')^{\perp}$\\
\bottomrule
\end{tabular}
\end{center}
Since $h$ is an isomorphism, $\cE$ is its own orthogonal near $\tau y$.
Hence $\cE'\subset\cE_1$ is a modification at $\tau y$.
By construction, $\cE_1$ near $\tau y$ is the orthogonal of $\cE_1$ near $y$, and conversely.
So $h$ induces a hermitian isomorphism for $\cE_1$, which we also denote by $h$.
The same rule at the point $\tau y$ replaces $\cE_1$ near $y$ by the orthogonal of $\cE'$ near $\tau y$.
This orthogonal is $\cE$, so the rule returns $(\cE,h)$.
We obtain an isomorphism of stacks
\begin{equation}\label{eq:exchange}
\{(\cE,h,\cE')\text{ with }\cE'\subset\cE\text{ at }y\}\simeq\{(\cE_1,h,\cE')\text{ with }\cE'\subset\cE_1\text{ at }\tau y\}
\end{equation}
over the stack $\Bun_n(E)$ of the bundles $\cE'$.
It is defined for all $y\in E$ at once, and its composite with the isomorphism for $\tau y$ is the identity.

\begin{lemma}\label{lem:exchange-chern}
The isomorphism \eqref{eq:exchange} identifies the first Chern classes of the line bundles with the fibers $\cE/\cE'$ and $\cE_1/\cE'$.
\end{lemma}

\begin{proof}
For $e$ in $\cE$ near $y$ and $f$ in $\cE_1$ near $\tau y$, the function $(e,f)_h$ has at most a simple pole at $y$.
Its principal part depends only on the classes of $e$ in $\cE/\cE'$ and of $f$ in $\cE_1/\cE'$.
Indeed, $(e,f)_h$ is holomorphic for $e\in\cE'$ by the definition of $\cE_1$, and for $f\in\cE$ because $h$ is defined on $\cE$.
The resulting pairing of the two lines is not zero, since $\cE_1\ne\cE'$ near $\tau y$.
The space of principal parts of simple poles at $y$ is the tangent line $T_yE$.
So $\cE_1/\cE'$ is the conjugate dual of $\cE/\cE'$, up to the tensor product with a line that depends only on $y$.
The tangent bundle of $E$ is trivial, so this line does not change the Chern class.
Conjugation and duality both change the sign of the first Chern class, and their composite preserves it.
\end{proof}

\subsection{Hecke functors and the projection}\label{subsec:projection-families}
\Cref{lem:projection-families} carries maps from $k_{N!}\C$ over to $\bS_N$, also for families of points.
By an open disk in $E$, we mean an open subset that is homeomorphic to a disk.
Let $B$ be a point of $E$ or an open disk in $E$, or a product $B_1\times B_2\subset E^2$ of two such sets, which may intersect.
For a sheaf $K$ on $\Bun_n(E)$, let $\Hk_BK$ be the sheaf on $\Bun_n(E)\times B$ with the restriction $\Hk_zK$ to $z\in B$, and with the restriction $\Hk_{z_1}\Hk_{z_2}K$ to $(z_1,z_2)\in B$ in the case of a product.
It is given by the stack of modifications $\cE'\subset\cE$ at a point of $B$, or of chains $\cE''\subset\cE'\subset\cE$ with $\cE/\cE'$ at $z_2$ and $\cE'/\cE''$ at $z_1$.

\begin{lemma}\label{lem:projection-families}
With the notation of \cref{subsec:exchange}, let $K$ be a sheaf on $\Bun_n(E)$.
Let $B$ be a point of $E$, an open disk in $E$, or a product of two such sets.
Then $\Hk_B(\PN K)$ is isomorphic to $F\boxtimes\C_B$ for an $F\in\Shv_{\cN}(\Bun_n(E))$.
For every $F_0\in\Shv_{\cN}(\Bun_n(E))$ and every $d\in\Z$, the composition with $\Hk_BK\to\Hk_B(\PN K)$ is a bijection
\[
\Hom\bigl(\Hk_B(\PN K),F_0\boxtimes\C_B[d]\bigr)\longrightarrow\Hom\bigl(\Hk_BK,F_0\boxtimes\C_B[d]\bigr).
\]
\end{lemma}

\begin{proof}
The idea is to pass to the right adjoint of the Hecke functor, which also preserves nilpotent sheaves.

Let $B$ be a point or a disk.
For a nilpotent $F$, the sheaf $\Hk_BF$ has singular support in the product of the nilpotent cone and the zero section of $B$, by \ref{in:hecke}.
Since $B$ is contractible, it is of the form $F_1\boxtimes\C_B$ with $F_1$ nilpotent.
The same holds for the Hecke functor of the dual representation.
For $B=B_1\times B_2$, we apply this statement first to the second point and then to the first point, where the factor $\C_{B_2}$ is not changed.
This proves the first claim.

Let $g$ and $g'$ be the maps from the stack of modifications or chains to $\Bun_n(E)\times B$ that remember the largest and the smallest bundle, and the points.
Both are iterated bundles of projective spaces, so they are smooth and proper.
Consider the functor $\Phi=g'_!g^*$ on the sheaves on $\Bun_n(E)\times B$.
Up to a shift, $\Hk_BK=\Phi(K\boxtimes\C_B)$.
The right adjoint of $\Phi$ is $g_*g'^{!}$.
It agrees with $g_!g'^*$ up to a shift, because $g$ is proper and $g'$ is smooth with complex fibers.
Up to a shift, $g_!g'^*(F_0\boxtimes\C_B)$ is the family of the Hecke functors of the dual representation, applied to $F_0$.
By the first part of the proof, it is isomorphic to $F_1\boxtimes\C_B$ for a nilpotent $F_1$, up to a shift.
Hence there is an integer $d'$ that does not depend on $K$ such that
\[
\Hom\bigl(\Hk_BK,F_0\boxtimes\C_B[d]\bigr)\simeq\Hom\bigl(K\boxtimes\C_B,F_1\boxtimes\C_B[d']\bigr)\simeq\Hom(K,F_1[d']).
\]
The second isomorphism holds because $B$ is contractible.
Both isomorphisms are natural in $K$.
The map $K\to\PN K$ induces a bijection on the last space by the definition of $\PN$.
\end{proof}

For two points $y,z$ of an open disk $B$ and a nilpotent sheaf $F$, \cref{lem:projection-families} gives the \emph{transport} $\Hk_yF\simeq\Hk_zF$.
It is natural in $F$.
Transport along paths is the composite of transports in disks, and it depends only on the homotopy class of the path.
Since $B$ is contractible, every map $F\boxtimes\C_B\to F_0\boxtimes\C_B[d]$ is the external product of a map $F\to F_0[d]$ with the identity of $\C_B$.
So its restrictions to the points of $B$ commute with the transport.

\begin{proposition}\label{prop:exchange}
For every $y\in E$, there is an isomorphism $\alpha_y\colon\Hk_y\bS_N\simeq\Hk_{\tau y}\bS_N$, compatible with the transport in $y$ and with $t$, such that $\alpha_{\tau y}\alpha_y=1$.
Hence $\pi_1(N)$ acts on $\Hk_y\bS_N$, and the action of $\pi_1(E)$ is the monodromy.
The action of $\pi_1(N)$ commutes with $t$.
\end{proposition}

\begin{proof}
Let $K=k_{N!}\C$.
The kernel of $\Hk_y$ is the constant sheaf on the stack of modifications at $y$, with a shift that does not depend on $y$.
By base change, $\Hk_yK$ is therefore the push-forward with compact supports of the shifted constant sheaf on the left side of \eqref{eq:exchange}.
In the same way, $\Hk_{\tau y}K$ is given by the right side.
So \eqref{eq:exchange} induces an isomorphism $\alpha_y^K\colon\Hk_yK\simeq\Hk_{\tau y}K$ with $\alpha^K_{\tau y}\alpha^K_y=1$.

Let $B$ be a point or an open disk in $E$.
The isomorphisms $\alpha^K_y$ for $y\in B$ come from an isomorphism $\alpha_B^K$ from $\Hk_BK$ to the pull-back of $\Hk_{\tau B}K$ under $\mathrm{id}\times\tau$.
By \cref{lem:projection-families}, there is a unique map $\alpha_B$ from $\Hk_B\bS_N$ to the pull-back of $\Hk_{\tau B}\bS_N$ that is compatible with $\alpha_B^K$.
The composite $\alpha_{\tau B}\alpha_B$ is compatible with the identity of $\Hk_BK$, so it is the identity by uniqueness.
Also by uniqueness, the restriction of $\alpha_B$ to a point $y\in B$ is the map $\alpha_y$ for the point.
Hence the maps $\alpha_y$ commute with the transport in disks, and therefore with the transport along all paths.

The class $t$ is defined on the stack of modifications over $B$, so it gives a natural transformation $\Hk_B\to\Hk_B[2]$.
It commutes with the transport, and with the map $\Hk_BK\to\Hk_B\bS_N$ by naturality.
By \cref{lem:exchange-chern}, $\alpha_y^Kt=t\alpha_y^K$.
So $\alpha_yt$ and $t\alpha_y$ have the same composite with $\Hk_yK\to\Hk_y\bS_N$, and they agree by \cref{lem:projection-families}.

It remains to define the action of $\pi_1(N)$.
The piece $N$ is homotopy equivalent to the Klein bottle $E/\tau$.
So an element $\gamma$ of $\pi_1(N)$, with the image of $y$ as the base point, is the homotopy class of a path in $E$ from $y$ to $y$ or to $\tau y$.
In the first case, $\gamma$ acts by the transport along the path, and in the second case by the transport followed by $\alpha_{\tau y}$.
The transport commutes with the exchange, and $\alpha_y\alpha_{\tau y}=1$.
Hence the action of a concatenation of paths is the composite of their actions.
We take the direction of the loops as in \cref{prop:central-action}, and we write products in $\pi_1(N)$ in the order for which the action is a homomorphism.
The action commutes with $t$, because the transport and the exchange do.
\end{proof}

By \cref{prop:exchange}, the algebra $\C[\pi_1(N)][t]$ acts on $\Hk_y\bS_N$, where $\gamma t^k$ has the degree $2k$.

\begin{definition}\label{def:interior-operators}
For $\gamma\in\pi_1(N)$ and $k\ge0$, let $D_{\gamma,k}=\tr_{\Hk}(\gamma t^k)\colon\bS_N\to\bS_N[2k]$.
\end{definition}

For $\gamma\in\pi_1(E)$, this agrees with \cref{def:operators}, since $\gamma$ acts by the monodromy.
The operators do not depend on the base point.
Indeed, the transport along a path from $y$ to $z$ identifies the actions of the representations of $\GL_n$ at the two points by \ref{in:hecke}.
So it commutes with $\coev$ and $\ev$.
It also commutes with $t$ and with the exchange.
The operators act on $\Vaut_n(M_{r,s})=H^\bullet\pair{\bS_N}{\bS_H}$ and on $\sfQ=H^\bullet\pair{\bS_N}{\Ind(\cM_{\sfA})}$ through the first argument.
\section{The product}\label{sec:product}

In this section, we define a product on the sum of the spaces $\Vaut_n(M)$ over all $n$.
Let $M=X\cup_EH$ be a lens space or a prism manifold, as in \cref{subsec:universal}.
We put
\[
\Vaut_\bullet(M)=\bigoplus_{n\ge0}\Vaut_n(M),\qquad\Vaut_0(M)=\C .
\]
The product is given by extensions of bundles.
It can be computed by the concatenation of flags: from two bundles with a hermitian form and a flag, we obtain their orthogonal sum with a flag that runs first through the first bundle.
This operation is an open embedding of stacks, so that the extension by zero defines a map of cohomology.

We write $\sfQ^{(n)}$, $\sfA^{(n)}$, $\sfB^{(n)}$ and $\cX^{(n)}$ for the objects of \cref{subsec:universal} in rank $n$.
We put $\sfQ^{(0)}=\C$, on which all $D_{\gamma,k}$ are zero.
Hence $\sfA^{(n_1)}\otimes\sfA^{(n_2)}=\sfA^{(n_1+n_2)}$, and the same holds for $\sfB$ and $\cX$.

\subsection{Concatenation of flags}\label{subsec:concatenation}
For $X=N$, let $\Fl_n(N)$ be as in \cref{subsec:strata}.
For a solid torus $X$, we put $\Fl_n(X)=\cB_n(X)\times_{\Bun_n(E)}\Fl_n$, and the proof of \cref{prop:solid-pairing} shows that $\Fl_n(X)=\cB_1(X)^n$.
In both cases,
\[
\sfQ^{(n)}=H^\bullet R\Gamma_c\bigl(\Fl_n(X),\gr^*\cM_{\sfA}\bigr).
\]

Let $n=n_1+n_2$.
For two points $(\cE,h,\cE_\bullet)$ and $(\cE',h',\cE'_\bullet)$ of $\Fl_{n_1}(N)$ and $\Fl_{n_2}(N)$, the orthogonal sum $\cE\oplus\cE'$ has the flag
\[
\cE_1\subset\dots\subset\cE_{n_1}=\cE\subset\cE\oplus\cE'_1\subset\dots\subset\cE\oplus\cE'.
\]
This defines a map
\[
j_{n_1,n_2}\colon\Fl_{n_1}(N)\times\Fl_{n_2}(N)\to\Fl_n(N).
\]
For a solid torus, let $j_{n_1,n_2}$ be the identity map of $\cB_1(X)^{n_1}\times\cB_1(X)^{n_2}=\cB_1(X)^n$.
For involutions $w_1\in S_{n_1}$ and $w_2\in S_{n_2}$, let $w_1\sqcup w_2\in S_n$ be the involution that acts by $w_1$ on the first $n_1$ indices and by $w_2$ on the others.

\begin{proposition}\label{prop:concatenation}
Let $X$ be a solid torus or $X=N$, and let $n=n_1+n_2$.
\begin{enumerate}
\item\label{it:conc-open} The map $j_{n_1,n_2}$ is an open embedding. For $X=N$, its image is the locus where $h$ is nondegenerate on the step $n_1$ of the flag. This locus is the union of the strata $\Fl_{w_1\sqcup w_2}$, and $j_{n_1,n_2}$ restricts to isomorphisms $\Fl_{w_1}\times\Fl_{w_2}\simeq\Fl_{w_1\sqcup w_2}$.
\item\label{it:conc-injective} The extension by zero is an injective map
\[
j_{n_1,n_2}\colon\sfQ^{(n_1)}\otimes\sfQ^{(n_2)}\to\sfQ^{(n)}.
\]
It is linear over $\sfA^{(n)}\otimes\cX^{(n)}$, and its cokernel is a free $\sfB^{(n)}$-module in every degree.
\item\label{it:conc-associative} We have $j_{n_1+n_2,n_3}\circ(j_{n_1,n_2}\otimes1)=j_{n_1,n_2+n_3}\circ(1\otimes j_{n_2,n_3})$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a solid torus, all statements are clear from \cref{lem:solid-universal}.
Let $X=N$.

\ref{it:conc-open} Consider a family of points $(\mathcal F,h,\mathcal F_\bullet)$ of $\Fl_n(N)$ for which $h$ restricts to an isomorphism $\mathcal F_{n_1}\to\mathcal F_{n_1}^\sigma$.
Then the orthogonal projection of $\mathcal F$ to $\mathcal F_{n_1}$ exists, and $\mathcal F=\mathcal F_{n_1}\oplus\mathcal F_{n_1}^\perp$.
The flag of $\mathcal F_{n_1}$, and the flag of $\mathcal F_{n_1}^\perp\simeq\mathcal F/\mathcal F_{n_1}$ that the other steps induce, define a point of $\Fl_{n_1}(N)\times\Fl_{n_2}(N)$.
This construction is inverse to $j_{n_1,n_2}$, also on automorphisms, because an automorphism of $(\mathcal F,h,\mathcal F_\bullet)$ preserves $\mathcal F_{n_1}$ and $\mathcal F_{n_1}^\perp$.
The determinant of $\mathcal F_{n_1}\to\mathcal F_{n_1}^\sigma$ is a map between line bundles of degree zero.
So it is an isomorphism if it is not zero at one point, and the locus is open.
The map $\mathcal F_{n_1}\to\mathcal F/\mathcal F_{n_1}^\perp$ has the rank $m_{n_1n_1}(w)$ on the stratum $\Fl_w$ (\cref{subsec:strata}).
This rank is $n_1$ if and only if $w$ preserves the set $\{1,\dots,n_1\}$.
The orthogonal flag of a concatenation is the concatenation of the orthogonal flags in the other order.
Hence its relative position is $w_1\sqcup w_2$.

\ref{it:conc-injective} The subquotients of the concatenated flag are those of the two flags.
So $\gr^*\cM_{\sfA}$ restricts to the external tensor product, the classes $x_i$ restrict to those of the two factors, and the source of the map is given by the K\"unneth formula.
If $w_1\sqcup w_2\le w$ in the partial order of \cref{subsec:strata}, then $n_1=m_{n_1n_1}(w_1\sqcup w_2)\le m_{n_1n_1}(w)$, so that $w$ preserves $\{1,\dots,n_1\}$ as well.
Therefore, we can choose the total order of the involutions in \cref{subsec:strata} such that the $w_1\sqcup w_2$ come first.
Then the image of $j_{n_1,n_2}$ is one of the open substacks $\Fl_{\le m}$, and the statement follows from the exact sequences in the proof of \cref{prop:strata}.

\ref{it:conc-associative} Both sides are the extension by zero from the locus where $h$ is nondegenerate on the steps $n_1$ and $n_1+n_2$.
\end{proof}

The flags are necessary in this construction.
The orthogonal sum of bundles without flags is not a proper map.
For example, the decompositions of the trivial bundle of rank two with a constant form of signature $(1,1)$ into a positive and a negative line form an open disk.

\subsection{Permutations}\label{subsec:permutations}
Let $S_{n_1}\times S_{n_2}\subset S_n$ be the subgroup that preserves the first $n_1$ indices.
Let $v_0\in S_n$ be the exchange of the blocks, with $v_0(i)=n_1+i$ for $i\le n_2$ and $v_0(n_2+i)=i$ for $i\le n_1$.

\begin{proposition}\label{prop:block-permutations}
Let $n=n_1+n_2$.
\begin{enumerate}
\item\label{it:block-equivariant} The map $j_{n_1,n_2}$ is equivariant for $S_{n_1}\times S_{n_2}$.
\item\label{it:block-exchange} For $m_1\in\sfQ^{(n_1)}$ and $m_2\in\sfQ^{(n_2)}$, we have $v_0\,j_{n_2,n_1}(m_2\otimes m_1)=j_{n_1,n_2}(m_1\otimes m_2)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a solid torus, $S_n$ permutes the factors of $\sfQ^{(n)}=(\sfQ^{(1)})^{\otimes n}$ by \cref{lem:solid-universal}, and the statements are clear.
Let $X=N$.
The idea is to check both statements on flags whose subquotients are pairwise not isomorphic.

Let $R$ be the preimage of $\Fl_n^{\mathrm{reg}}(N)$ under $j_{n_1,n_2}$.
We claim that the cohomology with compact support of $R$ maps onto $\sfQ^{(n_1)}\otimes\sfQ^{(n_2)}$.
We filter the target by the strata $\Fl_{w_1\sqcup w_2}$.
The intersection of $R$ with such a stratum is $\Fl^{\mathrm{reg}}_{w_1\sqcup w_2}$.
It is open in $R$, and its cohomology maps onto $\sfQ^{(n)}_{w_1\sqcup w_2}$ by \cref{lem:regular-part}\ref{it:regular-surjective}.
So the claim follows by induction on the strata.

On $\Fl_n^{\mathrm{reg}}(N)$, an element of $S_n$ changes the order of the summands $\cL_i$ of a bundle with a hermitian form and permutes the factors of the coefficients.
An element of $S_{n_1}\times S_{n_2}$ preserves $R$ and acts there by the product of the two actions.
The element $v_0$ maps the concatenation of two flags to the concatenation in the other order, for the same orthogonal sum.
By \cref{lem:regular-part}\ref{it:regular-equivariant}, the maps to $\sfQ^{(n_1)}$, $\sfQ^{(n_2)}$ and $\sfQ^{(n)}$ are equivariant.
So both statements hold for the classes that come from $R$.
There are no signs, because $\sfQ^{(n_1)}$ and $\sfQ^{(n_2)}$ are in even degrees, and classes of odd degree on $R$ map to zero.
\end{proof}

\subsection{The algebra}\label{subsec:algebra}
We write $\overline{\sfQ}^{(n)}=\sfQ^{(n)}\otimes_{\sfB^{(n)}}\C$ for the specialization at $\mu_i=1$.
By \cref{lem:specialization}\ref{it:special-iso}, $\Vaut_n(M)=(\overline{\sfQ}^{(n)})^{S_n}$.
Let $e_n=\frac1{n!}\sum_{v\in S_n}v$.

\begin{definition}\label{def:product}
For $m_1\in\Vaut_{n_1}(M)$ and $m_2\in\Vaut_{n_2}(M)$, let $m_1\cdot m_2=e_{n_1+n_2}\,j_{n_1,n_2}(m_1\otimes m_2)$.
\end{definition}

\begin{proposition}\label{prop:algebra}
With this product, $\Vaut_\bullet(M)$ is an associative and commutative graded algebra.
For $m_1\in\overline{\sfQ}^{(n_1)}$ and $m_2\in\overline{\sfQ}^{(n_2)}$, we have $(e_{n_1}m_1)\cdot(e_{n_2}m_2)=e_{n_1+n_2}\,j_{n_1,n_2}(m_1\otimes m_2)$.
\end{proposition}

\begin{proof}
The formula follows from \cref{prop:block-permutations}\ref{it:block-equivariant}, because $e_{n_1+n_2}$ absorbs the averages over the subgroup.
It reduces the associativity to \cref{prop:concatenation}\ref{it:conc-associative}, and the commutativity is \cref{prop:block-permutations}\ref{it:block-exchange}.
\end{proof}

\begin{example}\label{ex:quaternion-product}
We continue \cref{ex:quaternion-strata}, with $M=S^3/Q_8$.
For $n_1=n_2=1$, the concatenation of two flags is the orthogonal sum $\cL_1\oplus\cL_2$ of two line bundles with hermitian forms, with the flag $\cL_1\subset\cL_1\oplus\cL_2$.
So the image of $j_{1,1}$ is the stratum of $w=1$.
In degree zero, the products of two elements of $\Vaut_1(M)$ therefore span the space of dimension $10$ in \cref{ex:quaternion-strata}, which is the symmetric square of $\Vaut_1(M)$.
On the stratum of $w=(1\,2)$, the line bundle $\cL_1$ is isotropic, so that these flags are not concatenations.
Hence the remaining dimension does not come from products, and the algebra needs a new generator for $n=2$.
\end{example}

\subsection{Parabolic induction}\label{subsec:parabolic}
We now show that the product comes from parabolic induction before we pair the sheaves.
We work with semistable bundles of degree zero and write $Y_n=\Bun_n^{ss}(E)$.
Let $P$ be the stack of extensions $0\to\cE'\to\cE\to\cE''\to0$ with $\cE'\in Y_{n_1}$ and $\cE''\in Y_{n_2}$, with the maps $p\colon P\to Y_n$ to $\cE$ and $q\colon P\to Y_{n_1}\times Y_{n_2}$ to $(\cE',\cE'')$.
Parabolic induction is the functor $p_!q^*$.
By the projection formula,
\begin{equation}\label{eq:transpose-induction}
\pair{F}{p_!q^*G}=R\Gamma_c\bigl(Y_{n_1}\times Y_{n_2},q_!p^*F\otimes G\bigr).
\end{equation}
Let $K_n$ be the restriction of $k_{X!}\C$ to $Y_n$.

\begin{proposition}\label{prop:parabolic}
There is a natural map $K_{n_1}\boxtimes K_{n_2}\to q_!p^*K_n$.
Together with \eqref{eq:transpose-induction} and the projection of the induced sheaf to $\bS_H$, it induces the product $\Vaut_{n_1}(M)\otimes\Vaut_{n_2}(M)\to\Vaut_n(M)$.
That is, we pair the map with $\bS_H\boxtimes\bS_H$ for the ranks $n_1$ and $n_2$, apply \eqref{eq:transpose-induction}, and project $p_!q^*(\bS_H\boxtimes\bS_H)$ to $\bS_H$ for the rank $n$. By \cref{lem:projection}, the pairings with $K_n$ and with $\bS_X$ agree.
\end{proposition}

\begin{proof}
By base change, $q_!p^*K_n$ is the push-forward with compact support of the constant sheaf from the stack $W$ of points of $\cB_n(X)$ over $Y_n$ with a subbundle $\cE'$ of rank $n_1$ and degree zero.
Let $X=N$.
As in \cref{prop:concatenation}\ref{it:conc-open}, the part of $W$ where $h$ is nondegenerate on $\cE'$ is open.
It is the product of the stacks for $n_1$ and $n_2$, and its map to $Y_{n_1}\times Y_{n_2}$ is the product map.
The extension by zero from this part is the required map.
For a solid torus, all subbundles of degree zero are orthogonal summands of flat unitary bundles by the proof of \cref{prop:solid-pairing}.
So $W$ is the product itself, and the map is an isomorphism.

Let $J_n=\Ind(\bS_{H,1}^{\boxtimes n})$.
A flag in $\cE'$ and a flag in $\cE''$ give a flag of $\cE$, and base change gives $p_!q^*(J_{n_1}\boxtimes J_{n_2})=J_n$.
The groups $S_{n_1}$ and $S_{n_2}$ act on the left side through the subgroup $S_{n_1}\times S_{n_2}$ of $S_n$.
Indeed, all sheaves are in the heart, and the statement holds for the sums of different line bundles.
By \eqref{eq:solid-summand}, the sheaves of $H$ in the ranks $n_1$ and $n_2$ are the invariant parts of $J_{n_1}$ and $J_{n_2}$.
So the sheaf that they induce is a direct summand of $J_n$, and $e_n$ projects it to the sheaf of $H$ in rank $n$.
We pair the map $K_{n_1}\boxtimes K_{n_2}\to q_!p^*K_n$ with $J_{n_1}\boxtimes J_{n_2}$.
By base change, this is the extension by zero along $j_{n_1,n_2}$, with the coefficients $\bS_{H,1}^{\boxtimes n}$.
Hence it is the specialization of $j_{n_1,n_2}$ at $\mu_i=1$.
The restriction to the invariant parts, followed by $e_n$, is the product.
\end{proof}
\section{The product rule}\label{sec:product-rule}

In this section, we prove that all operators $D_{\gamma,k}$ are derivations of $\Vaut_\bullet(M)$.
We work with the universal coefficients of \cref{subsec:universal}, in a fixed rank $n$ until \cref{subsec:rule}.

The operator $D_{\gamma,k}$ is a trace over the Hecke functor at a point.
By the projection formula, we can apply a second Hecke functor to the other argument $\Ind(\cM_{\sfA})$ of the pairing.
The monodromy of its point separates the $n$ steps of the flag, and $D_{\gamma,k}$ becomes a sum of $n$ contributions.
If $\gamma$ is a loop in $E$, then all contributions are given by the coefficients (\cref{thm:torus-loops}).
If $\gamma$ is not homotopic into $E$, then the steps in the pairs of an involution do not contribute, and a step that belongs to a fixed point contributes an operator on line bundles.
Both descriptions are compatible with the concatenation of flags.

\subsection{Opening the trace}\label{subsec:opening}
We write $J=\Ind(\cM_{\sfA})$ and $K=k_{X!}\C$, so that $\bS_X=\PN K$.
For $z\in E$, let $\cH_z$ be the stack of pairs $\cE'\subset\cE$ with $\cE/\cE'$ of length one at $z$.
Let $g$ and $g'$ be the maps from $\cH_z$ to $\Bun_n(E)$ that remember $\cE$ and $\cE'$.
Both maps are bundles of projective spaces of dimension $n-1$, and the Hecke functors are
\[
\Hk_z=g'_!\,g^*[n-1],\qquad\Hk_z^*=g_!\,g'^*[n-1].
\]
By the projection formula, $\pair{\Hk_zF}{G}\simeq\pair{F}{\Hk_z^*G}$ for all sheaves $F$ and $G$, and the same holds with $\Hk_z$ and $\Hk_z^*$ exchanged.
For $y,z\in E$, we put
\[
\sfQ(y,z)=H^\bullet\pair{\Hk_y\bS_X}{\Hk_zJ}.
\]
In particular, $\sfQ(z,z)=H^\bullet\pair{\Hk_z^*\Hk_z\bS_X}{J}$.
So $\coev$ and $\ev$ induce maps $\coev_*\colon\sfQ\to\sfQ(z,z)$ and $\ev_*\colon\sfQ(z,z)\to\sfQ$.
For all $\gamma$ and $k$ for which $D_{\gamma,k}$ is defined on $\bS_X$, we have
\begin{equation}\label{eq:open-trace}
D_{\gamma,k}=\ev_*\circ(\gamma t^k\otimes1)\circ\coev_* ,
\end{equation}
where $\gamma t^k$ acts on the first argument $\Hk_z\bS_X$.
For $\gamma\in\pi_1(E)$, we write $1\otimes\gamma$ for the monodromy of the second argument $\Hk_zJ$ when $z$ moves along $\gamma$, and $1\otimes t$ for the class $t$ on the second argument.
Operators on different arguments commute, and all maps in \eqref{eq:open-trace} are linear over $\sfA$, because $\sfA$ acts through $J$.

\begin{lemma}\label{lem:diagonal}
With the notation of \cref{subsec:opening}, for every $\gamma\in\pi_1(E)$,
\[
(\gamma\otimes\gamma)\circ\coev_*=\coev_*,\qquad\ev_*\circ(\gamma\otimes\gamma)=\ev_*,\qquad(t\otimes1)\circ\coev_*=(1\otimes t)\circ\coev_* .
\]
\end{lemma}

\begin{proof}
By \ref{in:hecke}, the spaces $\sfQ(y,z)$ form a local system on $E\times E$, including the diagonal.
Its monodromy along the loop $(\gamma,\gamma)$ in the diagonal is $\gamma\otimes\gamma$.
The transport along a path of points identifies the actions of $\mathrm{Rep}(\GL_n)$ at the points, so it commutes with $\coev$ and $\ev$.
The projection formula also holds in families over $z\in E$.
Hence $\coev_*$ and $\ev_*$ are the values at $z$ of maps between the constant local system $\sfQ$ and the restriction of the spaces $\sfQ(y,z)$ to the diagonal.
Such maps commute with the monodromy, which is trivial on the constant local system.

The classes $t\otimes1$ and $1\otimes t$ are the first Chern classes of the lines $\cE_1/\cE'$ and $\cE_2/\cE'$ on the stack of chains $\cE_1\supset\cE'\subset\cE_2$.
By the proof of \cref{prop:point-operators}, $\coev$ is a nonzero multiple of a pull-back followed by the Gysin map of the locus $\cE_1=\cE_2$, on which the two lines are equal.
So the last equation follows from the projection formula for the Gysin map.
\end{proof}

For a sheaf $G$ in $\Shv_{\cN}(\Bun_n(E))$, the map $K\to\bS_X$ induces an isomorphism
\begin{equation}\label{eq:before-projection}
\pair{\Hk_yK}{G}\simeq\pair{\Hk_y\bS_X}{G}.
\end{equation}
Indeed, both sides are pairings with $\Hk_y^*G$, which has nilpotent singular support by \ref{in:hecke}, and we apply \cref{lem:projection}.
The isomorphism is compatible with $t$ and with the motion of $y$.
For $X=N$, it is also compatible with the exchange, because by its construction, the map $\alpha_y$ of \cref{prop:exchange} is induced by an isomorphism $\Hk_yK\simeq\Hk_{\tau y}K$.

\subsection{The steps of the flag}\label{subsec:steps}
The pairing of $\Hk_yK$ with $\Hk_zJ$ is the cohomology with compact supports of the stack of chains $\cE_1\supset\cE'\subset\cE_2$.
Here, $\cE_1$ is the image of a point of $\cB_n(X)$, and $\cE_1/\cE'$ has length one at $y$.
The quotient $\cE_2/\cE'$ has length one at $z$, and $\cE_2$ has a full flag $0=\mathcal F_0\subset\mathcal F_1\subset\dots\subset\mathcal F_n=\cE_2$ with subquotients of degree zero.
The coefficients are given by $\cM_{\sfA}$ at the subquotients of the flag.

We consider the closed condition $\mathcal F_{n-1}\subset\cE'$.
If it holds, then the intersections $\cE'_i=\mathcal F_i\cap\cE'$ form a flag of $\cE'$ whose subquotients have the degrees $0,\dots,0,-1$.
For a bundle $\cE'$ with a flag of this type, we take $\cM_{\sfA}$ at
\begin{equation}\label{eq:last-coefficient}
\bigl(\cE'_1,\ \cE'_2/\cE'_1,\ \dots,\ \cE'_{n-1}/\cE'_{n-2},\ (\cE'/\cE'_{n-1})(z)\bigr).
\end{equation}
Let $J_z^-$ be the push-forward with compact supports of this local system to the stack of the bundles $\cE'$, with the shift $[-(n-1)]$.
For $X=N$ and $y\in E$, let $\mathcal V_y$ be the stack of the $(\cE_1,h)$ with a subsheaf $\cE'\subset\cE_1$ of colength one at $y$ and a flag of $\cE'$ of the same type.

\begin{lemma}\label{lem:last-step}
With the notation of \cref{subsec:steps}, the following statements hold, where $X=N$ in \ref{it:last-stack} and \ref{it:last-coev}.
\begin{enumerate}
\item\label{it:last-restriction} Restriction to the locus $\mathcal F_{n-1}\subset\cE'$ is a map $\Hk_zJ\to J_z^-$.
\item\label{it:last-stack} The complex $\pair{\Hk_yK}{J_z^-}$ is $R\Gamma_c(\mathcal V_y,\cM_{\sfA})$ without a shift, where $\cM_{\sfA}$ is taken at \eqref{eq:last-coefficient}.
\item\label{it:last-coev} For $(\cE,h,\mathcal F_\bullet)\in\Fl_n(N)$, let $\cE'\subset\cE$ be the subsheaf of colength one at $z$ that contains $\mathcal F_{n-1}$. The map $(\cE,h,\mathcal F_\bullet)\mapsto(\cE,h,\cE',\mathcal F_\bullet\cap\cE')$ is an open embedding $\Fl_n(N)\to\mathcal V_z$. The composite
\[
\pair KJ\xrightarrow{\ \coev_*\ }\pair{\Hk_zK}{\Hk_zJ}\longrightarrow\pair{\Hk_zK}{J_z^-}\simeq R\Gamma_c(\mathcal V_z,\cM_{\sfA})
\]
is a nonzero multiple of the extension by zero from $\Fl_n(N)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:last-restriction} The locus $\mathcal F_{n-1}\subset\cE'$ is the closed part $\mathcal Z_n$ in the proof of \cref{lem:hecke-filtration} for $y=z$.
So the restriction to it is the map from $\Hk_zJ$ to the last subquotient $A_n(\cM_{\sfA})$ of the filtration in this lemma, and $A_n(\cM_{\sfA})$ is $J_z^-$ by definition.

\ref{it:last-stack} This is base change.
The shift $[n-1]$ of $\Hk_y$ and the shift of $J_z^-$ cancel.

\ref{it:last-coev} The image of the map is the locus in $\mathcal V_z$ where $\cE'_{n-1}$ is a subbundle of $\cE_1$.
Indeed, on this locus, $\mathcal F_i=\cE'_i$ for $i<n$ and $\mathcal F_n=\cE_1$ recover the flag, and $\cE_1/\cE'_{n-1}$ has degree zero.
This locus is open.

\emph{The coevaluation.}
Let $\delta$ be the diagonal of $\cH_z$ in the fiber product $\cH_z\times_{\Bun_n(E)}\cH_z$ for $g'$, and let $\mathrm{pr}_1$ be the first projection.
By the proof of \cref{prop:point-operators}, $\coev$ is a nonzero multiple of the pull-back of classes along $g$, followed by the Gysin map
\begin{equation}\label{eq:gysin}
\delta_!\C\longrightarrow\C[2(n-1)].
\end{equation}
It is characterized by the property that $\mathrm{pr}_{1!}$ of this map, followed by the integration $\mathrm{pr}_{1!}\C[2(n-1)]\to\C$ over the fibers, is the identity of $\C$.
This property is compatible with base change.

\emph{The restriction to the last step.}
The map $\coev_*$ is therefore a nonzero multiple of the following map.
We pull back a class on $\Fl_n(N)$ to the stack of the $(\cE_1,h)$ with a flag $\mathcal F_\bullet$ and an arbitrary $\cE'\subset\cE_1$ of colength one at $z$.
Then we apply \eqref{eq:gysin} to the locus $\cE_1=\cE_2$ in the stack of chains.

We restrict the result to the locus $\mathcal F_{n-1}\subset\cE'$.
If also $\cE_1=\cE_2$, then the flag determines $\cE'$.
So the intersection of the two loci is $\Fl_n(N)$, and the pull-back of a class on $\Fl_n(N)$ to the intersection is the class itself.

Let $\mathcal V'$ be the stack of all $\cE_2\supset\cE'$ over $\mathcal V_z$, which is a bundle of projective spaces.
By the proof of \cref{lem:hecke-filtration}, the locus $\mathcal F_{n-1}\subset\cE'$ is an open part of $\mathcal V'$.
The condition $\cE_2=\cE_1$ defines a section of $\mathcal V'\to\mathcal V_z$, and the base change of \eqref{eq:gysin} is the Gysin map of this section.
The section lies in the open part exactly over $\Fl_n(N)\subset\mathcal V_z$.

We integrate over the affine spaces.
Let $\iota\colon\Fl_n(N)\to\mathcal V_z$ be the embedding.
The result is a map $\iota_!\C\to\C$ on $\mathcal V_z$.
Such a map is determined by its restriction to $\Fl_n(N)$.
There, it is the identity by the characterization of \eqref{eq:gysin}.
So it is the extension by zero.
The coefficients are pulled back from $\mathcal V_z$, and they agree with $\gr^*\cM_{\sfA}$ on $\Fl_n(N)$.
Hence the same holds with coefficients.
\end{proof}

We now separate the $n$ steps by the monodromy of $z$ along one loop.
Let $c=a^2b$ for $X=N$, and let $c=\lambda$ for a solid torus $X$.
Let $c_i\in\sfA$ be $c$ in the $i$-th factor, and let
\[
\Delta=\prod_{i<j}(c_i-c_j)\in\sfA .
\]

\begin{lemma}\label{lem:discriminant}
The element $\Delta$ is not a zero divisor on $\sfQ$.
\end{lemma}

\begin{proof}
For a solid torus, $\sfQ$ is free over $\cO(T)$ by \cref{lem:solid-universal}, and $c_i=\alpha_i$ are independent coordinates on $T$.
Let $X=N$.
By \cref{prop:strata}, it suffices to show that $\Delta$ vanishes on no component of a scheme $T_w$.
On $T_w$, we have $c_i=\alpha_i\beta_i=\pm\alpha_i$ for a fixed point $i$ of $w$, and $c_i=\alpha_i\beta_i$ and $c_j=\alpha_i\beta_i^{-1}$ for a pair $i<j$.
The coordinates $\alpha_i$ for the fixed points and $\alpha_i,\beta_i$ for the pairs $i<j$ are independent.
So the functions $c_1,\dots,c_n$ are pairwise different on every component.
\end{proof}

Hence $\sfQ\subset\sfQ[\Delta^{-1}]$.
The functors in the definition of $\sfQ(y,z)$ commute with filtered colimits.
So the spaces for the local system $\cM_{\sfA}[\Delta^{-1}]$ are $\sfQ[\Delta^{-1}]$ and $\sfQ(y,z)[\Delta^{-1}]$.
We write $J[\Delta^{-1}]$ and $J_z^-[\Delta^{-1}]$ for the corresponding sheaves.

\begin{lemma}\label{lem:separation}
With the notation of \cref{subsec:steps}, there are $\sfA$-linear idempotent endomorphisms $P_1,\dots,P_n$ of $\Hk_z(J[\Delta^{-1}])$ with the sum $1$ such that $P_iP_j=0$ for $i\ne j$ and the following statements hold.
\begin{enumerate}
\item\label{it:sep-last} The map in \cref{lem:last-step}\ref{it:last-restriction} induces an isomorphism from the image of $P_n$ to $J_z^-[\Delta^{-1}]$. In particular, $J_z^-[\Delta^{-1}]$ has nilpotent singular support.
\item\label{it:sep-permute} For $v\in S_n$, the automorphism of $\Hk_z(J[\Delta^{-1}])$ induced by the action of $v$ on $J$ conjugates $P_i$ to $P_{v(i)}$.
\item\label{it:sep-monodromy} The $P_i$ commute with the monodromy $\gamma$ of $z$ for $\gamma\in\pi_1(E)$ and with $t$, and $\gamma P_i=\gamma_i^{-1}P_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is that the monodromy of $z$ along $c$ has the eigenvalue $c_i^{-1}$ on the part of the $i$-th step of the flag.

\emph{A filtration.}
By \cref{lem:hecke-filtration} and its proof, $\Hk_zJ$ has a filtration with $n$ subquotients, which comes from the decomposition by the smallest $i$ with $\mathcal F_i\not\subset\cE'$.
The condition $\mathcal F_{n-1}\subset\cE'$ is closed.
So the subquotient for $i=n$ is the last quotient, and it is $J_z^-$ by the proof of \cref{lem:last-step}\ref{it:last-restriction}.
The monodromy along $\gamma\in\pi_1(E)$ preserves the filtration, and it acts on the $i$-th subquotient through the transport of $\cM_{\sfA}$ along $\gamma$ in the $i$-th factor.
By the definition of $\cM_{\sfA}$, this is the multiplication by $\gamma_i^{-1}$.

\emph{The idempotents.}
Let $m$ be the monodromy along $c$.
Let $F'\to F\to F''$ be a triangle with commuting endomorphisms $\psi'$ and $\psi''$ that act on all three terms.
If $\psi'$ is zero on $F'$ and $\psi''$ is zero on $F''$, then $\psi''$ on $F$ factors through $F'$, and $\psi'\psi''=0$ on $F$.
By induction on the filtration, $\prod_i(m-c_i^{-1})=0$ on $\Hk_zJ$.
In the same way, $\prod_{i<n}(m-c_i^{-1})$ is zero on the kernel of $\Hk_zJ\to J_z^-$, that is, on the step of the filtration with the subquotients for $i<n$.
The differences $c_i^{-1}-c_j^{-1}$ for $i\ne j$ are invertible in $\sfA[\Delta^{-1}]$.
Hence the endomorphisms
\[
P_i=\prod_{j\ne i}\frac{m-c_j^{-1}}{c_i^{-1}-c_j^{-1}}
\]
of $\Hk_z(J[\Delta^{-1}])$ are orthogonal idempotents with the sum $1$, by Lagrange interpolation.

\ref{it:sep-last} The endomorphism $P_n$ is the identity on the last subquotient $J_z^-[\Delta^{-1}]$, and it is zero on the step with the subquotients for $i<n$.
This proves the first claim.
The sheaf $\Hk_z(J[\Delta^{-1}])$ has nilpotent singular support by \ref{in:hecke}, and so has every direct summand.

\ref{it:sep-permute} The automorphism commutes with the monodromy $m$, which is natural.
It conjugates the multiplication by $c_j$ to the multiplication by $c_{v(j)}$, because $S_n$ acts semilinearly over $\sfA$.
So it conjugates $P_i$ to $P_{v(i)}$.

\ref{it:sep-monodromy} The group $\pi_1(E)$ is abelian, and $t$ commutes with the monodromy by \cref{subsec:operators}.
So both commute with the $P_i$.
For $i=n$, the last statement follows from \ref{it:sep-last}, because $\gamma$ acts on $J_z^-$ by $\gamma_n^{-1}$.
We conjugate with an element $v\in S_n$ with $v(n)=i$ and use \ref{it:sep-permute}.
\end{proof}

The $P_i$ act on $\sfQ(y,z)[\Delta^{-1}]$ through the second argument, so they commute with $\gamma t^k\otimes1$.
Let $\phi_i=P_i\circ\coev_*\colon\sfQ[\Delta^{-1}]\to\sfQ(z,z)[\Delta^{-1}]$, and let
\begin{equation}\label{eq:contributions}
D^{[i]}_{\gamma,k}=\ev_*\circ(\gamma t^k\otimes1)\circ\phi_i,\qquad D_{\gamma,k}=\sum_{i=1}^nD^{[i]}_{\gamma,k}\quad\text{on }\sfQ[\Delta^{-1}].
\end{equation}
We call $D^{[i]}_{\gamma,k}$ the \emph{contribution of the $i$-th step}.
It is linear over $\sfA$.
For $v\in S_n$, we have $v\phi_iv^{-1}=\phi_{v(i)}$ and
\begin{equation}\label{eq:contributions-permuted}
v\,D^{[i]}_{\gamma,k}\,v^{-1}=D^{[v(i)]}_{\gamma,k},
\end{equation}
because $v$ acts through $J$, and $\coev$, $\ev$ and $\gamma t^k\otimes1$ are natural in $J$.

\subsection{Loops in the cutting torus}\label{subsec:torus-loops}

\begin{lemma}\label{lem:steps}
For $\gamma\in\pi_1(E)$ and $1\le i\le n$, we have $(\gamma\otimes1)\circ\phi_i=\phi_i\circ\gamma_i$ and $(t\otimes1)\circ\phi_i=\phi_i\circ x_i$.
\end{lemma}

\begin{proof}
By \cref{lem:diagonal}, $(\gamma\otimes1)\coev_*=(1\otimes\gamma)^{-1}\coev_*$.
By \cref{lem:separation}\ref{it:sep-monodromy}, $1\otimes\gamma$ acts on the image of $P_i$ by $\gamma_i^{-1}$.
This gives the first equation, since $P_i$ and $\coev_*$ are linear over $\sfA$.

On $J_z^-$, the map $t$ is the cup product of the coefficients with $x_n$ by \cref{lem:hecke-filtration}.
It is the restriction of the map that $x_n\colon J\to J[2]$ induces on $\Hk_zJ$, and $\coev$ is natural in $J$.
Hence $(1\otimes t)\circ\phi_n=\phi_n\circ x_n$.
By \cref{lem:diagonal}, $(t\otimes1)\circ\phi_n=(1\otimes t)\circ\phi_n$, which proves the second equation for $i=n$.
We conjugate with $v\in S_n$, $v(n)=i$.
On $\sfQ$, we have $vx_nv^{-1}=x_i$ by \cref{lem:regular-part}\ref{it:regular-chern} for $X=N$ and by \cref{lem:solid-universal} for a solid torus.
\end{proof}

\begin{theorem}\label{thm:torus-loops}
Let $X$ be a solid torus or $X=N$.
For $\gamma\in\pi_1(E)$ and $k\ge0$, we have $D^{[i]}_{\gamma,k}=\gamma_ix_i^k$ for all $i$, and
\[
D_{\gamma,k}=\sum_{i=1}^n\gamma_i\,x_i^k\qquad\text{on }\sfQ .
\]
\end{theorem}

\begin{proof}
Let $b_i=\ev_*\circ\phi_i$.
\Cref{lem:steps} gives $D^{[i]}_{\gamma,k}=b_i\,\gamma_ix_i^k$.
For $\gamma=c^j$ with $0\le j<n$ and $k=0$, \cref{lem:boundary-loops} gives
\[
\sum_{i=1}^nc_i^j\,b_i=D_{\gamma,0}=\sum_{i=1}^nc_i^j .
\]
The $b_i$ are linear over $\sfA[\Delta^{-1}]$, and the determinant of the Vandermonde matrix $(c_i^j)$ is $\pm\Delta$, which is invertible.
Hence $b_i=1$ for all $i$.
The formula for $D_{\gamma,k}$ holds on $\sfQ[\Delta^{-1}]$, and hence on $\sfQ$ by \cref{lem:discriminant}.
\end{proof}

Let $X$ be a solid torus.
Then $\beta_i=1$ on $T$, so by \cref{thm:torus-loops,lem:solid-universal}, the operator $D_{\gamma,k}$ on $\sfQ$ depends only on the image of $\gamma$ in $\pi_1(X)$.
This defines $D_{\gamma,k}$ on $\sfQ$ and on $\Vaut_n(M)$ for all $\gamma\in\pi_1(X)$.

\subsection{Loops in the interior}\label{subsec:interior-loops}
Let $X=N$, and let $\gamma\in\pi_1(N)$ be an element that is not in $\pi_1(E)$.
We compute the contributions after an extension of the scalars from $\sfB$ to its field of fractions.

\begin{lemma}\label{lem:components}
Let $w\ne w'$ be involutions in $S_n$.
Then no component of $T_w$ is contained in $T_{w'}$.
\end{lemma}

\begin{proof}
On a component $T$ of $T_w$, the $\alpha_i$ for the fixed points $i$ of $w$, and $\alpha_i,\beta_i$ for one element $i$ of every pair of $w$, are independent coordinates.
Suppose that $T\subset T_{w'}$.
If $w'$ has a pair $\{i,j\}$ that is not a pair of $w$, then $\alpha_i=\alpha_j$ on $T$, although $i$ and $j$ belong to different orbits of $w$, a contradiction.
Otherwise, all pairs of $w'$ are pairs of $w$, and there is a pair $\{i,j\}$ of $w$ whose elements are fixed by $w'$.
Then $\beta_i=\pm1$ on $T$, although $\beta_i$ is a coordinate on $T$, a contradiction.
\end{proof}

For a module $V$ over $\sfB$, let $V_{\mathrm{gen}}=V\otimes_{\sfB}\Frac(\sfB)$.
By \cref{prop:strata}, the ring $\cO(T_w)_{\mathrm{gen}}$ is the product of the function fields of the components of $T_w$.
By \cref{lem:components}, the rings for different $w$ correspond to disjoint finite sets of closed points of $\Spec\sfA_{\mathrm{gen}}$.
In every degree, $\sfQ_{\mathrm{gen}}$ is a module of finite length over $\sfA_{\mathrm{gen}}$.
Hence it is the direct sum of submodules $\sfQ_{\mathrm{gen}}[w]$ with supports in these sets, and the filtration by strata gives an isomorphism
\begin{equation}\label{eq:generic-parts}
\sfQ_{\mathrm{gen}}[w]\simeq(\sfQ_w)_{\mathrm{gen}}.
\end{equation}
Every $\sfA$-linear map preserves these summands, and $v\in S_n$ maps the summand of $w$ to that of $vwv^{-1}$, because it carries $T_w$ to $T_{vwv^{-1}}$.
Since $\sfQ$ is free over $\sfB$ in every degree, it is contained in $\sfQ_{\mathrm{gen}}$.
The element $\Delta$ acts invertibly on $\sfQ_{\mathrm{gen}}$, because it is injective on spaces of finite dimension over $\Frac(\sfB)$.
So the contributions $D^{[i]}_{\gamma,k}$ act on every $\sfQ_{\mathrm{gen}}[w]$.

\begin{lemma}\label{lem:pairs-vanish}
Let $\gamma\in\pi_1(N)\smallsetminus\pi_1(E)$.
Then $(\beta_i^2-1)\,D^{[i]}_{\gamma,k}=0$ for all $i$ and $k$.
In particular, $D^{[i]}_{\gamma,k}=0$ on $\sfQ_{\mathrm{gen}}[w]$ if $w(i)\ne i$.
\end{lemma}

\begin{proof}
The idea is to let both points move along $b$.
Since $\gamma$ inverts $b$, the two motions do not cancel.

By \cref{lem:diagonal}, $\ev_*=\ev_*\circ(b\otimes b)$.
The operator $1\otimes b$ commutes with $P_i$ and with all operators of the first argument, and $(1\otimes b)\coev_*=(b^{-1}\otimes1)\coev_*$ by the same lemma.
Hence
\[
D^{[i]}_{\gamma,k}=\ev_*\,P_i\,(b\gamma t^k\otimes b)\,\coev_*=\ev_*\,P_i\,(b\gamma b^{-1}t^k\otimes1)\,\coev_* .
\]
Since $\gamma^{-1}b\gamma=b^{-1}$, we have $b\gamma b^{-1}=\gamma b^{-2}$.
By \cref{lem:steps}, $b^{-2}\otimes1$ acts on the image of $\phi_i$ as $\beta_i^{-2}$.
So $D^{[i]}_{\gamma,k}=D^{[i]}_{\gamma,k}\,\beta_i^{-2}$.

If $w(i)\ne i$, then $\beta_i$ is a coordinate on every component of $T_w$, so that $\beta_i^2-1$ acts invertibly on $\sfQ_{\mathrm{gen}}[w]$.
\end{proof}

It remains to compute the contribution of a step that belongs to a fixed point.
For $n=1$, let $\gamma^{(1)}=D_{\gamma,0}$ and $x=x_1$ on $\sfQ^{(1)}$.

\begin{lemma}\label{lem:last-place}
For $\gamma\in\pi_1(N)$ and $k\ge0$, we have
\[
D^{[n]}_{\gamma,k}\circ j_{n-1,1}=j_{n-1,1}\circ(1\otimes\gamma^{(1)}x^k)\qquad\text{on }(\sfQ^{(n-1)}\otimes\sfQ^{(1)})[\Delta^{-1}].
\]
\end{lemma}

\begin{proof}
We describe $\phi_n\circ j_{n-1,1}$ by an open part of $\mathcal V_y$ on which the motion of $y$ only changes the last line bundle.

\emph{An open part of $\mathcal V_y$.}
We apply \eqref{eq:before-projection} to the nilpotent sheaf $J_z^-[\Delta^{-1}]$.
With \cref{lem:last-step,lem:separation}, we obtain
\begin{equation}\label{eq:last-summand}
P_n\,\sfQ(y,z)[\Delta^{-1}]\simeq H^\bullet R\Gamma_c\bigl(\mathcal V_y,\cM_{\sfA}[\Delta^{-1}]\bigr).
\end{equation}
Let $\mathcal V_y^\circ\subset\mathcal V_y$ be the part where $h$ is nondegenerate on $\cE'_{n-1}$.
This bundle has a flag whose subquotients have degree zero, so this part is open, as in the proof of \cref{prop:concatenation}\ref{it:conc-open}.
On it, $\cE'_{n-1}$ is an orthogonal summand of $\cE_1$, and
\begin{equation}\label{eq:orthogonal-sum}
\cE_1=\cE'_{n-1}\oplus\cL,\qquad\cE'=\cE'_{n-1}\oplus\cL(-y)
\end{equation}
with a line bundle $\cL$ that has a hermitian form.
Conversely, a point of $\Fl_{n-1}(N)$ and a line bundle $\cL$ with a hermitian form define a point of $\mathcal V_y^\circ$ by \eqref{eq:orthogonal-sum}.
So $\mathcal V_y^\circ\simeq\Fl_{n-1}(N)\times\cB_1(N)$ for every $y$.
The coefficients are $\cM_{\sfA}$ at the subquotients of the flag of $\cE'_{n-1}$ and at $\cL(z-y)$.

For $y=z$, the embedding of $\Fl_n(N)$ into $\mathcal V_z$ in \cref{lem:last-step}\ref{it:last-coev} maps the image of $j_{n-1,1}$ isomorphically to $\mathcal V_z^\circ$.
So under \eqref{eq:last-summand}, $\phi_n\circ j_{n-1,1}$ is a nonzero multiple of the extension by zero from $\mathcal V_z^\circ$.

\emph{The motion of $y$.}
We show that
\begin{equation}\label{eq:last-factor}
(\gamma t^k\otimes1)\circ\phi_n\circ j_{n-1,1}=\phi_n\circ j_{n-1,1}\circ(1\otimes\gamma^{(1)}x^k).
\end{equation}
The element $\gamma$ acts on $\Hk_z\bS_N$ by transports of the point $y$ along paths and by exchanges $\alpha_y$.

If $y$ moves, then the stacks $\mathcal V_y^\circ$ form a constant family, and the coefficients are locally constant in $y$.
The spaces in \eqref{eq:last-summand} are also locally constant in $y$, by \ref{in:hecke}.
The extension by zero is a map between these families, so that it commutes with the transport.
On $\mathcal V_y^\circ$, only the last coefficient changes, through the line bundle $\cL(z-y)$.

The exchange at $y$ fixes $\cE'$ with its flag and the coefficients.
It replaces $\cE_1$ by the bundle that agrees with $\cE'$ away from $\tau y$ and is the orthogonal of $\cE'$ near $\tau y$.
Since the sum in \eqref{eq:orthogonal-sum} is orthogonal, the exchange replaces $\cL$ by $\cL(\tau y-y)$ and fixes $\cE'_{n-1}$ with its form.
Hence it maps $\mathcal V_y^\circ$ to $\mathcal V_{\tau y}^\circ$.

For $n=1$, we have $\mathcal V_y=\mathcal V_y^\circ=\cB_1(N)$.
The functor $\Hk_y$ is then invertible, and $\coev_*$ and $\ev_*$ are inverse to each other, since $D_{1,0}=1$.
So for $n=1$, the transports and exchanges above compose to $\gamma^{(1)}$.
It follows that they compose to $1\otimes\gamma^{(1)}$ on $\Fl_{n-1}(N)\times\cB_1(N)$.
Finally, $t$ is the first Chern class of the line $\cE_1/\cE'$.
On $\mathcal V_y^\circ$, this line is the fiber of $\cL$ at $y$, so that $t$ restricts to $1\otimes x$.
This proves \eqref{eq:last-factor}.

We apply $\ev_*$ to \eqref{eq:last-factor}.
Since $\ev_*\circ\phi_n=D^{[n]}_{1,0}=1$ by \cref{thm:torus-loops}, the lemma follows.
\end{proof}

\subsection{The product rule}\label{subsec:rule}

\begin{theorem}[Product rule]\label{thm:product-rule}
Let $X$ be a solid torus or $X=N$, and let $n=n_1+n_2$.
Let $\gamma\in\pi_1(E)$, or $\gamma\in\pi_1(N)$ if $X=N$.
Then for all $k\ge0$,
\[
D_{\gamma,k}\circ j_{n_1,n_2}=j_{n_1,n_2}\circ(D_{\gamma,k}\otimes1+1\otimes D_{\gamma,k})\qquad\text{on }\sfQ^{(n_1)}\otimes\sfQ^{(n_2)}.
\]
So the operators $D_{\gamma,k}$ are derivations of the algebra $\Vaut_\bullet(M)$.
\end{theorem}

\begin{proof}
For $\gamma\in\pi_1(E)$, the formula follows from \cref{thm:torus-loops}, because $j_{n_1,n_2}$ is linear over $\sfA^{(n)}\otimes\cX^{(n)}$.

Let $X=N$ and $\gamma\notin\pi_1(E)$.
Since $\sfQ^{(n)}\subset\sfQ^{(n)}_{\mathrm{gen}}$, we can check the formula after the extension of scalars, on a summand $\sfQ^{(n_1)}_{\mathrm{gen}}[w_1]\otimes\sfQ^{(n_2)}_{\mathrm{gen}}[w_2]$.
Here and below, we extend the scalars of such a tensor product to $\Frac(\sfB^{(n)})$.
By \cref{prop:concatenation} and \eqref{eq:generic-parts}, $j_{n_1,n_2}$ maps it isomorphically to $\sfQ^{(n)}_{\mathrm{gen}}[w_1\sqcup w_2]$.
By \cref{lem:pairs-vanish}, only the contributions of the fixed points of $w_1\sqcup w_2$, $w_1$ and $w_2$ matter.
So it suffices to show that
\begin{equation}\label{eq:contributions-blocks}
\begin{aligned}
D^{[n_1+i]}_{\gamma,k}\circ j_{n_1,n_2}&=j_{n_1,n_2}\circ(1\otimes D^{[i]}_{\gamma,k})&&\text{if }w_2(i)=i,\\
D^{[i]}_{\gamma,k}\circ j_{n_1,n_2}&=j_{n_1,n_2}\circ(D^{[i]}_{\gamma,k}\otimes1)&&\text{if }w_1(i)=i.
\end{aligned}
\end{equation}

\emph{The last place.}
Let $w_2(n_2)=n_2$.
Then by \cref{prop:concatenation}, $\sfQ^{(n_2)}_{\mathrm{gen}}[w_2]$ is contained in the image of $j_{n_2-1,1}$.
Let $m_1\in\sfQ^{(n_1)}$, $m_2\in\sfQ^{(n_2-1)}$ and $m_3\in\sfQ^{(1)}$, and put $m_3'=\gamma^{(1)}x^km_3$.
By the associativity and \cref{lem:last-place} in the ranks $n$ and $n_2$,
\begin{align*}
D^{[n]}_{\gamma,k}\,j_{n_1,n_2}\bigl(m_1\otimes j_{n_2-1,1}(m_2\otimes m_3)\bigr)
&=D^{[n]}_{\gamma,k}\,j_{n-1,1}\bigl(j_{n_1,n_2-1}(m_1\otimes m_2)\otimes m_3\bigr)\\
&=j_{n-1,1}\bigl(j_{n_1,n_2-1}(m_1\otimes m_2)\otimes m_3'\bigr)\\
&=j_{n_1,n_2}\bigl(m_1\otimes D^{[n_2]}_{\gamma,k}\,j_{n_2-1,1}(m_2\otimes m_3)\bigr).
\end{align*}

\emph{The other places.}
For a fixed point $i$ of $w_2$, we choose $v\in S_{n_2}$ with $v(n_2)=i$.
It maps the summand of $v^{-1}w_2v$, which fixes $n_2$, to that of $w_2$.
So the first equation in \eqref{eq:contributions-blocks} follows from the case of the last place by \eqref{eq:contributions-permuted} and \cref{prop:block-permutations}\ref{it:block-equivariant}.
The second equation follows from the first one for $j_{n_2,n_1}$ and from \cref{prop:block-permutations}\ref{it:block-exchange}, since $v_0(n_2+i)=i$.

\emph{The algebra.}
The operators $D_{\gamma,k}$ commute with $S_n$ and with the specialization at $\mu_i=1$.
So the formula for the concatenation implies the product rule on $\Vaut_\bullet(M)$.
\end{proof}

\begin{example}\label{ex:quaternion-operators}
We continue \cref{ex:quaternion-strata,ex:quaternion-product}, and we compute the operators $D_{\gamma,0}$ in degree zero.

For $n=1$, there is a basis of vectors $e^\psi_0$ for the four characters $\psi$ of $Q_8$ with $D_{\gamma,0}e^\psi_0=\psi(\gamma)e^\psi_0$ (\cref{lem:generator-characters}).
By the product rule,
\[
D_{\gamma,0}(e^\psi_0\cdot e^{\psi'}_0)=\bigl(\psi(\gamma)+\psi'(\gamma)\bigr)\,e^\psi_0\cdot e^{\psi'}_0 .
\]
So the product $e^\psi_0\cdot e^{\psi'}_0$ belongs to the representation $\psi\oplus\psi'$.

On the contribution of the stratum of $w=(1\,2)$, \cref{thm:torus-loops} shows that $D_{b,0}$ is the multiplication by $\beta_1+\beta_2=\beta_1+\beta_1^{-1}$ and that $D_{a^2,0}$ is the multiplication by $\alpha_1+\alpha_2=2\beta_1^2$.
At $\beta_1=\pm\sqrt{-1}$, these numbers are $0$ and $-2$.
The element $a$ is not in $\pi_1(E)$, and $D_{a,0}$ is zero by \cref{lem:pairs-vanish}, as we show for this subquotient in \cref{prop:generator-pairs}.
These are the traces of $b$, $a^2$ and $a$ in the representation $U$.
\end{example}
\section{The comparison}\label{sec:comparison}

In this section, we determine the algebra $\Vaut_\bullet(M)$ with its operators, and we prove \cref{thm:comparison}.
We show that $\Vaut_\bullet(M)$ is a symmetric algebra.
Its generators belong to the irreducible representations of $\pi_1(M)$: the characters in rank one, and for prism manifolds also the irreducible representations of dimension two.
Since the operators $D_{\gamma,k}$ are derivations, it is sufficient to know them on the generators.
We keep the notation of \cref{sec:product,sec:product-rule}.

\subsection{The filtration by the number of pairs}\label{subsec:pairs}
Let $X=N$.
The filtration of $\sfQ$ by strata is not stable under $S_n$, because $v\in S_n$ maps the stratum of $w$ to that of $vwv^{-1}$.
We now define a coarser filtration that is stable.
For $l\ge0$, let
\[
F_l\sfQ=\sfQ\cap\bigoplus_w\sfQ_{\mathrm{gen}}[w],
\]
where $w$ runs over the involutions with at most $l$ pairs, and let $F_{-1}\sfQ=0$.
This submodule is stable under $S_n$ and under all $\sfA$-linear operators, in particular under the $D_{\gamma,k}$.

\begin{proposition}\label{prop:pairs}
The isomorphisms \eqref{eq:generic-parts} restrict to isomorphisms of $\sfA\otimes\cX$-modules
\[
F_l\sfQ/F_{l-1}\sfQ\simeq\bigoplus_{w\text{ with }l\text{ pairs}}\sfQ_w .
\]
In particular, these modules are free of finite rank over $\sfB$ in every degree.
An element $v\in S_n$ maps $\sfQ_w$ to $\sfQ_{vwv^{-1}}$ by the action of \cref{prop:signs}.
\end{proposition}

\begin{proof}
We dualize over $\sfB$ and change the order of the strata until those with more pairs come first.

\emph{The dual modules.}
Let $\sfQ^*$ be the $\sfB$-linear dual of $\sfQ$, degree by degree.
By \cref{prop:strata}, it has a finite filtration by $\sfA\otimes\cX$-submodules with the subquotients $\sfM_w=\sfQ_w^*$, each of which occurs once.
The scheme $T_w$ is finite and \'etale over $\Spec\sfB$, so the trace form gives $\sfM_w\simeq\cO(T_w)\otimes(\C^2)^{\otimes f}\otimes\cX_w$.
We regard $\sfM_w$ as a $\sfB$-submodule of the dual of $\sfQ_{\mathrm{gen}}[w]$.

\emph{An extension group.}
Let $u\ne u'$ be involutions such that $u'$ has at least as many pairs as $u$.
We claim that $\Ext^1_{\sfA\otimes\cX}(\sfM_{u'},\sfM_u)=0$.
There is a pair $\{i,j\}$ of $u'$ that is not a pair of $u$.
Let $g=\alpha_i-\alpha_j$ and $g'=x_i-x_j$.
Both elements act by zero on $\sfM_{u'}$.
Since $i$ and $j$ belong to different orbits of $u$, the function $g$ vanishes on no component of $T_u$, and $g'$ is a nonzero linear form in $\cX_u$.
Hence $g$ is not a zero divisor on $\sfM_u$, and $g'$ is not a zero divisor on $\sfM_u/g\sfM_u$.
So $\Hom(\sfM_{u'},\sfM_u/g\sfM_u)=0$, and the exact sequence for the multiplication by $g$ on $\sfM_u$ shows that $g$ acts injectively on $\Ext^1(\sfM_{u'},\sfM_u)$.
But $g$ acts on this space by zero, because it is zero on $\sfM_{u'}$.
This proves the claim.

\emph{The change of the order.}
Suppose that a subquotient $\sfM_u$ is followed by $\sfM_{u'}$ as the next subquotient.
By the claim, the extension splits, and the two subquotients can be interchanged.
After finitely many interchanges, the numbers of pairs do not increase along the filtration, from the submodules to the quotients.
Let $\sfM_{\ge l}$ be the step of the new filtration that contains exactly the subquotients with at least $l$ pairs.
Again by the claim, $\sfM_{\ge l}/\sfM_{\ge l+1}$ is the direct sum of the $\sfM_w$ for the $w$ with $l$ pairs.
An interchange does not change $\sfM_w$ as a submodule of the dual of $\sfQ_{\mathrm{gen}}[w]$, because the complement of $\sfM_u$ in the split extension is mapped isomorphically to $\sfM_{u'}$.

The quotient of $\sfQ^*$ by $\sfM_{\ge l+1}$ is free over $\sfB$.
So $\sfM_{\ge l+1}$ consists of all elements of $\sfQ^*$ that vanish on the $\sfQ_{\mathrm{gen}}[w]$ for the $w$ with at most $l$ pairs, and $F_l\sfQ$ is its annihilator in $\sfQ$.
Now the first statement follows by dualizing $\sfM_{\ge l}/\sfM_{\ge l+1}$.

\emph{The action of $S_n$.}
Let $m$ be a class in $H^\bullet R\Gamma_c(\Fl_w^{\mathrm{reg}},\gr^*\cM_{\sfA})$.
Its image in $\sfQ$ lies in the step of the filtration by strata that ends with $\sfQ_w$.
Hence the component of this image in $\sfQ_{\mathrm{gen}}[w]\simeq(\sfQ_w)_{\mathrm{gen}}$ is the image $\bar m$ of $m$ in $\sfQ_w$.
The same holds for $vm$ and $vwv^{-1}$.
By \cref{lem:regular-part}, the map from the regular parts to $\sfQ$ is equivariant, and the classes $\bar m$ exhaust $\sfQ_w$.
So $v$ acts as in \cref{prop:signs}.
\end{proof}

By \cref{prop:concatenation}, $j_{n_1,n_2}$ maps $F_{l_1}\sfQ^{(n_1)}\otimes F_{l_2}\sfQ^{(n_2)}$ to $F_{l_1+l_2}\sfQ^{(n)}$, and on the subquotients, it is the direct sum of the isomorphisms
\begin{equation}\label{eq:strata-product}
\sfQ^{(n_1)}_{w_1}\otimes\sfQ^{(n_2)}_{w_2}\simeq\sfQ^{(n)}_{w_1\sqcup w_2}.
\end{equation}

\subsection{Freeness}\label{subsec:freeness}
We first treat lens spaces.
For a solid torus $X$, \cref{lem:solid-universal} gives $\overline{\sfQ}^{(n)}=\Vaut_1(M)^{\otimes n}$, where $S_n$ permutes the factors.
So $\Vaut_\bullet(M)=\Sym(\Vaut_1(M))$.

Let $X=N$.
Since the subquotients in \cref{prop:pairs} are free over $\sfB$, the filtration specializes to a filtration $F_l\overline{\sfQ}^{(n)}$.
Invariants of finite groups are exact, so $F_l\Vaut_n(M)=(F_l\overline{\sfQ}^{(n)})^{S_n}$ has the subquotients
\begin{equation}\label{eq:graded-pairs}
\gr_l\Vaut_n(M)=\Bigl(\bigoplus_{w\text{ with }l\text{ pairs}}\overline{\sfQ}^{(n)}_w\Bigr)^{S_n}.
\end{equation}
For $n=2$, the subspace $F_0\Vaut_2(M)$ is the image of $\Vaut_1(M)\otimes\Vaut_1(M)$ under the product, because $F_0\overline{\sfQ}^{(2)}=\overline{\sfQ}^{(1)}\otimes\overline{\sfQ}^{(1)}$.
We put
\begin{equation}\label{eq:primitive-pairs}
V'=\Vaut_2(M)/F_0\Vaut_2(M)=\bigl(\overline{\sfQ}^{(2)}_{(1\,2)}\bigr)^{S_2}.
\end{equation}

\begin{theorem}\label{thm:free}
Let $M$ be a prism manifold, and let $\varsigma\colon V'\to\Vaut_2(M)$ be a graded linear section.
The homomorphism of algebras
\[
\Sym\bigl(\Vaut_1(M)\oplus V'\bigr)\longrightarrow\Vaut_\bullet(M)
\]
given by the inclusion of $\Vaut_1(M)$ and by $\varsigma$ is an isomorphism.
\end{theorem}

\begin{proof}
The homomorphism maps $\Sym^f(\Vaut_1(M))\otimes\Sym^l(V')$ to $F_l\Vaut_n(M)$ with $n=f+2l$.
So it suffices to show that the induced map
\begin{equation}\label{eq:graded-free}
\Sym^f(\Vaut_1(M))\otimes\Sym^l(V')\longrightarrow\gr_l\Vaut_n(M)
\end{equation}
is an isomorphism.

Let $w\in S_n$ be the involution that fixes $1,\dots,f$ and has the pairs $\{f+1,f+2\},\dots,\{n-1,n\}$.
By \eqref{eq:strata-product},
\[
\overline{\sfQ}^{(n)}_w\simeq\bigl(\overline{\sfQ}^{(1)}\bigr)^{\otimes f}\otimes\bigl(\overline{\sfQ}^{(2)}_{(1\,2)}\bigr)^{\otimes l}.
\]
The involutions with $l$ pairs form one conjugacy class.
So by \eqref{eq:graded-pairs}, the average $e_n$ maps $\overline{\sfQ}^{(n)}_w$ onto $\gr_l\Vaut_n(M)$, and it induces an isomorphism from the coinvariants of the centralizer of $w$.
The centralizer is generated by the exchanges in the $l$ pairs, by the permutations of $1,\dots,f$ and by the permutations of the $l$ pairs that preserve the order in each pair.
By \cref{prop:block-permutations}, the last two kinds permute the tensor factors, and the exchanges act on the single factors $\overline{\sfQ}^{(2)}_{(1\,2)}$ by the action of $S_2$.
Hence the space of coinvariants is $\Sym^f(\Vaut_1(M))\otimes\Sym^l(V')$.
By the formula in \cref{prop:algebra}, the resulting isomorphism to $\gr_l\Vaut_n(M)$ is \eqref{eq:graded-free}.
\end{proof}

\subsection{Line bundles}\label{subsec:rank-one-operators}
We describe the operators for $n=1$ by the manifold $M$.
We orient $M$ such that the complex orientation of $E$ is its orientation as the boundary of $X$.
The set of components of $\Map(M,BU(1))$ is $H^2(M;\Z)$, which we identify with $H_1(M;\Z)$ by Poincar\'e duality.
Since $H^1(M;\Z)=0$, every component is homotopy equivalent to $BU(1)$.
So the tensor product of line bundles gives
\begin{equation}\label{eq:rank-one-group}
H_\bullet(\Map(M,BU(1));\C)=\C[H_1(M;\Z)]\otimes H_\bullet(BU(1);\C).
\end{equation}
For $\gamma\in\pi_1(X)$, let $[\gamma]\in H_1(M;\Z)$ be its class.
A point of $M$ defines a tautological line bundle on $\Map(M,BU(1))$, and we write $x$ for the cap product with its first Chern class.

\begin{lemma}\label{lem:rank-one-operators}
With the notation and the orientation of \cref{subsec:rank-one-operators}, let $M=X\cup_EH$ be a lens space or a prism manifold, and let $\gamma\in\pi_1(X)$ and $k\ge0$.
Under the isomorphism $\Vaut_1(M)\simeq H_\bullet(\Map(M,BU(1));\C)$ of \cref{prop:rank-one}, the operator $D_{\gamma,k}$ is the translation by $\epsilon[\gamma]$ followed by $x^k$.
The sign $\epsilon\in\{\pm1\}$ depends only on the conventions for the direction of loops and for Poincar\'e duality, and not on $M$, $X$, $H$ and $\gamma$.
\end{lemma}

\begin{proof}
The idea is to describe the motion of the Hecke point by gluing line bundles along $E$.
For $n=1$, the Hecke functors are translations, and $\coev_*$ and $\ev_*$ are inverse to each other.
As in \cref{subsec:opening}, we fix $z\in E$ and let the point $y$ of the first argument move.

\emph{Gluing.}
For $Z=X$ and $Z=H$, the stack $\cB_1(Z)$ has the homotopy type of $\Map(Z,BU(1))$, and $k_Z$ is the restriction to $E$.
This is shown in the proof of \cref{prop:rank-one}, for $Z=N$ with \cref{lem:real-line-bundles}.
So $H^\bullet\pair{\Hk_y\bS_X}{\Hk_z\bS_H}$ is the homology of the space $\mathcal W_y$ of triples $(\cL_X,\cL_H,\psi)$.
Here, $\cL_X$ and $\cL_H$ are line bundles on $X$ and on $H$, and $\psi$ is an isomorphism $\cL_X|_E(z-y)\simeq\cL_H|_E$.
We regard a collar of $E$ in $M$ as $E\times[0,1]$, where $[0,1]$ has the direction from $X$ to $H$.
Up to homotopy, $\psi$ is a line bundle on the collar with the restrictions $\cL_X|_E(z-y)$ at $E\times\{0\}$ and $\cL_H|_E$ at $E\times\{1\}$.
For $y=z$, a triple is a line bundle on $M$, and $\mathcal W_z=\Map(M,BU(1))$.
This gives the isomorphism of \cref{prop:rank-one}.
The class $t$ is the first Chern class of the fiber of $\cL_X$ at $y$, so that $D_{1,k}=x^k$.

The space $\Map(M,BU(1))$ acts on every $\mathcal W_y$ by the tensor product.
This action commutes with the transport of $y$ and, for $X=N$, with the exchange.
The exchange is the tensor product with a line bundle with a hermitian form.
In the coordinates $(\eta,\zeta)$ of \cref{lem:real-line-bundles}, it rotates the two circles of $\cB_1(N)$ or exchanges them by a rotation in $\eta$, and it is the identity on the automorphism groups $U(1)$.
So it preserves the orientations that we chose for \cref{prop:rank-one}, and it acts on the homology without a further sign.
So the self-map of $\mathcal W_z$ that is given by $\gamma$ is the tensor product with one line bundle on $M$, the image of the trivial one.
It remains to find the class of this line bundle in $H_1(M;\Z)$.

\emph{The transport along a path.}
Let $\varrho\colon[0,1]\to E$ be a path with $\varrho(0)=z$.
We transport the trivial triple along $\varrho$.
At the time $u\in[0,1]$, we take the trivial bundles on $X$ and on $H$ and the line bundle on the collar whose restriction to $E\times\{\theta\}$ is
\[
\cO\bigl(z-\varrho(u(1-\theta))\bigr).
\]
At $\theta=0$, this is $\cO(z-\varrho(u))$, and at $\theta=1$, it is trivial.
So we obtain a triple in $\mathcal W_{\varrho(u)}$ that depends continuously on $u$, and it is trivial for $u=0$.
For $u=1$, the section $1$ of the line bundle on the collar has the divisor
\[
\mathsf C_\varrho=\{z\}\times[0,1]-\bigl\{(\varrho(1-\theta),\theta)\bigm|0\le\theta\le1\bigr\},
\]
where both paths have the direction of the collar.
The boundary of $\mathsf C_\varrho$ is $(\varrho(1),0)-(z,0)$, and it lies at the end of $X$.
The projection of $\mathsf C_\varrho$ to $E$ is the path $\varrho$ up to the constant path, because the second path runs through $\varrho$ in the opposite direction.
The section $1$ trivializes the line bundle outside of the support of $\mathsf C_\varrho$.
Its relative class is given by the multiplicities of the two paths, also if they intersect.
\Cref{fig:collar} shows $\mathsf C_\varrho$ for a path from $z$ to $\tau z$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
\fill[gray!12] (-2.6,-0.5) rectangle (0,2.5);
\fill[gray!12] (6,-0.5) rectangle (7.6,2.5);
\draw[gray] (0,-0.5)--(0,2.5) (6,-0.5)--(6,2.5);
\draw[thick,->] (0,0.3)--(3.1,0.3);
\draw[thick] (3.1,0.3)--(6,0.3);
\draw[thick,->] (6,0.3) to[out=180,in=-25] (3,1.15);
\draw[thick] (3,1.15) to[out=155,in=0] (0,1.8);
\draw[thick,dashed,->] (0,1.8) to[out=180,in=90] (-1.1,1.05);
\draw[thick,dashed] (-1.1,1.05) to[out=-90,in=180] (0,0.3);
\fill (0,0.3) circle (1.6pt) (0,1.8) circle (1.6pt) (6,0.3) circle (1.6pt);
\node[below left] at (0,0.3) {$z$};
\node[above left] at (0,1.8) {$\tau z$};
\node[below right] at (6,0.3) {$z$};
\node[left] at (-1.1,1.05) {$I$};
\node[below] at (3,0.25) {$\{z\}\times[0,1]$};
\node[above] at (3.5,1.25) {$(\varrho(1-\theta),\theta)$};
\node at (-1.9,2.2) {$N$};
\node at (6.8,2.2) {$H$};
\node at (3,2.2) {$E\times[0,1]$};
\node[below] at (0,-0.5) {$\theta=0$};
\node[below] at (6,-0.5) {$\theta=1$};
\end{tikzpicture}
\caption{The cycle $\mathsf C_\varrho+I$ in the proof of \cref{lem:rank-one-operators}, for $X=N$ and a path $\varrho$ from $z$ to $\tau z$. The collar $E\times[0,1]$ is drawn with $E$ in the vertical direction. The chain $\mathsf C_\varrho$ (solid) has its boundary at the end of $N$, where the interval $I$ (dashed) closes it. The arrows show the orientation of the cycle.}
\label{fig:collar}
\end{figure}

\emph{Loops in $E$.}
Let $\varrho$ represent $\gamma\in\pi_1(E)$.
Then the section $1$ trivializes the line bundle on the collar at both ends, and it extends by the trivial sections on $X$ and $H$.
So the class of the resulting line bundle on $M$ is Poincar\'e dual to the cycle $\mathsf C_\varrho$, whose class is $[\gamma]$.
This holds up to a universal sign that depends only on the orientations of $E$ and of the collar and on the direction of loops.
By the choice of the orientation of $M$, the sign is the same for all $M$.

\emph{The exchange.}
Let $X=N$, and let $\gamma\in\pi_1(N)$ be an element that is not in $\pi_1(E)$.
It is represented by a path $\varrho$ in $E$ from $z$ to $\tau z$, followed by the fiber $I$ of the interval bundle from $\tau z$ to $z$.
Indeed, the projection of $N$ to the Klein bottle maps $I$ to a point and $\varrho$ to a loop of the class $\gamma$.

The transport along $\varrho$ gives the trivial bundles on $N$ and $H$ and the line bundle $\cO(z-\varrho(1-\theta))$ on the collar.
The exchange at $\tau z$ then replaces the trivial bundle on $N$ by the line bundle $\cL_I=\cO(z-\tau z)$ with a hermitian form.
Its restriction to $E$ agrees with the line bundle on the collar at $\theta=0$, as it has to be for a triple in $\mathcal W_z$.

We describe the line bundle on $N$ that corresponds to $\cL_I$ under \cref{lem:real-line-bundles}.
Let $(\cL,h)$ be a line bundle with a hermitian form.
There is a hermitian metric on $\cL$ with $\lvert h(v,v')\rvert=\lvert v\rvert\lvert v'\rvert$ for $v\in\cL_y$ and $v'\in\cL_{\tau y}$.
Every metric has this property after the multiplication by a suitable positive function.
The logarithms of these metrics form an affine space, so the choice does not matter up to homotopy.
The formula $h(v,v')=\langle v,\tilde\tau v'\rangle$ now defines a unitary isomorphism $\tilde\tau\colon\cL_{\tau y}\to\cL_y$ with $\tilde\tau^2=1$.
It descends $\cL$ to a line bundle on the Klein bottle, and hence to a line bundle on $N$.
For a unitary character of $\pi_1(N)$ with its flat metric, this is the original line bundle by the construction in \cref{subsec:real-stack}.

For $\cL_I$, the section $1$ is meromorphic with the divisor $z-\tau z$, and $h(1,1)=1$ outside of $z$ and $\tau z$.
So if we divide the section $1$ by its norm, then $\tilde\tau$ preserves it.
Hence it descends, and it trivializes the line bundle on $N\smallsetminus I$.
The relative class of this line bundle lies in $H^2(N,N\smallsetminus I;\Z)\simeq\Z$, which is generated by the dual class of $I$.
This group maps injectively to $H^2(E,E\smallsetminus\{z,\tau z\};\Z)\simeq\Z^2$, where the class is given by the orders of the divisor at the two points.
These orders are $\pm1$, so the relative class is dual to $I$ with the coefficient $1$ or $-1$.

The sections $1$ on $N$ and on the collar agree at $\theta=0$, and the section on the collar extends by the trivial section on $H$.
So the class of the line bundle on $M$ is dual to the sum of $\mathsf C_\varrho$ and $\pm I$, with the same universal sign as for loops in $E$.
This sum is closed.
The boundary of $\mathsf C_\varrho$ is $(\tau z,0)-(z,0)$, and $I$ runs from $\tau z$ to $z$.
Hence the coefficient of $I$ is $1$.
The cycle $\mathsf C_\varrho+I$ is homologous to $\varrho$ followed by $I$, and its class is $[\gamma]$.
\end{proof}

The relation $(\gamma_1)^2=(\gamma^2)_1$ alone would determine the translation by $\epsilon[\gamma]$ only up to elements of order two.
Therefore the proof describes the line bundle on $N$ and not only its restriction to $E$.

\subsection{The generators}\label{subsec:generators}
We now decompose the generators by the irreducible representations $U$ of $\pi_1(M)$.

\begin{lemma}\label{lem:generator-characters}
Let $M$ be a lens space or a prism manifold.
Then $\Vaut_1(M)=\bigoplus_\chi P_\chi$, where $\chi$ runs over the characters of $\pi_1(M)$, and there are isomorphisms $P_\chi\simeq\C[x]^\vee$ under which $D_{\gamma,k}$ is $\chi(\gamma)$ times the transpose of the multiplication by $x^k$ for all $\gamma\in\pi_1(X)$ and $k\ge0$.
\end{lemma}

\begin{proof}
This follows from \cref{lem:rank-one-operators} and \eqref{eq:rank-one-group}, since $\C[H_1(M;\Z)]$ is the sum of the lines of the characters, and $H_\bullet(BU(1);\C)=\C[x]^\vee$.
\end{proof}

For a prism manifold, we also need the representations of dimension two.
A character $\chi$ of $\pi_1(E)$ has a conjugate $\chi^\tau(\gamma)=\chi(a\gamma a^{-1})$, with the values $\chi(a^2)$ at $a^2$ and $\chi(b)^{-1}$ at $b$.
Let $\Ind(\chi)$ be the induced representation of $\pi_1(N)$ of dimension two, which should not be confused with the sheaves $\Ind(\cM)$.

\begin{lemma}\label{lem:irreducible}
Let $M=M_{r,s}$, and let $\overline\Delta$ be the quotient of $\pi_1(E)$ by the subgroup generated by $a^{2r}b^s$ and $a^{2r}b^{-s}$.
The group $\pi_1(M)$ has $4\lvert r\rvert$ characters.
Its other irreducible representations are the representations $\Ind(\chi)$ for the characters $\chi$ of $\overline\Delta$ with $\chi^\tau\ne\chi$.
They have the dimension two, $\Ind(\chi)\simeq\Ind(\chi')$ if and only if $\chi'\in\{\chi,\chi^\tau\}$, and their number is $\lvert r\rvert(\lvert s\rvert-1)$.
\end{lemma}

\begin{proof}
The normal subgroup of $\pi_1(N)$ generated by $a^{2r}b^s$ is the subgroup in the statement, since conjugation by $a$ inverts $b$.
So $\overline\Delta$ is a subgroup of index two in $\pi_1(M)$.
Its order is $2\lvert rs\rvert$, since the two generators of the subgroup have the determinant $-2rs$ in the basis $a^2,b$.
A character of $\overline\Delta$ that is fixed by $\chi\mapsto\chi^\tau$ extends in exactly two ways to $\pi_1(M)$.
The other characters form orbits with two elements, and every orbit induces one irreducible representation of dimension two.
By Clifford theory, there are no other irreducible representations.
A character of $\overline\Delta$ is fixed if and only if its value at $b$ is $\pm1$, and for each sign, there are $\lvert r\rvert$ possible values at $a^2$.
Hence $2\lvert r\rvert$ characters are fixed, and the others form $\frac12(2\lvert rs\rvert-2\lvert r\rvert)$ orbits.
\end{proof}

\begin{proposition}\label{prop:generator-pairs}
Let $M$ be a prism manifold.
For every irreducible representation $U$ of $\pi_1(M)$ of dimension two, let $P_U\subset\Vaut_2(M)$ be the joint generalized eigenspace of the operators $D_{\gamma,0}$, $\gamma\in\pi_1(E)$, for the eigenvalues $\tr_U(\gamma)$.
Then the map $\bigoplus_UP_U\to V'$ is an isomorphism.
There are isomorphisms $P_U\simeq\C[x]^\vee$ under which $D_{\gamma,k}$ is $\tr_U(\gamma)$ times the transpose of the multiplication by $x^k$ for all $\gamma\in\pi_1(N)$ and $k\ge0$.
\end{proposition}

\begin{proof}
\emph{The quotient $V'$.}
We write $w=(1\,2)$.
On $T_w$, we have $\alpha_1=\alpha_2$ and $\beta_1\beta_2=1$.
By \cref{prop:strata}, $\overline{\sfQ}^{(2)}_w=\C[\overline\Delta]\otimes\C[x]^\vee$ with $x_1=x_2=x$.
Here, $\alpha_1$ corresponds to $a^2$ and $\beta_1$ to $b$.
So it is the direct sum of spaces $\C[x]^\vee$ over the characters $\chi$ of $\overline\Delta$, where $\gamma_1=\chi(\gamma)$ and $\gamma_2=\chi^\tau(\gamma)$ for $\gamma\in\pi_1(E)$.
By \cref{prop:signs}, the exchange of the two elements of the pair maps the summand of $\chi$ to that of $\chi^\tau$, with the sign $-1$.
If $\chi^\tau=\chi$, then it acts by $-1$, and there are no invariants.
So by \cref{lem:irreducible}, $V'$ is the direct sum of spaces $P'_U\simeq\C[x]^\vee$, one for every $U=\Ind(\chi)$.

\emph{The operators on $V'$.}
For $\gamma\in\pi_1(E)$, \cref{thm:torus-loops} shows that $D_{\gamma,k}$ acts on $P'_U$ by $\chi(\gamma)+\chi^\tau(\gamma)=\tr_U(\gamma)$ times the transpose of $x^k$.
Let $\gamma\notin\pi_1(E)$.
By \cref{lem:pairs-vanish}, $D_{\gamma,k}$ is zero on $\sfQ^{(2)}_{\mathrm{gen}}[w]$, and hence on $\sfQ^{(2)}_w=F_1\sfQ^{(2)}/F_0\sfQ^{(2)}$ and on $V'$.
Since $\tr_U(\gamma)=0$, the formula also holds in this case.

\emph{The lift.}
In every degree, $\overline{\sfQ}^{(2)}$ is the direct sum of its generalized eigenspaces for $\sfA$, which are stable under all $D_{\gamma,k}$.
If $\chi^\tau\ne\chi$, then the eigenspace for $(\chi,\chi^\tau)$ meets $F_0\overline{\sfQ}^{(2)}$ only in zero, because $\beta_1=\pm1$ on $T_1$.
So the invariants of $S_2$ in the sum of the eigenspaces for $(\chi,\chi^\tau)$ and $(\chi^\tau,\chi)$ are mapped isomorphically to $P'_U$.
This subspace is $P_U$.
Indeed, for $\gamma\in\pi_1(E)$, $D_{\gamma,0}$ acts on the eigenspace for $(\nu_1,\nu_2)$ with the eigenvalue $\nu_1(\gamma)+\nu_2(\gamma)$, and this function of $\gamma$ determines $\{\nu_1,\nu_2\}$.
\end{proof}

\Cref{tab:fixed-pair} compares the contributions of a fixed point and of a pair.

\begin{table}[tb]
\centering
\caption{The contributions of a fixed point $i$ and of a pair $i<j$ of an involution $w$ to $\Vaut_n(M_{r,s})$.}
\label{tab:fixed-pair}
\small
\begin{tabular}{@{}lll@{}}
\toprule
 & Fixed point $i$ & Pair $i<j$\\
\midrule
line bundles & $\cL_i\simeq\cL_i^\sigma$ & $\cL_j\simeq\cL_i^\sigma$\\
factor of $\cB_w$ & $\cB_1(N)$ & $\Pic^0(E)$\\
equations of $T_w$ & $\beta_i=\pm1$ & $\alpha_i=\alpha_j$, $\beta_i\beta_j=1$\\
Chern classes & $x_i$ & $x_i=x_j$\\
sign of the exchange of $i$ and $j$ & & $-1$\\
generators & $\Vaut_1(M)$ & $V'$\\
their dimension in degree zero & $4\lvert r\rvert$ & $\lvert r\rvert(\lvert s\rvert-1)$\\
representations of $\pi_1(M_{r,s})$ & characters & irreducible, of dimension two\\
\bottomrule
\end{tabular}
\end{table}

\begin{example}\label{ex:quaternion-summary}
For $M=S^3/Q_8$, \cref{ex:quaternion-strata,ex:quaternion-product,ex:quaternion-operators} give the full description of $\Vaut_2(M)$ in degree zero in \cref{tab:quaternion}, where $e^U_0$ is a nonzero vector of degree zero in $P_U$.
In all degrees, $\Vaut_1(M)$ is the sum of four copies of $\C[x]^\vee$, and $V'$ is one copy.
\end{example}

\begin{table}[tb]
\centering
\caption{The space $\Vaut_2(S^3/Q_8)$ in degree zero. Here, $\psi$ and $\psi'$ are different characters of $Q_8$, and the last three columns contain the eigenvalues of the operators.}
\label{tab:quaternion}
\small
\begin{tabular}{@{}llcccc@{}}
\toprule
Vectors & $\rho$ & Number & $D_{a^2,0}$ & $D_{a,0}$ & $D_{b,0}$\\
\midrule
$e^\psi_0\cdot e^\psi_0$ & $\psi\oplus\psi$ & $4$ & $2$ & $2\psi(a)$ & $2\psi(b)$\\
$e^\psi_0\cdot e^{\psi'}_0$ & $\psi\oplus\psi'$ & $6$ & $2$ & $\psi(a)+\psi'(a)$ & $\psi(b)+\psi'(b)$\\
$e^U_0$ & $U$ & $1$ & $-2$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of the comparison}\label{subsec:comparison-proof}
We collect the results in the following form.

\begin{theorem}\label{thm:structure}
Let $M=X\cup_EH$ be a lens space or a prism manifold.
Then $\Vaut_\bullet(M)$ is the symmetric algebra of $\bigoplus_UP_U$, where $U$ runs over the irreducible representations of $\pi_1(M)$ and $P_U\simeq\C[x]^\vee$ is in rank $\dim U$.
For $\gamma\in\pi_1(X)$ and $k\ge0$, the operator $D_{\gamma,k}$ is the derivation that acts on $P_U$ by $\tr_U(\gamma)$ times the transpose of the multiplication by $x^k$.
\end{theorem}

\begin{proof}
The theorem follows from \cref{thm:free} with the section given by \cref{prop:generator-pairs}, from \cref{lem:generator-characters,prop:generator-pairs,thm:product-rule}, and for lens spaces from $\Vaut_\bullet(M)=\Sym(\Vaut_1(M))$.
\end{proof}

\begin{proof}[Proof of \cref{thm:comparison}]
\emph{Existence.}
By \cref{thm:structure,prop:spectral-algebra}, both sides are symmetric algebras with one generating space $\C[x]^\vee$ for every $U$, in the same rank.
The operators $D_{\gamma,k}$ and the operators of $\tr(\rho(\gamma)\xi^k)$ are derivations, and they are given by the same formula on the generators.
So the isomorphisms $P_U\simeq\C[x]^\vee=\cR_U^\vee$ extend to an isomorphism $\Theta$ with the required properties.

\emph{Uniqueness.}
Let $\Theta'$ be another isomorphism of algebras that preserves the rank and the degree and is compatible with all $D_{\gamma,0}$ and with $D_{1,1}$.
The automorphism $\Phi=\Theta'\Theta^{-1}$ of $\Vspec_\bullet(M)$ commutes with the operators of $\tr\rho(\gamma)$, which act on $\cR_\rho^\vee$ by these numbers.
Different representations $\rho$ have different traces, so that $\Phi$ preserves every $\cR_\rho^\vee$, in particular $\cR_U^\vee=\C[x]^\vee$.
This space has the dimension one in each of the degrees $0,-2,-4,\dots$.
The operator of $\tr(\xi)$ acts on it by $\dim U$ times the transpose of $x$, which is an isomorphism from the degree $-2j$ to the degree $-2j+2$ for $j\ge1$.
Since $\Phi$ commutes with it, $\Phi$ is a scalar $c_U$ on $\cR_U^\vee$.
As $\Phi$ is multiplicative, it is $\prod_Uc_U^{m_U}$ on $\cR_\rho^\vee$ for $\rho=\bigoplus_UU^{m_U}$.
Conversely, every family $(c_U)$ of nonzero numbers defines such an automorphism, and it commutes with all operators.
\end{proof}

The theorem has a version for a single rank, which we use in \cref{sec:knots}.

\begin{corollary}\label{cor:fixed-rank}
Let $n\ge1$.
The restriction of $\Theta$ to rank $n$ is an isomorphism $\Vaut_n(M)\simeq\Vspec_n(M)$ that carries $D_{\gamma,k}$ to the operator of $\tr(\rho(\gamma)\xi^k)$.
An isomorphism of graded vector spaces with this property is unique up to multiplication by an invertible function on the finite set of isomorphism classes of representations $\rho$ of $\pi_1(M)$ of dimension $n$.
\end{corollary}

\begin{proof}
By \cref{prop:spectral}, we have to determine the graded automorphisms of $\cR_n(M)$ that commute with the multiplications by all $\tr(\rho(\gamma)\xi^k)$.
These functions generate $\cR_n(M)$ by \cref{lem:ring}.
So such an automorphism is the multiplication by a unit of degree zero in $\prod_\rho\cR_\rho$, and the part of degree zero of this ring consists of the functions of $\rho$.
\end{proof}

\subsection{A normalization}\label{subsec:normalization}
To remove the scalars $c_U$, one has to choose a nonzero vector of degree zero in every $P_U$.
It is enough to choose one class in rank one and one class in rank two.

In rank one, let $v_1\in\Vaut_1(M)=H_\bullet(\Map(M,BU(1));\C)$ be the class of a point in the component of the trivial line bundle.
It is the unit of $\C[H_1(M;\Z)]$, so its component in every $P_\chi$ is not zero.

In rank two, let $M$ be a prism manifold.
We use the universal coefficients, before the meridian of $H$ is filled.
By \cref{prop:strata}, the part of degree zero of $\sfQ^{(2)}_{(1\,2)}$ is $\C[\alpha^{\pm1},\beta^{\pm1}]$ with $\alpha=\alpha_1=\alpha_2$ and $\beta=\beta_1=\beta_2^{-1}$.
Here, we orient $\Pic^0(E)$ and $\C^\times$ by their complex structures, and we use the trivialization of $\ori_{12}$ in \cref{lem:orientation}.
The exchange acts by $f(\alpha,\beta)\mapsto-f(\alpha,\beta^{-1})$ by \cref{prop:signs}.
So the invariants are the functions that are alternating under $\beta\mapsto\beta^{-1}$.

\begin{proposition}\label{prop:normalization}
The alternating functions are a free module of rank one over $\C[\alpha^{\pm1},\beta+\beta^{-1}]$.
Up to a scalar, $\beta-\beta^{-1}$ is the only generator that is invariant under the inversion of $E$.
Let $v_2'\in V'$ be the class of $\frac12(\beta-\beta^{-1})$.
It does not change if $b$ is replaced by $b^{-1}$, and its component in $P'_U$ is not zero for every $U$ of dimension two.
\end{proposition}

\begin{proof}
An alternating function is a combination of the functions $\beta^j-\beta^{-j}$ with $j\ge1$ over $\C[\alpha^{\pm1}]$, and these are multiples of $\beta-\beta^{-1}$ by symmetric functions.
This proves the first statement.
The units of $\C[\alpha^{\pm1},\beta+\beta^{-1}]$ are the functions $c\alpha^j$ with $c\in\C^\times$.
So the generators are the functions $c\alpha^j(\beta-\beta^{-1})$.

The inversion of $E$ inverts $\alpha$ and $\beta$.
We choose the coordinate such that $\tau(z)=\bar z+\frac12$, which commutes with $z\mapsto-z$ modulo the lattice.
On $\Pic^0(E)$, the inversion preserves the complex orientation, and it fixes the scalar automorphisms of line bundles.
It identifies the complexes $R\Gamma_{\RP}(\cL_1\otimes\cL_2^{-1})$ for a pair and for its image, so it preserves the canonical trivialization of $\ori_{12}$ on the locus where they are acyclic.
Since it maps $\zeta$ to $\zeta^{-1}$, it changes the sign of the trivialization in \cref{lem:orientation}.
Hence it maps $f(\alpha,\beta)$ to $-f(\alpha^{-1},\beta^{-1})$, and $c\alpha^j(\beta-\beta^{-1})$ is invariant if and only if $j=0$.

If $b$ is replaced by $b^{-1}$, then $\beta$ is replaced by $\beta^{-1}$, and the trivialization of $\ori_{12}$ changes its sign.
So the class of $\frac12(\beta-\beta^{-1})$ does not change.
Its component at $\chi$ is $\frac12(\chi(b)-\chi(b)^{-1})$, which is not zero if $\chi^\tau\ne\chi$.
\end{proof}

Let $v_2\in\bigoplus_UP_U\subset\Vaut_2(M)$ be the lift of $v_2'$ given by \cref{prop:generator-pairs}, and let $v_2=0$ for lens spaces.
Let $1_U\in\cR_U^\vee$ be the linear form on $\cR_U=\C[x]$ with the value $f(0)$ at $f$.

\begin{corollary}\label{cor:normalized}
There is exactly one isomorphism $\Theta$ as in \cref{thm:comparison} with
\[
\Theta(v_1)=\sum_{\dim U=1}1_U\qquad\text{and}\qquad\Theta(v_2)=\sum_{\dim U=2}1_U .
\]
\end{corollary}

\begin{proof}
By the uniqueness in \cref{thm:comparison}, $\Theta$ is determined by one nonzero vector of degree zero in every $P_U$, and these vectors can be prescribed.
The components of $v_1$ and $v_2$ in the $P_U$ are such vectors.
\end{proof}

The classes $v_1$ and $v_2$ are defined by the cut $M=X\cup_EH$.
The scale of $v_2$ is a convention.
We compare these classes for different cuts of one manifold in \cref{subsec:three-cuts}.

\subsection{Families of line bundles}\label{subsec:twists}
By \cref{thm:structure}, the algebra $\Vaut_\bullet(M)$ has generators in all degrees $0,-2,-4,\dots$.
We show that the tensor product with a family of line bundles generates all of them from degree zero.

Let $S^2$ be the sphere, let $\ell$ be a line bundle on $S^2$ whose Chern class $u$ generates $H^2(S^2;\Z)$, and fix a hermitian metric on $\ell$.
The tensor product with $\ell^{-1}$ is an automorphism $T$ over $S^2$ of the stacks $S^2\times\Fl_n(X)$.
For $X=N$, it maps a form $h$ to its tensor product with the metric.
The local system $\cM_{\sfA}$ is pulled back from the torus of the holonomies, which do not change.
So $T$ acts on $H^\bullet(S^2;\C)\otimes\sfQ$ by pull-back.
It is linear over $H^\bullet(S^2;\C)$, and it is the identity at a point of $S^2$.
Hence there is a unique map $L\colon\sfQ\to\sfQ$ of degree $-2$ with
\[
T^*(1\otimes m)=1\otimes m+u\otimes L(m).
\]

\begin{proposition}\label{prop:twist}
The following statements hold for all $n$, $\gamma\in\pi_1(X)$ and $k\ge0$.
\begin{enumerate}
\item\label{it:twist-linear} The map $L$ commutes with $\sfA$ and with $S_n$, so that it acts on $\Vaut_n(M)$.
\item\label{it:twist-derivation} It is a derivation of $\Vaut_\bullet(M)$.
\item\label{it:twist-commutator} We have $[D_{\gamma,k},L]=k\,D_{\gamma,k-1}$, where the right side is zero for $k=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:twist-linear} The ring $\sfA$ acts on the coefficients.
On the flags whose subquotients are pairwise not isomorphic, the change of the order commutes with the tensor product.
These flags suffice by \cref{lem:regular-part} and by the proof of \cref{lem:solid-universal}.

\ref{it:twist-derivation} The tensor product commutes with the concatenation.
So $T^*j_{n_1,n_2}(m_1\otimes m_2)=j_{n_1,n_2}(T^*m_1\otimes T^*m_2)$, and we compare the coefficients of $u$, using that $u^2=0$.

\ref{it:twist-commutator} The line $(\cL_i)_y$ is replaced by $(\cL_i)_y\otimes\ell^{-1}$, so that $T^*x_i=x_i-u$.
The coefficients of $u$ in $T^*(x_im)=(x_i-u)T^*m$ give
\begin{equation}\label{eq:weyl}
[x_i,L]=1 .
\end{equation}
For $\gamma\in\pi_1(E)$, the claim follows from \cref{thm:torus-loops}.

Let $X=N$ and $\gamma\notin\pi_1(E)$.
We first consider $n=1$.
Then $D_{\gamma,k}=D_{\gamma,0}\,x^k$, and $D_{\gamma,0}$ commutes with $x$, because $\gamma$ commutes with $t$.
By \cref{prop:strata}, $\sfQ^{(1)}=W\otimes\C[x]^\vee$ with a space $W$ in degree zero.
Let $e_j$ be the basis of $\C[x]^\vee$ that is dual to the basis $x^j$.
Since $x$ maps $W\otimes e_j$ isomorphically to $W\otimes e_{j-1}$ for $j\ge1$, the operator $D_{\gamma,0}$ acts on $W\otimes e_j$ by the same endomorphism of $W$ for all $j$.
By \eqref{eq:weyl} and induction, $L(m\otimes e_j)=(j+1)\,m\otimes e_{j+1}$.
So $[D_{\gamma,0},L]=0$, and the claim follows for $n=1$.

For $n\ge2$, let $\Xi_k=[D_{\gamma,k},L]-k\,D_{\gamma,k-1}$.
The commutator of two maps that satisfy the product rule for the concatenation also satisfies it, and so does $\Xi_k$.
It is linear over $\sfA$ and commutes with $S_n$.
It is zero for $n=1$.
For $n=2$, it is zero on $\sfQ^{(2)}_{\mathrm{gen}}[(1\,2)]$, because all $D_{\gamma,k}$ are zero there by \cref{lem:pairs-vanish}, and $L$ preserves this summand.
By \eqref{eq:generic-parts} and \cref{prop:concatenation}, every $\sfQ^{(n)}_{\mathrm{gen}}[w]$ is the image under a permutation of an iterated concatenation of spaces $\sfQ^{(1)}_{\mathrm{gen}}$ and $\sfQ^{(2)}_{\mathrm{gen}}[(1\,2)]$.
Hence $\Xi_k=0$ on $\sfQ^{(n)}$.
\end{proof}

On the spectral side, let $\partial$ be the derivation of $\cR_n(M)$ that differentiates a function of $(\rho,\xi)$ in the direction of $\xi\mapsto\xi+c\cdot1$.
It has the degree $-2$, and on $\cR_\rho$, it is $\sum_{U,i}\partial/\partial x_{U,i}$.

\begin{corollary}\label{cor:degree-zero-generation}
Every isomorphism $\Theta$ as in \cref{thm:comparison} carries $L$ to the transpose of $\partial$.
The algebra $\Vaut_\bullet(M)$ with the operator $L$ is generated by one vector of degree zero in every $P_U$.
\end{corollary}

\begin{proof}
Since $\partial$ is compatible with the restriction \eqref{eq:block-restriction} to direct sums, its transpose $L'$ is a derivation.
For $f=\tr(\rho(\gamma)\xi^k)$, we have $\partial f=k\tr(\rho(\gamma)\xi^{k-1})$, so the transposes satisfy the relation in \cref{prop:twist}\ref{it:twist-commutator}.

By the case $k=0$ of this relation, $L$ preserves the joint eigenspaces of the $D_{\gamma,0}$, in particular $P_U$.
Let $e_j$ be the basis of $P_U\simeq\C[x]^\vee$ dual to the basis $x^j$.
Then $D_{1,1}e_j=(\dim U)\,e_{j-1}$ with $e_{-1}=0$.
Write $Le_j=c_je_{j+1}$ and $c_{-1}=0$.
The relation $[D_{1,1},L]=D_{1,0}=\dim U$ gives $c_j-c_{j-1}=1$, and hence $c_j=j+1$.
So $L$ is determined on the generators, and the same calculation holds for $L'$.
This proves the first statement.
The second one follows, since $e_j=L^je_0/j!$.
\end{proof}
\section{Other representations}\label{sec:representations}

So far, we have only used the Hecke functor of the standard representation $\St$ of $\GL_n$.
In this section, we define the operator $D^W_\gamma$ along a knot for every finite-dimensional representation $W$ of $\GL_n$, and we show that the comparison carries it to the function $\rho\mapsto\tr_W\rho(\gamma)$, as in \cref{conj:classical}.
For $\gamma\in\pi_1(E)$, the monodromy of the Hecke functor of $W$ defines the operator.
For knots in the interior of $N$, we construct the action of $\pi_1(N)$ for $W$ from that for $\St$, by letting several points move.
We use the notation of \cref{sec:interior}, including the conventions for maps of sheaves.

\subsection{Two points}\label{subsec:two-points}

We first show that two points can be moved independently.
Fix $y\in E$, and let $c\colon\Hk_y\Hk_y\to\Hk_y\Hk_y$ be the symmetry of $\St\otimes\St$.
So $c^2=1$.
For an endomorphism $\psi$ of $\Hk_y\bS_N$, the endomorphism $\Hk_y(\psi)$ of $\Hk_y\Hk_y\bS_N$ acts through the inner functor, and $c\,\Hk_y(\psi)\,c$ acts through the outer one.

\begin{lemma}\label{lem:two-points}
With the notation of \cref{subsec:two-points}, for all $\psi_1,\psi_2\in\C[\pi_1(N)][t]$, the endomorphisms $\Hk_y(\psi_2)$ and $c\,\Hk_y(\psi_1)\,c$ of $\Hk_y\Hk_y\bS_N$ commute.
\end{lemma}

\begin{proof}
We replace the double point $(y,y)$ by two different points, where the two functors can be interchanged.
Since $\Hk_y(\psi_2)$ and $c\,\Hk_y(\psi_1)\,c$ are linear and multiplicative in $\psi_2$ and $\psi_1$, we may assume that each of the two elements is $t$ or an element of $\pi_1(N)$.

\emph{Different points.}
For $z_1,z_2\in E$, put $\bS_N(z_1,z_2)=\Hk_{z_1}\Hk_{z_2}\bS_N$.
By \cref{lem:projection-families} for products of disks, these objects form a local system on all of $E^2$, including the points with $z_1=z_2$.
For $z_1\ne z_2$, a modification at $z_1$ and a modification at $z_2$ can be made in either order.
Hence there is a natural isomorphism $s\colon\Hk_{z_1}\Hk_{z_2}\simeq\Hk_{z_2}\Hk_{z_1}$ with $s^2=1$.
It commutes with the transport on the set of pairs with $z_1\ne z_2$.

Let $z_1\ne z_2$ be points in a small disk around $y$ that does not meet its image under $\tau$.
Consider the transport from $(y,y)$ to $(z_1,z_2)$, followed by $s$ and by the transport from $(z_2,z_1)$ to $(y,y)$.
By \ref{in:satake}, this composite is $c$ up to the sign $(-1)^{n-1}$.
The sign comes from the shift of the kernel of $\St$, and it cancels in $c\,\Hk_y(\psi_1)\,c$.
So the transport from $(y,y)$ to $(z_1,z_2)$ carries $\Hk_y(\psi_2)$ to $\Hk_{z_1}(\psi_2)$, and $c\,\Hk_y(\psi_1)\,c$ to $s\,\Hk_{z_2}(\psi_1)\,s$.
Here, the actions of $\psi_2$ on $\Hk_{z_2}\bS_N$ and of $\psi_1$ on $\Hk_{z_1}\bS_N$ are transported from $y$.

\emph{Elementary maps.}
Now let $(z_1,z_2)$ be any pair with $z_1\notin\{z_2,\tau z_2\}$.
We consider three kinds of maps on $\Hk_{z_2}\bS_N$: the transport of $z_2$ along a path that avoids $z_1$ and $\tau z_1$, the exchange $\alpha_{z_2}$, and $t$.
If $\eta_2$ is one of them, we call $\Hk_{z_1}(\eta_2)$ an inner map.
With the roles of $z_1$ and $z_2$ exchanged, we obtain three kinds of maps on $\Hk_{z_1}\bS_N$.
If $\eta_1$ is one of them, we call $s\,\Hk_{z_2}(\eta_1)\,s$ an outer map.
We claim that every inner map commutes with every outer map.
\begin{enumerate}
\item\label{it:outer-natural} Let $\eta_1$ be a transport or $t$. Since $s$ commutes with the transport and preserves the line of the modification at $z_1$, the outer map of $\eta_1$ is the transport of the functor $\Hk_{z_1}$ or its class $t$. Both are natural transformations of $\Hk_{z_1}$, so they commute with $\Hk_{z_1}(\eta_2)$ for all $\eta_2$.
\item\label{it:inner-natural} Let $\eta_2$ be a transport or $t$. Conjugation with $s$ exchanges the roles of $z_1$ and $z_2$, and the argument of \ref{it:outer-natural} applies.
\item\label{it:both-exchanges} Let $\eta_2=\alpha_{z_2}$ and $\eta_1=\alpha_{z_1}$. The four points $z_1,\tau z_1,z_2,\tau z_2$ are different, because $\tau$ has no fixed points. Let $K=k_{N!}\C$. By \cref{lem:projection-families}, maps from $\bS_N(z_1,z_2)$ to the nilpotent sheaf $\bS_N(\tau z_1,\tau z_2)$ are determined by their composites with $\Hk_{z_1}\Hk_{z_2}K\to\bS_N(z_1,z_2)$. By the construction of $\alpha$ and the naturality of $s$, these composites come from the exchanges on the stack of triples $(\cE,h,\cE'')$, where $\cE''\subset\cE$ has a quotient of length one at $z_1$ and at $z_2$. For $i=1,2$, the exchange at $z_i$ changes $\cE$ only near $z_i$ and $\tau z_i$. So the two exchanges commute.
\end{enumerate}

\emph{Conclusion.}
Let $z_1$ and $z_2$ be two different points of a small disk around $y$ that does not meet its image under $\tau$.
An element $\psi_2\in\pi_1(N)$ acts on $\Hk_{z_2}\bS_N$ by the transport along a path from $z_2$ to $z_2$ or to $\tau z_2$, which is followed by an exchange in the second case.
The end points of the path are different from $z_1$ and $\tau z_1$.
So we can move the path within its homotopy class away from these two points.
Hence $\Hk_{z_1}(\psi_2)$ is a composite of inner maps.
In the same way, we choose for $\psi_1\in\pi_1(N)$ a path of $z_1$ that avoids $z_2$ and $\tau z_2$, and $s\,\Hk_{z_2}(\psi_1)\,s$ is a composite of outer maps.
For $\psi_2=t$ or $\psi_1=t$, the map is an inner or an outer map itself.
The paths end at $(z_1,z_2)$ or at its images under $\tau$ in one or both places, and all these pairs satisfy the condition of the claim.
By the claim, the two composites commute.
\end{proof}

\subsection{Traces}\label{subsec:relations}
Let $\mathrm{Rep}(\GL_n)$ act on a $\C$-linear category with a shift functor, by $\C$-linear functors $F\mapsto V\star F$ that commute with the shift.
All maps of objects are allowed to have even degree.
For a representation $V$ and an object $F$, let $\coev\colon F\to V^*\star V\star F$ and $\ev\colon V^*\star V\star F\to F$ come from the maps $\C\to V^*\otimes V$ and $V^*\otimes V\to\C$.
For an endomorphism $\psi$ of $V\star F$, let
\[
\tr_V(\psi)=\ev\circ(V^*\star\psi)\circ\coev\colon F\to F.
\]
For $V=\St$, this is $\tr_{\Hk}(\psi)$.

\begin{lemma}\label{lem:traces}
With the notation of \cref{subsec:relations}, let $V$ and $W$ be representations of $\GL_n$, and let $F$ be an object.
The following statements hold.
\begin{enumerate}
\item\label{it:tr-natural} For endomorphisms $\psi$ of $V\star F$ and $f$ of $F$, we have $\tr_V(\psi\circ(V\star f))=\tr_V(\psi)\circ f$ and $\tr_V((V\star f)\circ\psi)=f\circ\tr_V(\psi)$.
\item\label{it:tr-conjugation} For an endomorphism $\psi$ of $V\star F$ and an automorphism $g$ of $V$, we have $\tr_V(g\psi g^{-1})=\tr_V(\psi)$. For an endomorphism $\psi$ of $(V\otimes W)\star F=V\star(W\star F)$, we have $\tr_{V\otimes W}(\psi)=\tr_W(\tr_V(\psi))$.
\item\label{it:tr-matrix} If $g$ is an endomorphism of the representation $V\otimes W$, then $\tr_V(g)$ is the action of the partial trace of $g$, which is an endomorphism of $W$.
\item\label{it:tr-symmetry} Let $c_W\colon\St\otimes W\to W\otimes\St$ be the symmetry, and let $\psi$ be an endomorphism of $\St\star F$. Then $\tr_{\St}(c_W^{-1}\circ(W\star\psi)\circ c_W)=W\star\tr_{\St}(\psi)$ as endomorphisms of $W\star F$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:tr-natural} The maps $\coev$ and $\ev$ are natural in $F$.

\ref{it:tr-conjugation} Let $g^*$ be the transpose of $g$ on $V^*$.
Then $\ev\circ(1\otimes g)=\ev\circ(g^*\otimes1)$ and $(1\otimes g^{-1})\circ\coev=((g^*)^{-1}\otimes1)\circ\coev$.
The maps of $V^*$ commute with $V^*\star\psi$ by naturality, and $g^*$ cancels with its inverse.
The second claim holds because the coevaluation and the evaluation of $V\otimes W$ are composites of those of $V$ and $W$.

\ref{it:tr-matrix} All maps in the definition of $\tr_V(g)$ come from $\mathrm{Rep}(\GL_n)$, and there the formula is the definition of the partial trace.

\ref{it:tr-symmetry} Let $c'\colon W\otimes\St^*\otimes\St\to\St^*\otimes\St\otimes W$ be the symmetry that moves $W$ past the other two factors.
The symmetry is natural, and it is the identity for the unit.
Hence $\coev_{W\star F}=c'\circ(W\star\coev_F)$ and $\ev_{W\star F}\circ c'=W\star\ev_F$, where the index is the object to which the map is applied.
Moreover, let $c''$ be the symmetry of $W$ and $\St^*$.
Then $c'=(\St^*\star c_W^{-1})\circ c''$.
As a map of functors, $c''$ commutes with the endomorphism $\psi$ of $\St\star F$.
Therefore
\[
\bigl(\St^*\star(c_W^{-1}(W\star\psi)c_W)\bigr)\circ c'=(\St^*\star c_W^{-1})\circ(\St^*\star W\star\psi)\circ c''=c'\circ(W\star\St^*\star\psi).
\]
We compose with $W\star\coev_F$ on the right and with $\ev_{W\star F}$ on the left.
\end{proof}

\subsection{The operators}\label{subsec:representation-operators}
Let $m\ge1$.
The group $S_m$ acts on $\St^{\otimes m}$, where $\sigma\in S_m$ moves the factor at the place $i$ to the place $\sigma(i)$.
For $\psi\in\C[\pi_1(N)]$, let $\psi^{(m)}=\St^{\otimes(m-1)}\star\psi$ on $\St^{\otimes m}\star\bS_N$, and let $\psi^{(\sigma(m))}=\sigma\psi^{(m)}\sigma^{-1}$ for $\sigma\in S_m$.
This endomorphism depends only on $\sigma(m)$, since a permutation that fixes $m$ acts on the functor $\St^{\otimes(m-1)}$ and commutes with $\psi^{(m)}$ by naturality.
Hence $\sigma\psi^{(i)}\sigma^{-1}=\psi^{(\sigma(i))}$ for all $i$ and $\sigma$.
If $i\ne j$, then $\psi^{(i)}$ and $\psi'^{(j)}$ commute.
Indeed, by conjugation we may assume that $i=m$ and $j=m-1$, and there the claim is \cref{lem:two-points}, applied inside $\St^{\otimes(m-2)}$.

For $\gamma\in\pi_1(N)$, let $\gamma^{[m]}=\gamma^{(1)}\cdots\gamma^{(m)}$.
So $\gamma\mapsto\gamma^{[m]}$ is an action of $\pi_1(N)$ on $\St^{\otimes m}\star\bS_N$ that commutes with $S_m$.
We write $\tr_m$ for the trace over $\St^{\otimes m}$.

\begin{lemma}\label{lem:cycle-traces}
For $\gamma\in\pi_1(N)$ and $\sigma\in S_m$, we have $\tr_m(\gamma^{[m]}\sigma)=\prod_jD_{\gamma^j,0}$, where $j$ runs over the lengths of the cycles of $\sigma$.
\end{lemma}

\begin{proof}
We show more generally that, for $\psi_1,\dots,\psi_m\in\C[\pi_1(N)]$, the trace
\[
\theta=\tr_m\bigl(\psi_1^{(1)}\cdots\psi_m^{(m)}\sigma\bigr)
\]
is the product over the cycles $(i_1\dots i_j)$ of $\sigma^{-1}$ of the traces $T(\psi_{i_1}\cdots\psi_{i_j})$, where $T(\psi)=\tr_{\St}(\psi)$.
We use induction on $m$ and take the trace over the first factor.
By \cref{lem:traces}\ref{it:tr-conjugation}, $\tr_m$ is invariant under conjugation by $S_m$, and $\tr_m=\tr_{m-1}\circ\tr_{\St}$, where $\tr_{\St}$ is the trace over the first factor.
We number the factors of $\St^{\otimes(m-1)}$ that remain by $2,\dots,m$.

First, let $\sigma(1)=1$.
Then $\psi_2^{(2)}\cdots\psi_m^{(m)}\sigma=\St\star\chi$ for the corresponding endomorphism $\chi$ of $\St^{\otimes(m-1)}\star\bS_N$.
By \cref{lem:traces}\ref{it:tr-symmetry} with $W=\St^{\otimes(m-1)}$, the trace of $\psi_1^{(1)}$ over the first factor is $W\star T(\psi_1)$.
Two applications of \cref{lem:traces}\ref{it:tr-natural} give $\theta=T(\psi_1)\circ\tr_{m-1}(\chi)$.

Second, let $\sigma(1)\ne1$, and put $j=\sigma^{-1}(1)$.
Let $(1\,j)$ be the transposition of $1$ and $j$.
Then $\sigma'=\sigma\,(1\,j)$ fixes $1$, and $\sigma'(j)=\sigma(1)$.
Since $\psi_1^{(1)}$ commutes with $\psi_i^{(i)}$ for $i\ge2$ and with $\sigma'$, we have
\[
\psi_1^{(1)}\cdots\psi_m^{(m)}\sigma=\psi_2^{(2)}\cdots\psi_m^{(m)}\sigma'\psi_1^{(1)}(1\,j)=\psi_2^{(2)}\cdots\psi_m^{(m)}\sigma'\,(1\,j)\,\psi_1^{(j)}.
\]
The maps $\psi_2^{(2)}\cdots\psi_m^{(m)}\sigma'$ and $\psi_1^{(j)}$ come from endomorphisms of $\St^{\otimes(m-1)}\star\bS_N$.
The trace of $(1\,j)$ over the first factor is the identity by \cref{lem:traces}\ref{it:tr-matrix}, because this is the partial trace of a transposition.
By \cref{lem:traces}\ref{it:tr-natural}, and since $\sigma'\psi_1^{(j)}=\psi_1^{(\sigma(1))}\sigma'$, we obtain
\[
\theta=\tr_{m-1}\bigl(\psi_2^{(2)}\cdots\psi_m^{(m)}\,\psi_1^{(\sigma(1))}\,\sigma'\bigr).
\]
In this product, we can move $\psi_1^{(\sigma(1))}$ next to $\psi_{\sigma(1)}^{(\sigma(1))}$.
So the right side is the trace for the $m-1$ elements $\psi_2,\dots,\psi_m$ with $\psi_{\sigma(1)}$ replaced by $\psi_{\sigma(1)}\psi_1$, and for the restriction of $\sigma'$ to $\{2,\dots,m\}$.
The cycles of this restriction are the cycles of $\sigma$ with $1$ removed, and $\sigma^{-1}$ maps $\sigma(1)$ to $1$.
This proves the formula by induction.
\end{proof}

For $m=2$, the two ways to order the factors show that the operators $D_{\gamma,0}$ of $\bS_N$ commute and that $D_{\gamma\delta,0}=D_{\delta\gamma,0}$.

Let $\lambda$ be a partition of $m$ with at most $n$ parts, and let $\chi_\lambda$ be the character of the irreducible representation of $S_m$ for $\lambda$.
Let $\varepsilon\in\C[S_m]$ be a primitive idempotent for this representation.
Then $W_\lambda=\varepsilon\,\St^{\otimes m}$ is the irreducible representation of $\GL_n$ with the highest weight $\lambda$, and $\pi_1(N)$ acts on $W_\lambda\star\bS_N=\varepsilon(\St^{\otimes m}\star\bS_N)$ by the restriction of $\gamma^{[m]}$.
For $\gamma\in\pi_1(E)$, this is the monodromy of the Hecke functor of $W_\lambda$, because the transport is compatible with tensor products and natural in the representation by \ref{in:hecke}.
Let $D^{W_\lambda}_\gamma=\tr_{W_\lambda}(\gamma)$ be its trace.
For a lens space and $\gamma\in\pi_1(E)$, we define the operators by the monodromy, and the following statements hold with the same proofs.

\begin{proposition}\label{prop:representations}
We have
\begin{equation}\label{eq:frobenius}
D^{W_\lambda}_\gamma=\frac1{m!}\sum_{\sigma\in S_m}\chi_\lambda(\sigma)\prod_jD_{\gamma^j,0},
\end{equation}
where $j$ runs over the lengths of the cycles of $\sigma$.
The operator $D^{\det}_\gamma$ is invertible.
Every isomorphism $\Theta$ as in \cref{thm:comparison} carries $D^{W_\lambda}_\gamma$ to the multiplication by the function $\rho\mapsto\tr_{W_\lambda}\rho(\gamma)$.
\end{proposition}

\begin{proof}
Since $\varepsilon$ commutes with $\gamma^{[m]}$, we have $D^{W_\lambda}_\gamma=\tr_m(\gamma^{[m]}\varepsilon)$.
By \cref{lem:traces}\ref{it:tr-conjugation}, we can replace $\varepsilon$ by the average of its conjugates under $S_m$.
This average is $\frac1{m!}\sum_\sigma\chi_\lambda(\sigma)\sigma$, because it is central, acts by zero on the other irreducible representations of $S_m$, and has the trace $1$ on that of $\lambda$.
So \eqref{eq:frobenius} follows from \cref{lem:cycle-traces}.

The functor of $\det$ is invertible.
So every automorphism of $\det\star\bS_N$ is $\det\star f$ for a unique automorphism $f$ of $\bS_N$, and its trace is $f$.
Hence $D^{\det}_\gamma$ is invertible.
Since $\pi_1(N)$ acts on $\det\star\bS_N$, we also have $D^{\det}_{\gamma\delta}=D^{\det}_\gamma D^{\det}_\delta$.
The last statement follows from \cref{thm:comparison} and the formula of Frobenius for the characters of $\GL_n$.
\end{proof}

Every irreducible representation of $\GL_n$ is $W_\lambda\otimes\det^{-e}$ for some $\lambda$ and $e\ge0$.
We let $\gamma$ act on $W_\lambda\star\bS_N$ by the composite of its action with $W_\lambda\star(D^{\det}_\gamma)^{-e}$, and we apply the invertible functor of $\det^{-e}$.
This is an action of $\pi_1(N)$ on $(W_\lambda\otimes\det^{-e})\star\bS_N$.
Indeed, $\St\star D_{\gamma,0}$ is the trace of $\gamma^{(1)}$ over an additional factor of $\St\star\St\star\bS_N$ by \cref{lem:traces}\ref{it:tr-symmetry}.
So it commutes with the action of $\pi_1(N)$ on $\St\star\bS_N$ by \cref{lem:two-points} and \cref{lem:traces}\ref{it:tr-natural}.
The same holds on $W_\lambda\star\bS_N$, and $D^{\det}_\gamma$ is a polynomial in the operators $D_{\gamma^j,0}$ by \eqref{eq:frobenius} and multiplicative in $\gamma$.
For $\gamma\in\pi_1(E)$, this action is again the monodromy, because the transport is compatible with tensor products and trivial for $\det\otimes\det^{-1}$.
By \cref{lem:traces}, the trace of this action is $D^{W_\lambda}_\gamma(D^{\det}_\gamma)^{-e}$, and $\Theta$ carries it to the function $\rho\mapsto\tr\rho(\gamma)$ in the representation $W_\lambda\otimes\det^{-e}$.

\emph{The choice of $\lambda$ and $e$.}
If $\lambda$ has $n$ parts, then $W_\lambda\simeq W_{\lambda'}\otimes\det$ for a partition $\lambda'$ of $m-n$.
A primitive idempotent for $\lambda'$ on the first $m-n$ factors and the antisymmetrizer on the last $n$ factors define a copy of $W_\lambda$ in $\St^{\otimes m}$, on which $\gamma^{[m]}$ acts as on $W_{\lambda'}\otimes\det$.
Since $\gamma^{[m]}$ commutes with $S_m$, it acts in the same way on all copies of $W_\lambda$ in $\St^{\otimes m}$.
So the definition does not depend on the choice of $\lambda$ and $e$.

\emph{All representations.}
On the functor of the trivial representation, which is the identity, $\gamma$ acts by the identity.
Let $W$ be a representation of $\GL_n$ of finite dimension.
Then $W=\bigoplus_VV\otimes\Hom_{\GL_n}(V,W)$, where $V$ runs over the irreducible representations.
We let $\gamma$ act on $W\star\bS_N$ by its actions for the $V$ and by the identity on the spaces $\Hom_{\GL_n}(V,W)$.
The trace is $D^W_\gamma=\sum_V\dim\Hom_{\GL_n}(V,W)\,D^V_\gamma$, and $\Theta$ carries it to the function $\rho\mapsto\tr_W\rho(\gamma)$.
For a knot in the second piece $H$, the operators for $W$ are given by the same polynomials in the operators for $\St$ along the powers of the knot and of its inverse.
We apply \cref{lem:second-piece} to all powers of a loop, and it follows that these operators agree on $\Vaut_n(M)$ with the operators $D^W_{\tilde\gamma}$ of $\bS_X$.

\begin{remark}\label{rem:irreducible-reducible}
The uniqueness in \cref{thm:comparison} uses the operators of all knots, which separate irreducible representations also from reducible ones.
Let $M=S^3/Q_8$, let $U$ be the irreducible representation of dimension two, and let $\psi$ be the character with $\psi(a)=\psi(b)=-1$.
The traces of $U$ and of $1\oplus\psi$ are zero at $a$ and at $b$.
So the operators $D_{a,0}$ and $D_{b,0}$ do not distinguish the generators in $P_U$ from the products of elements of $P_1$ and $P_\psi$.
Indeed, let $e_0,e_1,\dots$ be the dual basis of each $P\simeq\C[x]^\vee$, and let $q=e^{1}_1e^{\psi}_0-e^{1}_0e^{\psi}_1\in P_1\cdot P_\psi$.
Then $e^U_0\mapsto e^U_0$ and $e^U_j\mapsto e^U_j+\frac1{(j-1)!}L^{j-1}q$ for $j\ge1$ define an automorphism of the algebra $\Vaut_\bullet(M)$ that commutes with $D_{a,0}$, $D_{b,0}$ and all $D_{1,k}$ and fixes all elements of degree zero.
Here, all other generators are fixed.
For the operators $D_{1,k}$, let $q_j=\frac1{(j-1)!}L^{j-1}q$ for $j\ge1$ and $q_j=0$ for $j\le0$.
Since $L$ is a derivation with $Le_i=(i+1)e_{i+1}$, we have
\[
q_j=\sum_{i=0}^j(2i-j)\,e^1_i\,e^\psi_{j-i}.
\]
It follows that $D_{1,k}q_j=2q_{j-k}$, and this agrees with $D_{1,k}e^U_j=2e^U_{j-k}$.
The operator of $\det$ along $b$ excludes the automorphism, because $\det U(b)=1$ and $\psi(b)=-1$.
\end{remark}
\section{Knots for a fixed rank}\label{sec:knots}

In this section, we prove \cref{thm:knots}.
In \cref{thm:comparison}, the product and the operators $D_{\gamma,0}$ and $D_{1,1}$ determine the comparison up to scalars.
We now fix $n$ and do not use the product.
Then the comparison is determined up to an invertible function of $\rho$ by all operators $D_{\gamma,k}$ (\cref{cor:fixed-rank}), but for $n\ge2$ and $\pi_1(M)\ne1$ not by the $D_{\gamma,0}$ and $D_{1,k}$.
We ask how many of the other operators are needed.
\Cref{ex:lens-two} shows the reason in the simplest case.

\begin{example}\label{ex:lens-two}
Let $p=2$ and $n=2$, so that $M$ is the real projective space of dimension three.
The group $\pi_1(M)=\Z/2$ has the trivial character $1$ and the nontrivial character $\chi$, and the class of $\lambda$ is the nontrivial element.
The representations of dimension two are $1\oplus1$, $\chi\oplus\chi$ and $1\oplus\chi$.
For the first two, $\cR_\rho=\C[x_1,x_2]^{S_2}$, and $D_{\lambda,k}$ is the transpose of the multiplication by $x_1^k+x_2^k$ or by $-(x_1^k+x_2^k)$.
For $\rho=1\oplus\chi$, we have $\cR_\rho=\C[x_1,x_2]$, and $D_{\lambda,k}$ is the transpose of the multiplication by $x_1^k-x_2^k$.
On this part, $D_{\lambda,0}$ is zero and the operators $D_{1,k}$ are symmetric in $x_1$ and $x_2$.
Hence the exchange of $x_1$ and $x_2$ commutes with all $D_{\gamma,0}$ and $D_{1,k}$, but not with $D_{\lambda,1}$.
So for $n=2$, an operator with a Chern class along $\lambda$ is necessary for the uniqueness.
\end{example}

\subsection{Which operators determine an isomorphism}\label{subsec:criterion}
Let $G$ be a finite group, and let $\rho=\bigoplus_UU^{m_U}$ be a representation of $G$ of dimension $n$, with different irreducible representations $U$ and $m_U\ge1$.
Let $\cR_\rho$ and $p_{\gamma,k}$ be as in \eqref{eq:ring} and \eqref{eq:power-sums}.
Let $\cP_\rho\subset\cR_\rho$ be the $\C$-subalgebra generated by the elements $p_{1,k}=\sum_{U,i}(\dim U)\,x_{U,i}^k$ for $k\ge1$.
By Newton's identities, it is also generated by the elementary symmetric functions of the variables $x_{U,i}$, each repeated $\dim U$ times.

The operators $p_{\gamma,0}$ are scalars on $\cR_\rho$.
The idea is that the other operators determine a field between $\Frac(\cP_\rho)$ and $\Frac(\cR_\rho)$, which Galois theory describes by a group of permutations of the $x_{U,i}$.

\begin{theorem}\label{thm:criterion}
With the notation of \cref{subsec:criterion}, let $\Gamma\subset G$, and let $k_h\ge1$ be a number for every $h\in\Gamma$.
The following two statements are equivalent.
\begin{enumerate}
\item\label{it:criterion-scalar} Every graded automorphism of the vector space $\cR_\rho$ that commutes with all $p_{\gamma,0}$, all $p_{1,k}$ and the $p_{h,k_h}$ for $h\in\Gamma$ is a scalar.
\item\label{it:criterion-characters} For any two different irreducible constituents $U,U'$ of $\rho$ of the same dimension, there is an $h\in\Gamma$ with $\tr_U(h)\ne\tr_{U'}(h)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\mathsf F=\C(x_{U,i})$ be the field of rational functions in all variables $x_{U,i}$.
The product $S_\rho=\prod_US_{m_U}$ acts on $\mathsf F$, and $\Frac(\cR_\rho)=\mathsf F^{S_\rho}$.

\emph{The field of fractions of $\cP_\rho$.}
Every $x_{U,i}$ is a root of the monic polynomial
\begin{equation}\label{eq:characteristic}
P_\rho(z)=\prod_{U,i}(z-x_{U,i})^{\dim U},
\end{equation}
whose coefficients generate $\cP_\rho$.
So $\mathsf F$ is the splitting field of $P_\rho$ over $K=\Frac(\cP_\rho)$, and it is a Galois extension of $K$.
An element of the Galois group permutes the roots $x_{U,i}$ of $P_\rho$ and preserves their multiplicities $\dim U$.
Conversely, every permutation of the variables that preserves $\dim U$ fixes the coefficients of $P_\rho$.
So the Galois group is the group $S$ of these permutations, and $K=\mathsf F^S$.

\emph{The field of the given operators.}
Let $\cR'\subset\cR_\rho$ be the $\C$-subalgebra generated by $\cP_\rho$ and the $p_{h,k_h}$ for $h\in\Gamma$.
By Galois theory, its field of fractions is $\mathsf F^{S'}$, where $S'\subset S$ is the subgroup that fixes
\[
p_{h,k_h}=\sum_{U,i}\tr_U(h)\,x_{U,i}^{k_h}\qquad\text{for all }h\in\Gamma .
\]
Since $k_h\ge1$, the powers $x_{U,i}^{k_h}$ of the different variables are linearly independent.
So an element of $S$ belongs to $S'$ if and only if $\tr_U(h)=\tr_{U'}(h)$ for all $h\in\Gamma$ whenever it maps some $x_{U,i}$ to some $x_{U',i'}$.
We say that $\Gamma$ does not separate two constituents $U,U'$ of $\rho$ if they have the same dimension and their characters agree on $\Gamma$.
Then $S'$ is the group of the permutations that send each $x_{U,i}$ to some $x_{U',i'}$ with $U'$ not separated from $U$.
It contains $S_\rho$, and \ref{it:criterion-characters} says that $S'=S_\rho$.

\emph{From \ref{it:criterion-characters} to \ref{it:criterion-scalar}.}
Suppose that $S'=S_\rho$.
Then $\cR'$ and $\cR_\rho$ have the same field of fractions.
An automorphism of $\cR_\rho$ that commutes with the given operators is linear over $\cR'$.
Since $\cR_\rho$ is integral over $\cR'$ by \eqref{eq:characteristic}, its localization at the nonzero elements of $\cR'$ is $\Frac(\cR_\rho)$.
So the automorphism extends to an endomorphism of $\Frac(\cR_\rho)$ that is linear over this field, and it is the multiplication by the image of $1$.
If the automorphism is graded, then this image has degree zero, and it is a scalar.

\emph{From \ref{it:criterion-scalar} to \ref{it:criterion-characters}.}
Suppose that $S'\ne S_\rho$.
Let $\mathrm{av}$ be the average over $S'$ on $\C[x_{U,i}]$.
Since $S_\rho\subset S'$, it maps $\cR_\rho$ onto the subring $\C[x_{U,i}]^{S'}$ of $\cR_\rho$.
This subring is different from $\cR_\rho$, because its field of fractions is $\mathsf F^{S'}\ne \mathsf F^{S_\rho}$.
The map $\mathrm{av}$ preserves degrees and is linear over $\C[x_{U,i}]^{S'}$, which contains $\cR'$.
So $2\,\mathrm{av}-1$ is a graded automorphism of $\cR_\rho$ with square one, and it commutes with the given operators.
It maps $1$ to $1$ and is not the identity.
Hence it is not a scalar.
\end{proof}

On $\cR_\rho$, the $p_{\gamma,0}$ are numbers, so that they only matter when several $\rho$ are considered together.
The condition \ref{it:criterion-characters} does not depend on the numbers $k_h$.
\Cref{ex:criterion} shows why it only compares constituents of the same dimension.

\begin{example}\label{ex:criterion}
Let $n=2$, and let $\rho$ be the sum of two different characters $\chi,\chi'$ of $G$.
Then $\cR_\rho=\C[x,x']$, and $\cP_\rho$ is the ring of symmetric polynomials.
The exchange of $x$ and $x'$ commutes with $\cP_\rho$, but not with $p_{h,1}=\chi(h)x+\chi'(h)x'$ if $\chi(h)\ne\chi'(h)$.

Let $n=3$, and let $\rho$ be the sum of a character and an irreducible representation of dimension two.
Then $\cR_\rho=\C[x,x']$ with $p_{1,k}=x^k+2x'^k$.
In this case, no operator $p_{h,k}$ with $h\ne1$ is needed, because the variables already belong to the field of fractions of $\cP_\rho$.
Indeed, $x+2x'=p_{1,1}$ and
\[
x-x'=\frac{9p_{1,3}-9p_{1,1}p_{1,2}+2p_{1,1}^3}{3p_{1,2}-p_{1,1}^2}.
\]
\end{example}

\begin{corollary}\label{cor:criterion}
Let $G$ be a finite group, $\Gamma\subset G$ and $n\ge1$.
The following two statements are equivalent.
\begin{enumerate}
\item The condition \ref{it:criterion-characters} in \cref{thm:criterion} holds for all representations $\rho$ of $G$ of dimension $n$.
\item\label{it:cor-characters} For every $d\ge1$ with $2d\le n$, the characters of any two different irreducible representations of $G$ of dimension $d$ take different values at some element of $\Gamma$.
\end{enumerate}
\end{corollary}

\begin{proof}
If $\rho$ contains two different irreducible representations of dimension $d$, then $2d\le n$.
Conversely, let $2d\le n$, and let $U,U'$ be different irreducible representations of dimension $d$.
Then the sum of $U$, $U'$ and $n-2d$ copies of the trivial representation has dimension $n$ and contains $U$ and $U'$.
\end{proof}

For $n=1$, the condition \ref{it:cor-characters} is empty.
For $n=2$ and $n=3$, it concerns only the characters of dimension one.
Two characters of $G$ that agree on $\Gamma$ agree on the subgroup that $\Gamma$ generates in the abelianization of $G$.
So the statement then says that $\Gamma$ generates the abelianization of $G$.

\subsection{The smallest sets of knots}\label{subsec:smallest-sets}
For \cref{tab:knots}, we need the irreducible representations of $\pi_1(M)$.

\begin{proposition}\label{prop:smallest-sets}
Let $M$ be a lens space or a prism manifold with $\pi_1(M)\ne1$, and let $n\ge2$.
Then \cref{tab:knots} gives the smallest number of elements of a set $\Gamma\subset\pi_1(M)$ that satisfies the condition in \cref{cor:criterion} for $G=\pi_1(M)$, and for $n\ge4$ also a smallest set.
Here, $M_{r,s}$ with $\lvert s\rvert=1$ belongs to the first row of the table, and $\{a\}$ is a smallest set for it.
For $n=2,3$, the set $\{a\}$ is a smallest set for $M_{r,s}$ if $s$ is odd, and $\{a,b\}$ is a smallest set if $s$ is even.
\end{proposition}

\begin{proof}
Let $G=\pi_1(M)$, and let $d$ be a dimension with $2d\le n$.

\emph{Representations of dimension one.}
For $d=1$, the condition says that no nontrivial character of the finite group $H_1(M;\Z)$ is trivial on $\Gamma$, that is, that $\Gamma$ generates $H_1(M;\Z)$.

\emph{Cyclic groups.}
If $G$ is cyclic and not trivial, then all its irreducible representations have the dimension one.
Hence one element is necessary, and a generator is sufficient.
This case includes $L(p,q)$ with $p\ge2$, where $\lambda$ is a generator.
It also includes $M_{r,s}$ with $\lvert s\rvert=1$.
Indeed, the relation $a^{2r}b^s=1$ shows that $b$ is a power of $a$, so that $a$ generates $G$, which has the order $4\lvert r\rvert$.

\emph{The homology of a prism manifold.}
Let $M=M_{r,s}$ with $\lvert s\rvert\ge2$.
The group $H_1(M;\Z)$ is generated by the classes of $a$ and $b$, with the relations $2b=0$ and $2ra+sb=0$ in additive notation.
If $s$ is odd, then $b=2ra$, and $H_1(M;\Z)$ is cyclic of order $4\lvert r\rvert$ with the generator $a$.
If $s$ is even, then $H_1(M;\Z)\simeq\Z/2r\times\Z/2$ with the generators $a$ and $b$, and this group is not cyclic.
For $n=2,3$, only $d=1$ occurs, and the claims follow.

\emph{Representations of dimension two.}
From now on, let $n\ge4$.
The irreducible representations of $G$ have the dimension one or two, so that the condition concerns $d=1$ and $d=2$.
Those of dimension two are the representations $U_{\alpha,\beta}=\Ind(\chi)$, where $\chi$ is the character of $\pi_1(E)$ with the values $\alpha$ at $a^2$ and $\beta\ne\pm1$ at $b$, and where $\chi$ and $\chi^\tau$ are trivial on $a^{2r}b^s$.
Hence $\alpha^r\beta^s=\alpha^r\beta^{-s}=1$, which means that
\begin{equation}\label{eq:irreducible}
\beta^{2s}=1,\qquad\beta\ne\pm1,\qquad\alpha^r=\beta^{-s}=\pm1 .
\end{equation}
The representations $U_{\alpha,\beta}$ and $U_{\alpha,\beta^{-1}}$ are isomorphic, and there are no other isomorphisms between them.
The trace of $U_{\alpha,\beta}$ is
\begin{equation}\label{eq:traces-two}
\tr U_{\alpha,\beta}(a^{2u}b^v)=\alpha^u(\beta^v+\beta^{-v}),\qquad\tr U_{\alpha,\beta}(a^{2u+1}b^v)=0 .
\end{equation}

\emph{The case where $s$ is odd and $\lvert s\rvert\ge3$.}
The class of $a^ib^j$ in $H_1(M;\Z)\simeq\Z/4r$ is $i+2rj$.
If one element $a^ib^j$ generates this group, then $i$ is odd, and by \eqref{eq:traces-two} all irreducible representations of dimension two have the trace zero at it.
By \cref{lem:irreducible}, there are $\lvert r\rvert(\lvert s\rvert-1)\ge2$ of them.
Hence one element is not sufficient.

The element $a$ generates $H_1(M;\Z)$.
We show that the trace at $a^2b^2$ determines $U_{\alpha,\beta}$.
Put $\zeta=\beta^2$.
Then $\zeta^s=1$ and $\zeta\ne1$, and the order of $\zeta$ is odd.
The trace at $a^2b^2$ is $\alpha(\zeta+\zeta^{-1})$.
It is not zero, since otherwise $\zeta^2=-1$, and the order of $\zeta$ would be $4$.
Since $\lvert\alpha\rvert=1$, its absolute value is $\lvert\zeta+\zeta^{-1}\rvert$.
If $\zeta'$ is another root of unity of odd order with the same absolute value of $\zeta'+\zeta'^{-1}$, then $\zeta'$ is one of $\zeta^{\pm1}$ and $-\zeta^{\pm1}$.
The elements $-\zeta^{\pm1}$ have even order, and so $\zeta'=\zeta^{\pm1}$.
Hence the absolute value of the trace determines $\zeta$ up to inversion, and the trace then determines $\alpha$.
After an exchange of $\beta$ and $\beta^{-1}$, we know $\zeta=\beta^2$, and hence $\beta$ up to its sign.
Since $s$ is odd, the equation $\beta^s=\alpha^{-r}$ determines this sign.
Thus $\{a,a^2b^2\}$ is sufficient.

\emph{The case where $s$ is even.}
Two elements are necessary, because $H_1(M;\Z)$ is not cyclic.
Moreover, $r$ is odd, because $r$ and $s$ are coprime.
The elements $a$ and $b$ generate $H_1(M;\Z)$, and the trace $\beta+\beta^{-1}$ at $b$ determines $\beta$ up to inversion.
If $\lvert r\rvert=1$, then \eqref{eq:irreducible} determines $\alpha$ by $\beta^s=\beta^{-s}$.
Hence $\{a,b\}$ is sufficient.
For every $r$, the trace at $a^2$ is $2\alpha$, so that $\{a,b,a^2\}$ is sufficient.

Let $\lvert r\rvert\ge3$, and suppose that a set of two elements $h_1,h_2$ is sufficient.
They generate $H_1(M;\Z)$, so that their classes form a basis of $H_1(M;\Z)\otimes\Z/2$, which has the basis $a,b$ over $\Z/2$.
Hence at least one of them is of the form $a^ib^j$ with $i$ odd, say $h_1$.
If $h_2$ is also of this form, then all irreducible representations of dimension two have the trace zero at $h_1$ and $h_2$, and there are at least three of them, a contradiction.
Otherwise, $h_2=a^{2u}b^v$, and $v$ is odd, because the class of $h_2$ in $H_1(M;\Z)\otimes\Z/2$ is not zero.
Let $\beta=\sqrt{-1}$.
It satisfies $\beta^{2s}=1$, because $4$ divides $2s$.
By \eqref{eq:irreducible}, there are $\lvert r\rvert\ge3$ values of $\alpha$ for this $\beta$, and the representations $U_{\alpha,\beta}$ for them are pairwise not isomorphic.
Their traces at $h_2$ are $\alpha^u(\beta^v+\beta^{-v})=0$, since $v$ is odd, and their traces at $h_1$ are zero as well.
Hence $h_1,h_2$ are not sufficient, and three elements are necessary.
\end{proof}

\begin{proof}[Proof of \cref{thm:knots}]
Let $M=X\cup_EH$ be a lens space or a prism manifold.
By \cref{thm:structure}, the operators $D_{\gamma,k}$ on $\Vaut_n(M)$ depend only on $k$ and on the class of $\gamma$ in $\pi_1(M)$.
The map $\pi_1(X)\to\pi_1(M)$ is surjective, so that $D_{\gamma,k}$ is defined for all $\gamma\in\pi_1(M)$.
Let $\Theta$ be the restriction to rank $n$ of an isomorphism as in \cref{thm:comparison}.
By \cref{prop:spectral}, we identify $\Vspec_n(M)$ with $\cR_n(M)^\vee$.

\emph{Reduction to the rings $\cR_\rho$.}
Every graded isomorphism $\Psi\colon\Vaut_n(M)\to\Vspec_n(M)$ has the form $\Psi=\Phi^\vee\Theta$ with a unique graded automorphism $\Phi$ of the vector space $\cR_n(M)$, where $\Phi^\vee$ is its transpose.
The isomorphism $\Psi$ is compatible with $D_{\gamma,k}$ if and only if $\Phi$ commutes with the multiplication by $p_{\gamma,k}$.
Suppose that $\Phi$ commutes with all $p_{\gamma,0}$.
The component of $p_{\gamma,0}$ in $\cR_\rho$ is the number $\tr\rho(\gamma)$, and different classes of $\rho$ have different traces.
Hence the summands $\cR_\rho$ of $\cR_n(M)$ are the joint eigenspaces of the $p_{\gamma,0}$, and $\Phi$ is the sum of graded automorphisms $\Phi_\rho$ of the spaces $\cR_\rho$.
Moreover, $\Psi$ agrees with $\Theta$ up to an invertible function of $\rho$ if and only if every $\Phi_\rho$ is a scalar.

\emph{The criterion.}
So $\Gamma$ determines $\Theta$ if and only if the following holds for every $\rho$: every graded automorphism of $\cR_\rho$ that commutes with all $p_{\gamma,0}$, all $p_{1,k}$ and the $p_{h,1}$ for $h\in\Gamma$ is a scalar.
By \cref{thm:criterion} with $G=\pi_1(M)$ and $k_h=1$, and by \cref{cor:criterion}, this is the condition of the theorem.

\emph{The smallest number.}
For $n=1$, there is no $d\ge1$ with $2d\le n$.
For $M=S^3$, the group $\pi_1(M)$ has only one irreducible representation.
In both cases, the condition holds for the empty set.
In all other cases, \cref{prop:smallest-sets} gives the entries of \cref{tab:knots}.
\end{proof}

\begin{remark}\label{rem:product-knots}
So the product has the same effect as the additional knots.
For example, let $\rho=U\oplus U'$ with $\dim U=\dim U'$.
In the rank $\dim U$, the operators $D_{\gamma,0}$ separate $P_U$ and $P_{U'}$.
This determines the comparison on the joint eigenspace for $\rho$, which is $P_U\cdot P_{U'}$.
For a fixed rank, the exchange of the variables of $U$ and $U'$ commutes with all operators at a point, and only a Chern class along a knot with $\tr_U(h)\ne\tr_{U'}(h)$ excludes it.
The operator $L$ of \cref{subsec:twists} does not help in a fixed rank, because $\partial$ commutes with this exchange.
\end{remark}
\section{Two cuts}\label{sec:cuts}

In this section, we prove \cref{thm:cuts}, and we discuss the dependence on the cut.
We first explain why the manifolds $M_{r,s}$ with $\lvert s\rvert=1$ can be cut in two ways.
The manifold $N$ is a Seifert fibration over the disk with two exceptional fibers of order two, which represent $a$ and $ab$, and the regular fiber represents $a^2=(ab)^2$ \cite[proof of Lemma~1.16]{Hat}.
If $\lvert s\rvert=1$, then the meridian $a^{2r}b^s$ of $H$ meets the regular fiber $a^2$ in the boundary torus once.
So the fibration extends to $M_{r,s}$ without a further exceptional fiber \cite[Section~2.1]{Hat}, and the base is a sphere.
We divide the sphere into two disks that contain one exceptional point each.
Their preimages are solid tori $H'$ and $H''$ with $M_{r,s}=H'\cup H''$.
Hence $M_{r,s}$ is a lens space.
Its fundamental group $H_1(M_{r,s};\Z)\simeq\Z/4r$ is generated by $a$.

\subsection{Proof of the theorem on two cuts}\label{subsec:cuts-proof}

\begin{proof}[Proof of \cref{thm:cuts}]
We fix a diffeomorphism between the manifolds $H'\cup H''$ and $N\cup H$, and we write $M$ for both.
We also fix an orientation of $M$.
We choose the complex structures on the two cutting tori such that their orientations are those of the boundary of the first piece, $H'$ or $N$.
For $N$, this is possible, because $\tau$ is also antiholomorphic for the conjugate complex structure.
Let $V=H_\bullet(\Map(M,BU(1));\C)$.

For the cut into two solid tori, the product gives an isomorphism $\Sym^n(\Vaut_1(H'\cup H''))\simeq\Vaut_n(H'\cup H'')$ by \cref{subsec:freeness}.
For the cut into $N$ and $H$, \cref{prop:generator-pairs,lem:irreducible} show that $V'=0$, since $\lvert s\rvert=1$.
So \cref{thm:free} gives $\Sym^n(\Vaut_1(N\cup H))\simeq\Vaut_n(N\cup H)$, also by the product.
For both cuts, \cref{prop:rank-one} identifies the space for $n=1$ with $V$ by gluing line bundles.
We obtain isomorphisms
\[
\Vaut_n(H'\cup H'')\simeq\Sym^n(V)\simeq\Vaut_n(N\cup H),
\]
which are defined by sheaves on the stacks of bundles on the cutting tori, without the spectral side.
For all $n$ together, they are isomorphisms of algebras.
They depend on choices, which we list in \cref{rem:cut-choices}.

By \cref{lem:rank-one-operators}, $D_{\gamma,k}$ acts on $V$ in both cases as the translation by $\epsilon[\gamma]$ followed by $x^k$, with the same sign $\epsilon$.
The maps from $\pi_1(H')$ and from $\pi_1(N)$ to $\pi_1(M)=H_1(M;\Z)$ are surjective, so that every class occurs.
By \cref{thm:product-rule}, the $D_{\gamma,k}$ are derivations for both cuts.
So the composite of the isomorphisms respects them on $\Sym(V)$.
\end{proof}

By the uniqueness in \cref{thm:comparison}, the composite agrees with the isomorphism through the spectral side up to scalars $c_\chi$ for the characters $\chi$ of $\pi_1(M)$.

\begin{remark}[Choices]\label{rem:cut-choices}
The isomorphism of \cref{thm:cuts} depends on the following choices.
\begin{enumerate}
\item\label{it:choice-diffeo} If the diffeomorphism is composed with a diffeomorphism of $M$ that acts on $H_1(M;\Z)$ by an automorphism $\theta$, then the joint eigenspaces for the representations are permuted by $\rho\mapsto\rho\circ\theta$ or its inverse.
\item\label{it:choice-orientation} If the complex structure of only one of the two cutting tori is replaced by one with the opposite orientation, then the identification of $H^2(M;\Z)$ with $H_1(M;\Z)$ changes its sign for this cut. The translations by $\gamma$ on $V$ are then inverse to each other for the two cuts. To respect the operators, one must compose one of the isomorphisms with the map that inverts $H_1(M;\Z)$ in \eqref{eq:rank-one-group} and fixes $H_\bullet(BU(1);\C)$.
\item\label{it:choice-summand} We used the isomorphism \eqref{eq:solid-summand} that is given by the orders of the line bundles. Another isomorphism differs from it by an automorphism $c\prod_i\delta_i^{\,j}$ of the sheaf of the solid torus, where $c\in\C^\times$, $j\in\Z$, and $\delta$ generates its fundamental group. Such a change multiplies the joint eigenspace for $\rho$ by $c\det\rho(\delta)^{\pm j}$. If the numbers $c$ and $j$ are chosen independently for every $n$, then the result is in general not multiplicative.
\end{enumerate}
\end{remark}

\subsection{The two solid tori of a lens space}\label{subsec:two-sides}
Let $M=X\cup_EH$ be a lens space.
The definition of the product uses flags for the sheaf $\bS_H$ of the second piece.
Since both pieces are solid tori, we can also use flags for $\bS_X$.
The pairing is symmetric, so this gives a second product on the same spaces $\Vaut_n(M)=H^\bullet\pair{\bS_X}{\bS_H}$.

\begin{proposition}\label{prop:two-sides}
For a lens space $M=X\cup_EH$, the two products on $\Vaut_\bullet(M)$ agree.
\end{proposition}

\begin{proof}
Let $A_X=\bS_{X,1}$ and $A_H=\bS_{H,1}$, and let $m_X,m_H\colon\Vaut_1(M)^{\otimes n}\to\Vaut_n(M)$ be the $n$-fold products that are defined by flags for $\bS_X$ and for $\bS_H$.
We show that both maps are given by the same extension by zero from a small open set.

\emph{The open set.}
Let $x=(\cL_1,\dots,\cL_n)$ be a tuple of different line bundles of degree zero with the sum $\cE$, and let $U\subset\Pic^0(E)^n$ be the product of disjoint small disks around the $\cL_i$, with the automorphism groups.
The direct sum identifies $U$ with an open substack of $\Bun_n^{ss}(E)$, and $x$ defines one sheet of the stack of flags over $U$.
The isomorphisms \eqref{eq:ordered-stalk} give $\bS_X\simeq A_X^{\boxtimes n}$ and $\bS_H\simeq A_H^{\boxtimes n}$ over $U$.

\emph{Two maps.}
For a local system $\cM$ on $\Pic^0(E)^n$, we consider two maps from $R\Gamma_c(U,\cM\otimes A_H^{\boxtimes n})$ to $\pair{\Ind(\cM)}{\bS_H}$.
The first one is the extension by zero to $\Pic^0(E)^n$, followed by the isomorphism $\pair{\cM}{A_H^{\boxtimes n}}\simeq\pair{\Ind(\cM)}{\bS_H}$, which is given by \cref{prop:solid-pairing}, by \eqref{eq:piece-pairing} for $n=1$ and by the K\"unneth formula.
The second one uses $\bS_H\simeq A_H^{\boxtimes n}$ over $U$ and the inclusion of $\cM$ into $\Ind(\cM)$ as the sheet $x$, followed by the extension by zero from $U$.
We claim that they agree.

Both are natural in $\cM$, and the functors preserve colimits.
So it suffices to compare them for the universal local system $\cU$ with the base point $x$, as maps of modules over its endomorphisms.
For $\cM=\cU$, both functors have values in degree zero.
The source is a sum of copies of $\bigotimes_i(A_H)_{\cL_i}$, one for every element of $\Z^{2n}$, which permutes them.
So it is enough to consider the copy of the constant path.
There, both maps to $\pair{\Ind(\cU)}{\bS_H}=(\bS_H)_\cE$ are the inverse of $\varphi_x$.
For the first map, this is the definition of $\varphi_x$, because \eqref{eq:generator-pairing} for $n=1$ is induced by the constant path.
For the second map, it holds because the isomorphism \eqref{eq:generator-pairing} is induced by the map $\cE_!\C\to\Ind(\cU)$ that is given by the constant path in the sheet $x$.
Since the modules are in degree zero, and the endomorphisms of $\cU$ have no cohomology in positive degrees, the maps of modules are determined by these values.

\emph{The comparison.}
We take $\cM=A_X^{\boxtimes n}$.
The map from $H^\bullet R\Gamma_c(U,A_X^{\boxtimes n}\otimes A_H^{\boxtimes n})$ to $\Vaut_1(M)^{\otimes n}$ is surjective.
Indeed, the stalk of $A_X\otimes A_H$ has the basis $\Z^2/\mu\times\Z^2/\mu_H$, on which $\Z^2$ acts freely, since $p\ge1$.
So the homology of the torus of line bundles with these coefficients is the space of coinvariants in degree zero, and the stalk at one point maps onto it.
The projection of $\Ind(A_X^{\boxtimes n})$ to $\bS_X$ is the average over $S_n$, and its restriction to the sheet $x$ is $\frac1{n!}$ times the isomorphism $A_X^{\boxtimes n}\simeq\bS_X$ over $U$.
By the claim, the composite of $m_X$ with this surjection is $\frac1{n!}$ times the extension by zero from $U$ for $\bS_X\otimes\bS_H$.
The same argument with $X$ and $H$ exchanged gives the same map for $m_H$.
Hence $m_X=m_H$.
Both products are associative, and $m_X$ and $m_H$ are surjective for all $n$ by \cref{subsec:freeness}, which also applies with $X$ and $H$ exchanged.
So the products agree.
\end{proof}

\subsection{Three cuts of the quaternionic manifold}\label{subsec:three-cuts}
For two cuts of the same oriented manifold $M$ as in \cref{subsec:results}, \cref{cor:normalized} gives a distinguished isomorphism between the algebras: the one that respects the operators and the classes $v_1$ and $v_2$.
These isomorphisms are compatible for three cuts.
But this does not say whether a diffeomorphism that carries one cut to another one preserves the class $v_2$.
We check this in an example.

\begin{proposition}\label{prop:three-cuts}
The manifold $S^3/Q_8$ has three cuts into $N$ and a solid torus that are permuted by isometries.
These isometries induce all permutations of the three subgroups of order four of $Q_8$.
With suitable complex structures on the cutting tori, they carry the class $v_2$ for one cut to the class $v_2$ for the other cut.
\end{proposition}

\begin{proof}
\emph{The cuts.}
We write the unit quaternions as $z_1+jz_2$ with complex numbers $z_1,z_2$, and $Q_8$ acts from the left.
Then $i$ acts by $(z_1,z_2)\mapsto(iz_1,-iz_2)$ and $j$ by $(z_1,z_2)\mapsto(-z_2,z_1)$.
For $0<\epsilon<1$, the region $\bigl\lvert\lvert z_1\rvert^2-\lvert z_2\rvert^2\bigr\rvert\le\epsilon$ is invariant.
On the phases $(\vartheta_1,\vartheta_2)\in(\mathbb R/\Z)^2$ of $z_1$ and $z_2$, the group generated by $i$ acts by the translations by multiples of $(\frac14,-\frac14)$.
The element $j$ acts by $(\vartheta_1,\vartheta_2)\mapsto(\vartheta_2+\frac12,\vartheta_1)$ and reverses the sign of $\lvert z_1\rvert^2-\lvert z_2\rvert^2$.
So the quotient of the region is a twisted interval bundle over a Klein bottle, with $a$ given by $j$, and
\[
a^2=(\tfrac12,\tfrac12),\qquad b=(\tfrac14,-\tfrac14).
\]
The complement of the region consists of two solid tori that $j$ exchanges, and its quotient is one solid torus.
We identify the cutting torus through the side $\lvert z_1\rvert<\lvert z_2\rvert$ with the quotient of the torus $\lvert z_1\rvert=\lvert z_2\rvert$ by $i$.
On this side, $z_2$ does not vanish, and the circle of the phases of $z_1$ bounds a disk.
So the meridian is $(1,0)=a^2+2b$, and this is a cut of $M_{1,2}$.
We give it the complex structure of the flat metric with the orientation of the boundary of $N$.
The map given by $j$ is antiholomorphic for it.
The function $\lvert z_1\rvert^2-\lvert z_2\rvert^2$ of a unit quaternion $g$ is the coefficient of $i$ in $gig^{-1}$.
The coefficients of $j$ and $k$ give two further cuts.

\emph{The isometries.}
The left multiplications by $(1+i)/\sqrt2$ and $(1+i+j+k)/2$ normalize $Q_8$.
The conjugation by the first one fixes $i$ and maps $j$ to $k$ and $k$ to $-j$, and the second one permutes $i,j,k$ cyclically.
So they induce all permutations of the three cuts.
They preserve the functions above up to signs, the flat metrics and the orientation of $S^3/Q_8$.
So they identify the pieces of the cuts with the orientations of their boundaries, the involutions $\tau$ and the complex structures of the cutting tori.

\emph{The class $v_2$.}
Such an identification carries the sheaves, the flags and the operators of one cut to those of the other one.
It maps $b$ to $b^{\pm1}$, because these are the generators of the group of the elements of $\pi_1(E)$ that $a$ inverts.
It maps the pair of trivial line bundles to itself and preserves the complex orientations.
The class of $\frac12(\beta-\beta^{-1})$ does not change if $b$ is replaced by $b^{-1}$, by \cref{prop:normalization}.
So it is preserved, and so is its lift $v_2$, which the operators determine by \cref{prop:generator-pairs}.
\end{proof}

For example, $(1+i)/\sqrt2$ preserves the first cut and translates the phases by $(\frac18,-\frac18)=\frac12b$.
It exchanges two of the three nontrivial characters of $Q_8$ and fixes the class $v_2$.
\section{Questions}\label{sec:questions}

The first two questions concern the choices that remain in the comparison, and the next two its relation to constructions on the spectral side.
Then we ask about other 3-manifolds, and finally about an extension of the conjecture from knots to families of knots.

\begin{question}\label{q:cuts}
Suppose that a closed 3-manifold can be cut in two ways into pieces for which the sheaves $\bS_X$ are defined.
Is there a geometric isomorphism between the two spaces of automorphic forms that respects the product and the operators of all knots?
Is it compatible for three cuts and under diffeomorphisms?
\end{question}

For the two kinds of cuts of the manifolds $M_{r,s}$ with $\lvert s\rvert=1$, \cref{thm:cuts} gives such an isomorphism, because both spaces are described by line bundles on $M$.
For any cuts of an oriented manifold $M$ as in \cref{subsec:results}, \cref{cor:normalized} singles out one isomorphism by the operators and the classes $v_1$ and $v_2$, and these isomorphisms are compatible for three cuts.
For the cuts in \cref{thm:cuts}, this is the isomorphism given there, because it preserves $v_1$, and $v_2=0$.
For isomorphic cuts, see \cref{prop:three-cuts}.
In the other cases, we do not know a construction by sheaves that gives these isomorphisms.

\begin{question}\label{q:scalars}
Is there a geometric reason for a distinguished choice of the scalars $c_U$ in \cref{thm:comparison}?
\end{question}

\Cref{cor:normalized} fixes the scalars by two classes, but the scale of the class $v_2$ in rank two is a convention.
For torus bundles over the circle, the Whittaker sheaf gives a distinguished element in every rank \cite{Ada27}.
We do not know its relation with $v_1$ and $v_2$.

\begin{question}\label{q:derived-product}
The product on $\Vaut_\bullet(M)$ comes from parabolic induction (\cref{prop:parabolic}).
Does the product on $\Vspec_\bullet(M)$, which we defined by direct sums, come from the correspondence given by the derived stack of extensions of local systems on $M$, as in \cite{KPS24}?
\end{question}

Since $\pi_1(M)$ is finite, extensions of representations split.
But if $\rho'$ and $\rho''$ have a common constituent, then the derived stack of extensions of $\rho''$ by $\rho'$ also has tangent directions in degree two, which are given by $H^3(M;\Hom(\rho'',\rho'))$.

\begin{question}\label{q:spectral-object}
Does $\bS_N$ correspond, under the geometric Langlands equivalence, to the object of the spectral side that is defined by the restriction map $\Loc_n(N)\to\Loc_n(E)$?
Does the action of $\pi_1(N)$ on $\Hk_y\bS_N$ come from an action of the category $\QCoh(\Loc_n(N))$?
\end{question}

The object on the spectral side is the push-forward of the dualizing complex of $\Loc_n(N)$, with nilpotent support.
\Cref{thm:comparison} is consistent with a positive answer, but it only concerns the pairings with the sheaves of solid tori.
We construct the action of $\pi_1(N)$ only in the homotopy category, and an action of $\QCoh(\Loc_n(N))$ contains more data.

\begin{question}\label{q:finite-groups}
Does \cref{thm:comparison} hold for the other closed 3-manifolds with finite fundamental group, for example for the Poincar\'e homology sphere?
\end{question}

On the spectral side, \cref{prop:spectral} describes the space and its operators for all these manifolds, and \cref{thm:criterion,cor:criterion} say which elements of $\pi_1(M)$ determine an isomorphism for a fixed $n$.
On the automorphic side, one can cut such a manifold along the boundary of a tubular neighborhood of a knot.
For the Poincar\'e homology sphere, one piece can be the complement $X$ of the trefoil knot in $S^3$.
One then needs a description of $\bS_X$ by vector bundles on $E$.

\begin{question}\label{q:two-copies}
What are the two spaces and their operators for the union of two copies of $N$?
\end{question}

The fundamental group of such a union is infinite, and the manifold has a double cover that is a torus bundle over the circle.
For orientable torus bundles, we proved a comparison of the two sides in \cite{Ada27}.
Our method uses that, for generic coefficients, the element $\beta^2-1$ acts invertibly on the pairs, and that the coefficients are finite over $\sfB$, and both can fail here.
The same problem occurs for the unions of $N$ and a solid torus with $rs=0$.

\begin{question}\label{q:genus}
Is there a description by vector bundles of the object $\bS_X$ in \cref{conj:pieces} for a handlebody $X$ of genus at least two?
\end{question}

Every closed oriented 3-manifold is a union of two handlebodies of the same genus.
So a positive answer, together with the operators of the knots in $X$, would give a candidate for $\cA_n(M)$ for every $M$.
For a solid torus, our description uses flat unitary bundles, but for $N$, the stack of these bundles has the wrong dimension (\cref{rem:flat-unitary}).
We do not know which bundles should be used in higher genus.

\begin{question}\label{q:families}
Let $Z$ be a closed oriented manifold, and let $f\colon Z\times S^1\to M$ be a family of knots or loops in $M$.
The integral of $\tr\rho(f(z,-))$ over $z\in Z$ is a function of degree $-\dim Z$ on the derived stack $\Loc_n(M)$.
Is there an operator of the same degree on the automorphic side, which is given by modifications of bundles along the knots of the family?
Can one extend \cref{conj:classical} from knots to the homology of the free loop space of $M$?
\end{question}

For torus bundles, families of closed braids act in this way \cite{Ada27}.
The families that matter depend on the topology of $M$.
For the 3-sphere, the oriented great circles through $1$ form a family over $S^2$ with $S^2\times S^1\to S^3$ of degree two.
For the 3-torus, every map $S^2\times S^1\to T^3$ has degree zero, but $T^2\times S^1\to T^3$ can have degree one.
The operator $L$ of \cref{subsec:twists} is a first example of an operator of negative degree for the manifolds of this paper, but it comes from line bundles and not from knots.

\end{document}